\documentclass[12pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{graphicx,pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[nomath]{lmodern}

\usepackage[hidelinks,unicode,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Elementary and Liouvillian Representations of the Regular Lane\textendash Emden Solution},pdfauthor={Kanji Mori},pdfsubject={Classification of elementary and Liouvillian regular central solutions},pdflang={en-GB}}
\usepackage{fancyhdr,needspace}
\newcommand{\C}{\mathbb C}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\shorttitle}{The Lane--Emden equation}
\newcommand{\draftlabel}{\nouppercase{\rightmark}}
\renewcommand{\sectionmark}[1]{\markright{\S\,\thesection}}
\numberwithin{equation}{section}

\newtheoremstyle{statement}{7pt plus 2pt minus 2pt}{5pt plus 2pt minus 2pt}{}{}{\bfseries}{}{.7em}
  {\thmname{#1}\thmnumber{~#2}\thmnote{ (#3)}}
\newtheoremstyle{illustration}{6pt plus 2pt minus 2pt}{5pt plus 2pt minus 2pt}{}{}{\bfseries}{}{.7em}
  {\thmname{#1}\thmnumber{~#2}\thmnote{\normalfont\space (#3)}}
\theoremstyle{statement}
\newtheorem{theo}{Theorem}[section]
\newtheorem{defn}[theo]{Definition}
\newtheorem{lem}[theo]{Lemma}
\newtheorem{propn}[theo]{Proposition}
\newtheorem{corol}[theo]{Corollary}
\newtheorem{saddlepart}{Sublemma}[theo]

\newtheorem{appdef}{Definition}

\newtheorem{appthm}[appdef]{Theorem}
\newtheorem{appcrit}[appdef]{Criterion}
\theoremstyle{illustration}
\newtheorem{exam}[theo]{Example}
\newtheorem{remk}[theo]{Remark}
\newtheorem*{notation}{Notation}
\newcommand{\keepheading}[1]{\AddToHook{env/#1/before}{\par\Needspace{4\baselineskip}}}
\keepheading{defn}\keepheading{lem}\keepheading{propn}\keepheading{corol}
\keepheading{saddlepart}\keepheading{appdef}\keepheading{appthm}\keepheading{appcrit}\keepheading{theo}\keepheading{exam}\keepheading{remk}

\newcommand{\stephead}[1]{\par\medskip\Needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\order}{\operatorname{ord}}
\AddToHook{cmd/subsection/before}{\par\Needspace{8\baselineskip}}
\begin{document}
\thispagestyle{plain}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\LARGE\bfseries Elementary and Liouvillian Representations\\[.12em]
of the Regular Lane--Emden Solution\par}
\vspace{.62em}
{\large Kanji Mori\footnote{This manuscript was generated by ChatGPT (OpenAI) under the direction of the author.}\par}
\vspace{.32em}
28 December 2026
\end{center}
\endgroup

\phantomsection\addcontentsline{toc}{section}{Abstract}
\begin{abstract}
For every real polytropic index \(n\ge 0\), the Lane--Emden equation has a unique solution that is analytic at the centre and satisfies \(\theta(0)=1\) and \(\theta'(0)=0\). We prove that this solution is elementary if and only if \(n\in\{0,1,5\}\). The same classification holds for Liouvillian functions over \(\C(\xi)\). For \(n\notin\{0,1,5\}\), we show that the only irreducible invariant algebraic curves of the associated planar polynomial system are the coordinate axes. We use this result to prove that the two phase variables remain algebraically independent at every step of a Liouvillian tower.
\end{abstract}

\subsection*{The central problem}\addcontentsline{toc}{section}{The central problem}
Let \(\xi\) denote the dimensionless distance from the centre of a spherical star. We study
\[
 \theta''+\frac{2}{\xi}\theta'+\theta^n=0,\qquad \theta(0)=1,\qquad \theta'(0)=0.
\]
For \(n=1\), the solution admits both a convergent series and a finite expression,
\[
 1-\frac{\xi^2}{3!}+\frac{\xi^4}{5!}-\frac{\xi^6}{7!}+\cdots=\frac{\sin\xi}{\xi}.
\]
For every \(n\ge0\), the solution has a convergent power series at the centre. Which solutions can we express using finitely many arithmetic operations, roots of polynomial equations, exponentials and logarithms? The sine qualifies because \(\sin\xi=(e^{i\xi}-e^{-i\xi})/(2i)\).

\subsection*{Outline of the proof}
\begin{enumerate}
\setlength{\itemsep}{.13em}
\item Section~1 proves existence and uniqueness and gives the explicit solutions (Propositions~\ref{pr:center} and~\ref{pr:three}). Section~2 introduces the phase variables \(U,V\) (Proposition~\ref{pr:phase}).
\item Section~3 classifies invariant algebraic curves (Theorem~\ref{th:axes}). For \(n\notin\{0,1,5\}\), Section~4 deduces two properties of \(U,V\) (Lemma~\ref{lem:ind} and Proposition~\ref{pr:space}).
\item Section~5 proves that both properties persist along a Liouvillian tower (Theorem~\ref{th:tower}). Section~6 completes the classification (Theorem~\ref{th:main}, p.~\pageref{th:main}).
\end{enumerate}

\noindent We assume familiarity with power series, partial derivatives, bases, eigenvalues and diagonalisation. Page~\pageref{intro:energy} explains why the three indices are special.

\smallskip
\noindent\textbf{Representations.}\enspace See Definitions~\ref{def:tower}--\ref{def:representation} (elementary) and~\ref{def:liouv}--\ref{def:localL} (Liouvillian).

\medskip
\noindent\textbf{Formal proof in Lean 4.}\enspace The classification in Theorem~\ref{th:main} is formalised as part of the theorem \texttt{laneEmdenComplete} in \texttt{LaneEmden/MainTheorem.lean}.
\par\smallskip
{\centering\small\url{https://github.com/kanjimori-astro/lane-emden-lean/tree/main}\par}

\clearpage

\thispagestyle{empty}
\phantomsection\label{page:proofmap}\addcontentsline{toc}{section}{Map of the proof}
\begingroup
\hypersetup{pdflinkmargin=0pt}
\newcommand{\ProofMapArea}[5]{%
  \put(#2bp,-#3bp){\hyperlink{#1}{\phantom{\rule{#4bp}{#5bp}}}}%
}
\AddToHookNext{shipout/background}{%
  \put(0pt,-\paperheight){\includegraphics[page=1,width=\paperwidth,height=\paperheight]{lane-emden-map.pdf}}%
}
\AddToHookNext{shipout/foreground}{%
  \ProofMapArea{section.1}{22.874}{84.335}{549.528}{13.505}%
  \ProofMapArea{section.2}{22.874}{287.731}{549.528}{13.505}%
  \ProofMapArea{section.3}{22.874}{391.910}{323.543}{13.505}%
  \ProofMapArea{section.4}{22.874}{566.367}{119.606}{13.505}%
  \ProofMapArea{section.5}{361.850}{391.910}{210.551}{13.505}%
  \ProofMapArea{section.6}{22.874}{705.823}{549.528}{13.505}%
  \ProofMapArea{theo.1.1}{22.874}{103.076}{97.559}{8.819}%
  \ProofMapArea{theo.1.2}{22.874}{110.793}{97.559}{7.166}%
  \ProofMapArea{theo.1.3}{22.874}{118.510}{97.559}{7.166}%
  \ProofMapArea{theo.1.4}{22.874}{143.866}{97.559}{8.819}%
  \ProofMapArea{theo.1.5}{22.874}{151.583}{97.559}{7.166}%
  \ProofMapArea{theo.1.6}{22.874}{159.299}{97.559}{7.166}%
  \ProofMapArea{theo.1.7}{22.874}{167.016}{97.559}{7.166}%
  \ProofMapArea{theo.1.8}{22.874}{191.270}{97.559}{8.819}%
  \ProofMapArea{theo.1.9}{22.874}{200.640}{97.559}{8.819}%
  \ProofMapArea{theo.1.10}{361.850}{104.454}{97.559}{8.819}%
  \ProofMapArea{theo.1.11}{361.850}{112.171}{97.559}{7.166}%
  \ProofMapArea{theo.1.12}{135.866}{102.525}{97.559}{8.819}%
  \ProofMapArea{theo.1.13}{135.866}{111.895}{97.559}{8.819}%
  \ProofMapArea{theo.1.14}{135.866}{119.612}{97.559}{7.166}%
  \ProofMapArea{theo.1.15}{135.866}{145.933}{97.559}{8.819}%
  \ProofMapArea{theo.1.16}{135.866}{155.303}{97.559}{8.819}%
  \ProofMapArea{theo.1.17}{135.866}{182.726}{97.559}{8.819}%
  \ProofMapArea{theo.1.18}{135.866}{190.443}{97.559}{7.166}%
  \ProofMapArea{theo.1.19}{135.866}{219.932}{97.559}{8.819}%
  \ProofMapArea{theo.1.20}{135.866}{229.303}{97.559}{8.819}%
  \ProofMapArea{theo.1.21}{135.866}{237.020}{97.559}{7.166}%
  \ProofMapArea{theo.1.22}{135.866}{244.737}{97.559}{7.166}%
  \ProofMapArea{theo.1.23}{248.858}{103.490}{97.559}{8.819}%
  \ProofMapArea{theo.1.24}{248.858}{111.206}{97.559}{7.166}%
  \ProofMapArea{theo.1.25}{248.858}{118.923}{97.559}{7.166}%
  \ProofMapArea{theo.1.26}{248.858}{126.640}{97.559}{7.166}%
  \ProofMapArea{theo.1.27}{248.858}{156.406}{97.559}{8.819}%
  \ProofMapArea{theo.1.28}{248.858}{204.085}{97.559}{8.819}%
  \ProofMapArea{theo.1.29}{361.850}{141.661}{97.559}{8.819}%
  \ProofMapArea{theo.1.30}{361.850}{151.031}{97.559}{8.819}%
  \ProofMapArea{theo.1.31}{361.850}{158.748}{97.559}{7.166}%
  \ProofMapArea{theo.1.32}{361.850}{189.340}{97.559}{8.819}%
  \ProofMapArea{theo.1.33}{248.858}{245.977}{97.559}{8.819}%
  \ProofMapArea{theo.1.34}{248.858}{253.694}{97.559}{7.166}%
  \ProofMapArea{theo.1.35}{248.858}{261.411}{97.559}{7.166}%
  \ProofMapArea{theo.1.36}{361.850}{197.057}{97.559}{7.166}%
  \ProofMapArea{theo.1.37}{474.843}{102.525}{97.559}{8.819}%
  \ProofMapArea{theo.1.38}{474.843}{111.895}{97.559}{8.819}%
  \ProofMapArea{theo.1.39}{474.843}{147.724}{97.559}{8.819}%
  \ProofMapArea{theo.1.40}{474.843}{178.592}{97.559}{8.819}%
  \ProofMapArea{theo.1.41}{474.843}{187.962}{97.559}{8.819}%
  \ProofMapArea{theo.1.42}{474.843}{119.612}{97.559}{7.166}%
  \ProofMapArea{theo.1.43}{474.843}{222.826}{97.559}{8.819}%
  \ProofMapArea{theo.1.44}{474.843}{232.197}{97.559}{8.819}%
  \ProofMapArea{theo.1.45}{474.843}{239.914}{97.559}{7.166}%
  \ProofMapArea{theo.1.46}{361.850}{243.497}{97.559}{9.646}%
  \ProofMapArea{theo.1.47}{361.850}{259.206}{97.559}{7.166}%
  \ProofMapArea{theo.1.48}{22.874}{233.299}{97.559}{7.166}%
  \ProofMapArea{theo.1.49}{22.874}{225.582}{97.559}{9.646}%
  \ProofMapArea{theo.1.50}{22.874}{257.828}{97.559}{9.646}%
  \ProofMapArea{theo.2.1}{22.874}{303.992}{97.559}{8.819}%
  \ProofMapArea{theo.2.2}{22.874}{341.888}{97.559}{9.646}%
  \ProofMapArea{theo.2.3}{22.874}{319.701}{97.559}{7.166}%
  \ProofMapArea{theo.2.4}{135.866}{307.575}{97.559}{8.819}%
  \ProofMapArea{theo.2.5}{135.866}{315.292}{97.559}{7.166}%
  \ProofMapArea{theo.2.6}{135.866}{341.888}{97.559}{9.646}%
  \ProofMapArea{theo.2.7}{248.858}{306.748}{97.559}{8.819}%
  \ProofMapArea{theo.2.8}{248.858}{314.465}{97.559}{7.166}%
  \ProofMapArea{theo.2.9}{248.858}{322.182}{97.559}{7.166}%
  \ProofMapArea{theo.2.10}{248.858}{348.915}{97.559}{8.819}%
  \ProofMapArea{theo.2.11}{248.858}{356.632}{97.559}{7.166}%
  \ProofMapArea{theo.2.12}{361.850}{306.335}{97.559}{9.646}%
  \ProofMapArea{theo.2.12}{361.850}{348.915}{97.559}{8.819}%
  \ProofMapArea{theo.2.13}{361.850}{356.632}{97.559}{7.166}%
  \ProofMapArea{theo.2.14}{474.843}{354.014}{97.559}{7.166}%
  \ProofMapArea{theo.3.1}{22.874}{406.241}{97.559}{8.819}%
  \ProofMapArea{theo.3.2}{22.874}{421.951}{97.559}{7.166}%
  \ProofMapArea{theo.3.3}{22.874}{438.349}{97.559}{8.819}%
  \ProofMapArea{theo.3.4}{22.874}{463.154}{97.559}{8.819}%
  \ProofMapArea{theo.3.5}{22.874}{478.863}{97.559}{7.166}%
  \ProofMapArea{theo.3.6}{22.874}{495.675}{97.559}{8.819}%
  \ProofMapArea{theo.3.7}{135.866}{494.986}{97.559}{7.166}%
  \ProofMapArea{theo.3.8}{248.858}{411.753}{97.559}{8.819}%
  \ProofMapArea{theo.3.9}{135.866}{411.202}{97.559}{8.819}%
  \ProofMapArea{theo.3.10}{135.866}{420.573}{97.559}{8.819}%
  \ProofMapArea{theo.3.11}{135.866}{446.479}{97.559}{8.819}%
  \ProofMapArea{theo.3.12}{135.866}{479.276}{97.559}{9.646}%
  \ProofMapArea{theo.3.13}{248.858}{524.338}{97.559}{8.819}%
  \ProofMapArea{theo.3.14}{248.858}{434.077}{97.559}{8.819}%
  \ProofMapArea{theo.3.15}{248.858}{441.794}{97.559}{7.166}%
  \ProofMapArea{theo.3.16}{248.858}{463.016}{97.559}{8.819}%
  \ProofMapArea{theo.3.17}{248.858}{472.386}{97.559}{8.819}%
  \ProofMapArea{theo.3.18}{248.858}{494.021}{97.559}{8.819}%
  \ProofMapArea{saddlepart.3.18a}{286.890}{502.014}{7.992}{7.441}%
  \ProofMapArea{saddlepart.3.18b}{296.535}{502.014}{7.992}{7.441}%
  \ProofMapArea{saddlepart.3.18c}{306.181}{502.014}{7.992}{7.441}%
  \ProofMapArea{saddlepart.3.18d}{315.827}{502.014}{7.992}{7.441}%
  \ProofMapArea{saddlepart.3.18e}{325.472}{502.014}{7.992}{7.441}%
  \ProofMapArea{saddlepart.3.18f}{335.118}{502.014}{7.992}{7.441}%
  \ProofMapArea{theo.3.19}{22.874}{524.751}{210.551}{9.646}%
  \ProofMapArea{theo.4.1}{155.709}{563.887}{71.654}{8.544}%
  \ProofMapArea{theo.4.2}{22.874}{585.384}{97.559}{8.819}%
  \ProofMapArea{theo.4.3}{22.874}{593.101}{97.559}{7.166}%
  \ProofMapArea{theo.4.4}{135.866}{585.246}{97.559}{8.819}%
  \ProofMapArea{theo.4.5}{22.874}{619.146}{97.559}{9.646}%
  \ProofMapArea{theo.4.6}{247.756}{563.887}{55.669}{8.544}%
  \ProofMapArea{theo.4.7}{135.866}{619.146}{97.559}{9.646}%
  \ProofMapArea{theo.4.8}{248.858}{584.833}{97.559}{8.819}%
  \ProofMapArea{theo.4.9}{248.858}{594.204}{97.559}{8.819}%
  \ProofMapArea{theo.4.10}{248.858}{601.920}{97.559}{7.166}%
  \ProofMapArea{theo.4.11}{248.858}{627.414}{97.559}{8.819}%
  \ProofMapArea{theo.4.12}{135.866}{670.546}{210.551}{7.166}%
  \ProofMapArea{theo.4.13}{135.866}{662.829}{210.551}{9.646}%
  \ProofMapArea{theo.4.14}{135.866}{678.263}{210.551}{7.166}%
  \ProofMapArea{theo.5.1}{361.850}{431.046}{210.551}{7.166}%
  \ProofMapArea{theo.5.2}{361.850}{413.131}{210.551}{9.646}%
  \ProofMapArea{theo.5.3}{361.850}{423.329}{210.551}{9.646}%
  \ProofMapArea{theo.5.4}{361.850}{438.763}{210.551}{7.166}%
  \ProofMapArea{theo.5.5}{361.850}{465.772}{97.559}{8.819}%
  \ProofMapArea{theo.5.6}{361.850}{475.142}{97.559}{8.819}%
  \ProofMapArea{theo.5.7}{361.850}{497.329}{97.559}{8.819}%
  \ProofMapArea{theo.5.8}{361.850}{506.699}{97.559}{8.819}%
  \ProofMapArea{theo.5.9}{361.850}{514.416}{97.559}{7.166}%
  \ProofMapArea{theo.5.10}{361.850}{537.842}{97.559}{9.646}%
  \ProofMapArea{theo.5.11}{474.843}{468.803}{97.559}{8.819}%
  \ProofMapArea{theo.5.12}{474.843}{478.174}{97.559}{8.819}%
  \ProofMapArea{theo.5.13}{474.843}{485.891}{97.559}{7.166}%
  \ProofMapArea{theo.5.14}{474.843}{553.001}{97.559}{7.166}%
  \ProofMapArea{theo.5.15}{474.843}{521.306}{97.559}{9.646}%
  \ProofMapArea{theo.5.16}{361.850}{577.254}{210.551}{9.646}%
  \ProofMapArea{theo.5.17}{361.850}{626.587}{97.559}{9.646}%
  \ProofMapArea{theo.5.18}{474.843}{625.347}{97.559}{7.166}%
  \ProofMapArea{theo.5.19}{474.843}{640.505}{97.559}{7.166}%
  \ProofMapArea{theo.5.20}{474.843}{655.663}{97.559}{7.166}%
  \ProofMapArea{theo.6.1}{22.874}{795.946}{549.528}{28.387}%
  \ProofMapArea{theo.6.2}{22.874}{817.305}{185.748}{9.646}%
  \ProofMapArea{theo.6.3}{22.874}{825.022}{185.748}{7.166}%
  \ProofMapArea{theo.6.4}{222.126}{816.065}{155.433}{7.166}%
  \ProofMapArea{theo.6.5}{222.126}{823.782}{155.433}{7.166}%
  \ProofMapArea{intro.energy}{197.047}{839.492}{79.921}{9.095}%
  \ProofMapArea{appendix.A}{391.063}{815.790}{181.339}{10.473}%
  \ProofMapArea{appdef.1}{395.472}{824.885}{36.654}{7.993}%
  \ProofMapArea{appdef.2}{436.260}{824.885}{36.654}{7.993}%
  \ProofMapArea{appdef.3}{477.047}{824.885}{36.654}{7.993}%
  \ProofMapArea{theo.6.1}{22.874}{754.881}{143.307}{39.411}%
  \ProofMapArea{theo.6.1}{180.512}{754.881}{234.252}{39.411}%
  \ProofMapArea{theo.6.1}{429.094}{754.881}{143.307}{39.411}%
  \put(0pt,-836bp){\makebox[\paperwidth][c]{\sffamily\footnotesize\thepage}}%
}
\null\clearpage
\endgroup

\subsection*{Stellar models and earlier work}\addcontentsline{toc}{section}{Stellar models and earlier work}

Lane (1870) \cite{Lane} asked what temperature the Sun would need if it consisted of hot gas held together by its own gravity. Emden (1907) \cite[Chs.~2, 5, 10]{Emden} developed a systematic theory of polytropic gas spheres, including models of infinite radius. In modern notation one assumes a pressure--density relation \(P=K\rho^{1+1/n}\) with \(K>0,\ n>0\). Mass conservation and hydrostatic equilibrium then give \eqref{eq:le} after the central density and a length scale are absorbed into the variables \cite[Sec.~2]{Y}. The first positive zero, when it exists, marks the surface where the density vanishes. For \(n=1\) the surface lies at \(\xi=\pi\). For \(n=5\) the density stays positive at every finite radius.

Let \(\rho_c\) denote the central density, \(M(r)\) the mass inside radius \(r\) and \(G\) the gravitational constant. The stellar model starts from the mass of a spherical shell and the balance of pressure and gravity,

\[
 \frac{dM}{dr}=4\pi r^2\rho,\qquad
 \frac{dP}{dr}=-\frac{GM\rho}{r^2}.
\]

Multiply the second equation by \(r^2/\rho\), differentiate, and use the first one. For \(n>0\), the substitution \(\rho=\rho_c\theta^n\) gives

\[
 \frac{1}{r^2}\frac{d}{dr}\left(\frac{r^2}{\rho}\frac{dP}{dr}\right)
 =-4\pi G\rho,\qquad
 \frac{1}{\rho}\frac{dP}{dr}=(n+1)K\rho_c^{1/n}\frac{d\theta}{dr}.
\]

Set \(r=a\xi\) with \(a^2=(n+1)K\rho_c^{1/n-1}/(4\pi G)\). The constants cancel, giving \eqref{eq:le}. We treat \(n=0\) directly in the resulting dimensionless equation.

Roxburgh and Stockman \cite[eqs.~(1)--(3)]{R} trace the three classical solutions to Ritter (1880) and Schuster (1883). Fowler (1930) \cite[pp.~67--73]{Fowler} studied the regular solutions alongside other families, characterizing the arrangement and asymptotic forms of the solution curves. Even at a fixed index, changing the conditions can change the functions that enter an exact formula. Mach (2012) \cite{Mach} classified all real solutions for \(n=5\), using Jacobi and Weierstrass elliptic functions in the general case. The central conditions in \eqref{eq:le} select a member of this family that requires only a square root.

At \(n=5\), Chavanis (2002) \cite[arXiv version, eqs.~(15)--(17), (20)]{Chav} showed that the Milne variables satisfy \(U+3V=3\) along the regular orbit (Proposition~\ref{pr:axesline}). Bludman and Kennedy (2011) \cite[eqs.~(55), (57)]{BK} derived a conservation law from scaling symmetry. Their \(G_5/C\) is the energy \(E\) on the next page, where we recover the line from \(E=0\).

Roxburgh and Stockman (1999) \cite{R} derived recurrences for the central series and compared expansions in radius with expansions in the two-thirds power of enclosed mass. The radius of convergence matters here. At \(n=5\), for example, the regular profile is smooth all along the real axis, yet branch points at \(\xi=\pm i\sqrt{3}\) limit the central Taylor series to a radius of convergence of \(\sqrt{3}\). Hunter (2001) \cite{Hunter} investigated singularities of this kind and used an Euler transformation to extend the reach of the series. Yip, Chan and Leung (2017) \cite{Y} rescaled the radius to fix the surface at a common coordinate. Perturbations about the exact \(n=0,1\) models then gave approximations for the profile, radius and mass.

Yip et al.\ \cite[Sec.~1]{Y} list these three indices as the ones with known elementary formulas. To exclude the other indices we need two tools. Moulin Ollagnier \cite{M,Mc} studied invariant algebraic curves of polynomial systems, and Srinivasan \cite{S,Sc} studied differential subfields of Liouvillian extensions. We prove the curve classification needed here in Theorem~\ref{th:axes}. Theorem~\ref{th:tower} supplies the field-theoretic argument that transfers this information to one particular solution.

\clearpage
\subsection*{\hypertarget{intro.energy}{What makes \(n=0,1,5\) special?}}\label{intro:energy}
\addcontentsline{toc}{section}{What makes n = 0, 1, 5 special?}

For \(n=0\), the term \(\theta^n\) is constant and we can integrate \((\xi^2\theta'(\xi))'=-\xi^2\) twice. For \(n=1\), the equation is linear. Setting \(w(\xi)=\xi\theta(\xi)\) gives \(w''(\xi)+w(\xi)=0\). The central conditions give the two solutions
\[
 \theta_0(\xi)=1-\frac{\xi^2}{6},\qquad
 \theta_1(\xi)=\frac{\sin\xi}{\xi}.
\]
For \(n=5\) the equation remains nonlinear. Why does a square root suffice?

\stephead{Where the exponent \(5\) comes from.}
For \(\xi>0\) put \(t=\log\xi\) and use a dot for differentiation with respect to \(t\). Write \(\theta(\xi)=\xi^{-a}y(t)\). Since \(dt/d\xi=1/\xi\), we have
\[
 \theta''(\xi)+\frac{2}{\xi}\theta'(\xi)
 =\xi^{-a-2}\bigl(\ddot y+(1-2a)\dot y+a(a-1)y\bigr).
\]
Choose \(a=1/2\) to eliminate the first derivative. The differential terms then carry a factor \(\xi^{-5/2}\), while \(\theta^n\) carries a factor \(\xi^{-n/2}\). Multiplying the equation by \(\xi^{5/2}\) gives
\[
 \ddot y-\frac14 y+e^{(5-n)t/2}y^n=0.
\]
The coefficient of \(y^n\) is independent of \(t\) precisely when \(n=5\).

\stephead{The energy selected by the central conditions.}
Take \(n=5\). Multiplying the equation by \(\dot y\) gives
\[
 \frac{dE}{dt}=\dot y\left(\ddot y-\frac14y+y^5\right)=0,\qquad
 E=\frac12\dot y^{\,2}-\frac18y^2+\frac16y^6.
\]
Thus the energy \(E\) of the transformed mechanical system is constant. The limit \(\xi\to0^+\) corresponds to \(t\to-\infty\). Since \(\theta(0)=1\) and \(\theta'(0)=0\),
\[
 y(t)=\sqrt{\xi}\,\theta(\xi)\longrightarrow0,\qquad
 \dot y(t)=\sqrt{\xi}\left(\frac12\theta(\xi)+\xi\theta'(\xi)\right)\longrightarrow0.
\]
Hence \(E\) tends to zero. Being constant, it vanishes along the entire solution.

\stephead{Zero energy and the invariant line.}
By Proposition~\ref{pr:phase}, when \(n=5\) the phase variables are
\[
 U=-\frac{\xi\theta(\xi)^5}{\theta'(\xi)},\qquad
 V=-\frac{\xi\theta'(\xi)}{\theta(\xi)}.
\]
Substituting \(y,\dot y\) into \(E\) and writing \(\theta=\theta(\xi)\) gives
\[
 E=\frac{\xi^2\theta\theta'}{2}+\frac{\xi^3(\theta')^2}{2}+\frac{\xi^3\theta^6}{6}
   =-\frac{\xi^2\theta\theta'}{6}\,(U+3V-3).
\]
For \(\xi>0\) with \(\theta\theta'\ne0\), the condition \(E=0\) is equivalent to \(U+3V=3\). This is the invariant line of Proposition~\ref{pr:axesline}. On that line, \eqref{eq:lv} gives \(\xi\,dV/d\xi=V(U+V-1)=2V(1-V)\). Separating variables and applying the central conditions as in Example~\ref{ex:line} yields
\[
 V=\frac{\xi^2}{3+\xi^2},\qquad \theta_5(\xi)=\left(1+\frac{\xi^2}{3}\right)^{-1/2}.
\]
This explains how to obtain the three elementary solutions. The main theorem also excludes every elementary representation of the regular central solution at any other index.

\clearpage
\section{Central conditions and classes of functions}\label{sec:center}

\subsection*{Regular central solutions}\addcontentsline{toc}{subsection}{Regular central solutions}

\begin{notation}[Open disks and the choice of a power]
For \(a\in\C\) and \(r>0\), write
\[
 B_r(a)=\{\xi\in\C:|\xi-a|<r\},\qquad
 B_r^*(a)=B_r(a)\setminus\{a\}
\]
for the open disk of radius \(r\) about \(a\) and the same disk with its centre removed. A prime denotes differentiation with respect to \(\xi\). For real \(n\ge0\), define the power \(z^n\) near \(1\) by
\[
 z^n=\exp(n\log z),\qquad
 \log z=\sum_{j=1}^{\infty}\frac{(-1)^{j-1}}{j}(z-1)^j
 \qquad (z\in B_1(1)).
\]
In particular, \(\log 1=0\) and \(1^n=1\).
\end{notation}

\begin{defn}[Regular central solution]\label{def:center}
Fix \(n\in[0,\infty)\). Let \(U\) be an open subset of the complex plane \(\C\) with \(0\) in \(U\). A function \(\theta\colon U\to\C\) is a \textbf{regular central solution} of the Lane--Emden equation of index \(n\) if there exists \(r>0\) such that \(B_r(0)\subseteq U\) and the following three conditions hold.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\setlength{\itemsep}{.35em}
\item \textbf{Regularity.} For some sequence \((a_k)_{k\ge0}\) of complex numbers, \(\theta\) has the convergent power series representation
\[
  \theta(\xi)=\sum_{k=0}^{\infty}a_k\xi^k
  \qquad (\xi\in B_r(0)).
\]
\item \textbf{Central conditions.} \(\theta(0)=1\) and \(\theta'(0)=0\).
\item \textbf{Differential equation.} We have \(\theta(B_r(0))\subseteq B_1(1)\) and
\begin{equation}\label{eq:le}
 \theta''(\xi)+\frac{2}{\xi}\theta'(\xi)+\theta(\xi)^n=0
 \qquad (\xi\in B_r^*(0)).
\end{equation}

\end{enumerate}
We identify two such solutions if, for some \(\rho>0\), they agree on \(B_\rho(0)\).
\end{defn}

\begin{remk}[Choosing the radius]
We may decrease \(r\) in Definition~\ref{def:center}. By (i) and (ii), \(\theta\) is continuous at the origin and \(\theta(0)=1\). For sufficiently small \(r\) we have \(\theta(B_r(0))\subseteq B_1(1)\), so the logarithm defined above gives the power in (iii).
\end{remk}

\begin{exam}[The solution for \(n=0\) and the role of the equation]\label{ex:zero}
The polynomial \(\theta(\xi)=1-\xi^2/6\) satisfies (i), and \(\theta'(\xi)=-\xi/3\) gives (ii). For \(r=1\) we have \(|\theta(\xi)-1|<1/6\) and, when \(0<|\xi|<1\),
\[
 -\frac13+\frac{2}{\xi}\left(-\frac{\xi}{3}\right)+1=0 .
\]
This verifies (iii). The constant function \(\theta\equiv1\) satisfies (i) and (ii) but gives \(1\) on the left of \eqref{eq:le}, so it fails (iii).

For the polynomial solution, we cannot evaluate \(2\theta'(\xi)/\xi\) by substituting \(\xi=0\) directly. Yet for \(\xi\ne0\) we have \(2\theta'(\xi)/\xi=-2/3\). Assigning the same value \(-2/3\) at the origin gives a constant function. We say that \(2\theta'(\xi)/\xi\) \textbf{extends holomorphically to the centre}.
\end{exam}

\subsection*{What it means to extend to the centre}\addcontentsline{toc}{subsection}{What it means to extend to the centre}

\begin{defn}[Holomorphic functions and extensions]\label{sec:extend}
At a point \(a\), a function \(f\) is \textbf{holomorphic} if it is the sum of a convergent power series in \(\xi-a\) on some neighbourhood of \(a\).

A function \(f\colon B_r^*(a)\to\C\)
\textbf{extends holomorphically to \(a\)} if there are \(0<\rho\le r\) and complex coefficients \(c_0,c_1,\ldots\) such that
\[
 \widetilde f(\xi)=\sum_{k=0}^{\infty}c_k(\xi-a)^k
 \quad(\xi\in B_\rho(a)),\qquad
 \widetilde f(\xi)=f(\xi)
 \quad(\xi\in B_\rho^*(a)).
\]
The series on the left must converge throughout the disk. We call \(\widetilde f\) a \textbf{holomorphic extension} of \(f\). Its value at the missing point is \(\widetilde f(a)=c_0\).
\end{defn}

\begin{notation}[Remainder terms]
For \(f\) holomorphic at zero, we write \(f(\xi)=O(\xi^k)\) if there is a function \(g\) holomorphic at zero such that \(f(\xi)=\xi^k g(\xi)\). Equivalently, every coefficient of degree less than \(k\) vanishes.
\end{notation}

\begin{exam}[Extending \(\sin\xi/\xi\)]\label{sec:sinc}
The quotient \(\sin\xi/\xi\) in the solution also extends to the centre. Indeed, for \(\xi\ne0\),
\[
 \frac{\sin\xi}{\xi}
 =\frac{1}{\xi}\left(\xi-\frac{\xi^3}{3!}+\frac{\xi^5}{5!}-\cdots\right)
 =1-\frac{\xi^2}{3!}+\frac{\xi^4}{5!}-\cdots .
\]
The last series also converges at \(\xi=0\). Take this series as \(\widetilde f\). Its constant term is \(1\) and its linear coefficient is \(0\), giving \(\widetilde f(0)=1\) and \(\widetilde f'(0)=0\). Thus the extension satisfies both central conditions.
\end{exam}

\begin{remk}[Uniqueness of the value and limits along the real axis]
If an extension exists, continuity forces \(\widetilde f(a)=\lim_{\xi\to a}f(\xi)\). A limit along the real axis alone is insufficient. Take \(f(\xi)=e^{-1/\xi^2}\). As real \(x\) tends to \(0\), we have \(f(x)\to0\) on the real axis, whereas \(f(ix)=e^{1/x^2}\to\infty\) on the imaginary axis. Thus \(f\) has no continuous extension to zero and hence no holomorphic extension. In the sine example the power series converges on a full disk about zero.
\end{remk}

\subsection*{How to test a quotient}\addcontentsline{toc}{subsection}{How to test a quotient}

\begin{exam}[Two quotients with different limits]
Both quotients give \(0/0\) on direct substitution. The first, \(\xi^2/\xi=\xi\), extends holomorphically to zero. The second, \(\xi/\xi^2=1/\xi\), diverges because a factor \(\xi\) remains in the denominator after cancellation.
\end{exam}

\begin{propn}[Criterion for extending a quotient]\label{sec:cancel}
Let \(p,q\) be holomorphic at zero, with \(q\) not identically zero. If \(p\) vanishes identically, its quotient by \(q\) extends as zero. Otherwise let \(m,n\) be the orders of the first nonzero terms of \(p,q\), respectively, and write
\[
 p(\xi)=\xi^m A(\xi),\qquad q(\xi)=\xi^n B(\xi),
 \qquad A(0)B(0)\ne0.
\]
Then \(p/q\) extends holomorphically to zero if and only if \(m\ge n\).
\end{propn}
\begin{proof}
The case \(p\equiv0\) is immediate. Assume \(p\not\equiv0\).

First, \(1/B\) is holomorphic at zero since \(B(0)\ne0\). Indeed, write \(B(\xi)=B(0)(1+h(\xi))\). Since \(h(0)=0\), we have near zero
\[
 \frac{1}{B(\xi)}=\frac{1}{B(0)}\sum_{j=0}^{\infty}(-h(\xi))^j .
\]
To regroup by powers of \(\xi\), write \(h=\sum_{k\ge1}h_k\xi^k\) and take \(r>0\) small enough that \(s=\sum_{k\ge1}|h_k|r^k<1\). For \(|\xi|\le r\), the sum of the absolute values of all expanded terms is bounded by \(\sum_{j\ge0}s^j/|B(0)|\).

For \(\xi\ne0\) we can write \(p/q=\xi^{m-n}A/B\). The factor \(A/B\) is holomorphic with value \(A(0)/B(0)\ne0\) at zero. If \(m>n\) the extension has value \(0\), and if \(m=n\) it has value \(A(0)/B(0)\). If \(m<n\) the modulus tends to infinity, precluding even a continuous extension.
\end{proof}

\begin{corol}[The derivative term in the Lane--Emden equation]\label{cor:regular}
If \(\theta\) is holomorphic at zero and \(\theta'(0)=0\), then \(2\theta'/\xi\) extends holomorphically to zero with value \(2\theta''(0)\).
\end{corol}
\begin{proof}
Write the series for \(\theta\) as \(a_0+a_2\xi^2+a_3\xi^3+\cdots\). Since the linear term vanishes,
\[
 \frac{2}{\xi}\theta'(\xi)=4a_2+6a_3\xi+\cdots .
\]
The right side converges at zero and its constant term is \(4a_2=2\theta''(0)\).
\end{proof}

\subsection*{The field axioms}\addcontentsline{toc}{subsection}{The field axioms}

\begin{defn}[Field]\label{def:field}
Let \(K\) be a set with two maps \(+,\ \cdot\colon K\times K\to K\) and distinct elements \(0,1\in K\). Write \(a\cdot b\) as \(ab\). We call \((K,+,\cdot,0,1)\) a \textbf{field} if all the following axioms hold. The identities apply to every \(a,b,c\in K\).

\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
 \text{Associativity} &(a+b)+c=a+(b+c)& (ab)c=a(bc)\\[2pt]
 \text{Commutativity} &a+b=b+a & ab=ba\\[2pt]
 \text{Identities} &a+0=a & a1=a\\[2pt]
 \text{Distributivity} &\multicolumn{2}{l}{a(b+c)=ab+ac}
\end{array}
\]

In addition, additive and multiplicative inverses must exist as follows.

\[
 \begin{aligned}
 &\forall a\in K\quad &&\exists b\in K\quad &&a+b=0,\\
 &\forall a\in K\setminus\{0\}\quad &&\exists c\in K\quad &&ac=1 .
 \end{aligned}
\]
A subset \(K\) of a field \(L\) is a \textbf{subfield} if it contains \(0,1\) and is a field under the operations inherited from \(L\). We then call \(L\) an \textbf{extension field} of \(K\).
\end{defn}

\begin{remk}[Closure and notation for inverses]
Both operations have codomain \(K\), so for \(a,b\in K\) the sum \(a+b\) and product \(ab\) belong to \(K\). Inverses are unique. If \(ac=ac'=1\) then \(c=c(ac')=(ca)c'=c'\). Likewise, \(a+b=a+b'=0\) implies \(b=b+(a+b')=(b+a)+b'=b'\). Write the inverses as \(-a,\ a^{-1}\) and put \(x-a=x+(-a)\) and, for \(a\ne0\), \(x/a=xa^{-1}\).
\end{remk}

\subsection*{Constructing fractions of polynomials}\addcontentsline{toc}{subsection}{Constructing fractions of polynomials}

\begin{defn}[Polynomials and coefficients]\label{def:poly}
Write \(K[\xi]\) for the polynomials in \(\xi\) over a field \(K\). Two polynomials are equal if their coefficients agree in every degree. We denote the coefficient of \(\xi^k\) in \(P\) by \([\xi^k]P\), also for power series. The degree of a nonzero polynomial is the largest exponent with nonzero coefficient. A polynomial of positive degree is irreducible over \(K\) if it has no factorisation into two polynomials of positive degree over \(K\).

For \(P,Q\) denote the coefficients of \(\xi^j\) by \(p_j,q_j\), using \(0\) for missing terms. Define the coefficients of \(\xi^k\) in their sum and product by
\[
 [\xi^k](P+Q)=p_k+q_k,\qquad
 [\xi^k](PQ)=\sum_{i+j=k}p_iq_j .
\]
The indices are nonnegative integers. We shall often take \(R=\C[\xi]\).
\end{defn}

\begin{lem}[Multiplication and cancellation of polynomials]\label{lem:cancel}
Addition and multiplication in \(K[\xi]\) satisfy the associative, commutative and distributive laws. For nonzero polynomials \(P,Q\),
\[
 PQ\ne0,\qquad \deg(PQ)=\deg P+\deg Q .
\]
Consequently \(B\ne0\) and \(AB=CB\) imply \(A=C\).
\end{lem}
\begin{proof}
Apply the field axioms to the finite coefficient sums. For instance, if \(S\) has coefficients \(s_j\), then in \((PQ)S\) and \(P(QS)\) the coefficient of degree \(k\) is \(\sum_{i+j+\ell=k}p_iq_js_\ell\). The constant polynomials \(0,1\) give the identities. Negating each coefficient gives the additive inverse.
If nonzero \(P,Q\) have leading terms \(p_m\xi^m,q_n\xi^n\), their product has leading term \(p_mq_n\xi^{m+n}\) with \(p_mq_n\ne0\). This gives the degree formula. If \((A-C)B=0\) and \(B\ne0\), the product of nonzero polynomials being nonzero forces \(A-C=0\).
\end{proof}

\begin{exam}[The zero polynomial and a zero of a polynomial]
The polynomial \(\xi\) vanishes at zero, yet its linear coefficient is \(1\). The equation \(\xi Q=1\) has no polynomial solution \(Q\). For \(Q=0\) the left side vanishes, and for \(Q\ne0\) its degree is at least \(1\).
\end{exam}

\begin{defn}[Equivalence relations and classes]\label{def:equiv}
A relation \(\sim\) on \(S\) is an \textbf{equivalence relation} if for all \(x,y,z\in S\) it is reflexive (\(x\sim x\)), symmetric (\(x\sim y\Rightarrow y\sim x\)) and transitive (\(x\sim y,\ y\sim z\Rightarrow x\sim z\)). The \textbf{equivalence class} of \(x\) is \([x]=\{y\in S:x\sim y\}\). Each member is a \textbf{representative}. Write \(S/{\sim}\) for the set of classes.
\end{defn}

\begin{lem}[An equivalence relation on pairs representing fractions]\label{lem:equiv}
Put \(R=\C[\xi]\) and \(S=\{(P,Q)\in R^2:Q\ne0\}\). The following relation on \(S\) is an equivalence relation.
\[
 (P,Q)\sim(A,B)\quad\Longleftrightarrow\quad PB=AQ .
\]
Two pairs belong to the same class exactly when they are related.
\end{lem}
\begin{proof}
Reflexivity follows from \(PQ=PQ\), and symmetry from reading \(PB=AQ\) backwards. For transitivity, suppose \((P,Q)\sim(A,B)\) and \((A,B)\sim(C,D)\). Then

\[
 (PD)B=(PB)D=(AQ)D=(AD)Q=(CQ)B .
\]

Cancel \(B\ne0\) by Lemma~\ref{lem:cancel} to obtain \(PD=CQ\). Hence \((P,Q)\sim(C,D)\). Now let \(u,v,w\in S\). If \(u\sim v\), symmetry and transitivity give \(u\sim w\iff v\sim w\). Thus \(u,v\) have the same class. Conversely, if the classes agree, reflexivity puts \(v\) in the class of \(v\) and hence in that of \(u\). Therefore \(u\sim v\).
\end{proof}

\begin{defn}[Rational function]\label{def:frac}
Write \((P,Q)\) for the pair in Lemma~\ref{lem:equiv} and \(P/Q\) for its equivalence class, called a \textbf{rational function}. The set of all such classes is \(\C(\xi)=S/{\sim}\).
\end{defn}

\begin{exam}[Two fractions representing the same rational function]
When constructing rational numbers, the integer pairs \((1,2)\) and \((2,4)\) represent the same number \(1/2\). Similarly, \((\xi^2-1)/(\xi-1)=(\xi+1)/1\) expresses the polynomial identity \(\xi^2-1=(\xi+1)(\xi-1)\). This comparison requires no evaluation at \(\xi=1\).
\end{exam}

\Needspace{9\baselineskip}
\begin{propn}[The field of rational functions]\label{pr:field}
Define addition and multiplication in \(\C(\xi)\) by

\begin{equation}\label{eq:fracops}
 \frac{P}{Q}+\frac{A}{B}=\frac{PB+AQ}{QB},\qquad
 \frac{P}{Q}\cdot\frac{A}{B}=\frac{PA}{QB}.
\end{equation}

These operations are independent of the representatives, and \(\bigl(\C(\xi),+,\cdot,0/1,1/1\bigr)\) is a field in the sense of Definition~\ref{def:field}.
\end{propn}
\begin{proof}

\textbf{Well-defined operations.}\enspace If \(Q,B\ne0\) then \(QB\ne0\), so both right sides represent rational functions. For alternative representatives of the two fractions, Definition~\ref{def:frac} gives

\[
 \frac{P}{Q}=\frac{P_1}{Q_1},\qquad
 \frac{A}{B}=\frac{A_1}{B_1}
 \quad\Longrightarrow\quad
 PQ_1=P_1Q,\qquad AB_1=A_1B .
\]

Using these two polynomial identities, cross multiplication for the sum and product gives

\begin{align*}
 (PB+AQ)Q_1B_1
   &=(PQ_1)BB_1+(AB_1)QQ_1\\
   &=(P_1Q)BB_1+(A_1B)QQ_1\\
   &=(P_1B_1+A_1Q_1)QB,\\
 (PA)Q_1B_1&=(PQ_1)(AB_1)=(P_1A_1)QB .
\end{align*}

By Definition~\ref{def:frac} the sum and product are independent of the representatives. Thus \eqref{eq:fracops} defines two maps \(\C(\xi)\times\C(\xi)\to\C(\xi)\).

\stephead{Associativity, commutativity and distributivity.}Take \(x=P/Q,\ y=A/B,\ z=C/D\). Commutativity of polynomial addition and multiplication shows that exchanging \(x\) and \(y\) in \eqref{eq:fracops} preserves both results. With either placement of parentheses, the sum and product of the three elements are

\begin{align*}
 (x+y)+z&=\frac{PBD+AQD+CQB}{QBD}=x+(y+z),\\
 (xy)z&=\frac{PAC}{QBD}=x(yz).
\end{align*}

For distributivity, cancel the common nonzero factor \(Q\) from numerator and denominator in the sum below.

\[
 xy+xz=\frac{PAQD+PCQB}{Q^2BD}
       =\frac{P(AD+CB)}{QBD}=x(y+z).
\]

\stephead{Identities and inverses.}The classes \(0/1\) and \(1/1\) are distinct by Definition~\ref{def:frac}, since their equality would imply equality of the constant polynomials \(0\) and \(1\). Formula \eqref{eq:fracops} gives

\[
 x+\frac01=\frac P Q,\qquad
 x\cdot\frac11=\frac P Q,\qquad
 x+\frac{-P}{Q}=\frac{0}{Q^2}=\frac01 .
\]

Also \(P/Q=0/1\) holds exactly when \(P=0\). Thus \(x\ne0/1\) implies \(P\ne0\), so \(Q/P\) is a rational function and

\[
 x\cdot\frac Q P=\frac{PQ}{QP}=\frac11 .
\]

This verifies every field axiom.
\end{proof}

\begin{corol}[Embedding polynomials in the rational function field]\label{cor:embed}
The map \(\C[\xi]\to\C(\xi),\ P\mapsto P/1\) is injective and preserves sums and products.
\end{corol}
\begin{proof}
Set \(Q=B=1\) in \eqref{eq:fracops} to verify the two operations. Injectivity follows because \(P/1=A/1\) implies \(P=A\).
\end{proof}

\begin{remk}[What a nonzero denominator means]
Identify \(P\) with \(P/1\) and view complex numbers as constant polynomials, writing \(\C\subseteq\C[\xi]\subseteq\C(\xi)\). For instance, \(\xi\) has inverse \(1/\xi\) outside \(\C[\xi]\) but in \(\C(\xi)\) because the denominator \(\xi\) is a nonzero polynomial. The function \(1/\xi\) is still undefined at zero.
\end{remk}

\subsection*{Where to compare a formula with the solution}\addcontentsline{toc}{subsection}{Where to compare a formula with the solution}

\begin{remk}[A formula with no value at the centre]
For \(n=1\) the solution \(\theta_1\) of Proposition~\ref{pr:three} is defined at the origin, although the formula \(\sin\xi/\xi\) cannot be evaluated by putting \(\xi=0\). We say the formula represents the solution because the two agree around a nearby point \(a\ne0\). In mathematical language, they have the same \textbf{germ} at \(a\).
\end{remk}

\begin{defn}[The germ of a function at \(a\)]\label{sec:germ}
Fix a complex number \(a\). For functions defined near \(a\), say \(f,g\), put
\[
 f\sim_a g
 \quad\Longleftrightarrow\quad
\exists r>0\ \ \forall \xi\in B_r(a),\quad f(\xi)=g(\xi).
\]
Here \(B_r(a)\) lies in both domains. Equality gives reflexivity and symmetry. Taking the smaller of two radii proves transitivity. Thus \(\sim_a\) is an equivalence relation (Definition~\ref{def:equiv}). All functions related to \(f\) form one equivalence class, the \textbf{germ} at \(a\) of \(f\), denoted by \([f]_a\). For real variables we use open intervals in place of disks.
\end{defn}

\Needspace{21\baselineskip}
\begin{exam}[Germs of \(x\) and \(|x|\)]\label{ex:germ}
Consider the real functions \(f(x)=x,\ g(x)=|x|\). Equality of their \textbf{germs} at \(a\) means that the graphs coincide throughout some open interval centred at \(a\). Equality at the single point \(a\) is insufficient. The black dot marks the point \(a\), and the shaded band marks an interval around it.
\begin{center}
\definecolor{fgblue}{HTML}{155E8B}
\definecolor{ggred}{HTML}{B94115}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[fgblue,line width=1.5pt] (0,0)--(.83,0);
\node[anchor=west] at (.93,0){\(f(x)=x\)};
\draw[ggred,line width=1.5pt,dash pattern=on 4pt off 3pt] (4,0)--(4.83,0);
\node[anchor=west] at (4.93,0){\(g(x)=|x|\)};
\end{tikzpicture}\par\smallskip
\begin{tikzpicture}[x=1.93cm,y=1.02cm,font=\small]
\foreach \off/\a/\col in {0/1/fgblue,8.15/0/ggred}{
\begin{scope}[xshift=\off cm]
\fill[\col!10] ({\a-.5},-1.24) rectangle ({\a+.5},2.06);
\foreach \b in {-.5,.5}{\draw[\col!60,densely dotted] ({\a+\b},-1.24)--({\a+\b},2.06);}
\draw[->,black!75] (-1.27,0)--(2.24,0) node[right] {\(x\)};
\draw[->,black!75] (0,-1.28)--(0,2.19) node[above] {\(y\)};
\foreach \t in {-1,1,2}{\draw (\t,.055)--(\t,-.055) node[below=1pt] {\(\t\)};}
\node[anchor=north west,inner sep=2.5pt] at (0,0) {\(0\)};
\draw[fgblue,line width=1.6pt] (-1.16,-1.16)--(2.0,2.0);
\draw[ggred,line width=1.55pt,dash pattern=on 4.5pt off 4pt] (-1.16,1.16)--(0,0)--(2.0,2.0);
\fill[black] (\a,\a) circle (2.1pt);
\end{scope}}
\node at (.45,-1.68) {$\boldsymbol{a=1}$\quad Same germ};
\node at (4.68,-1.68) {$\boldsymbol{a=0}$\quad Different germs};
\end{tikzpicture}
\end{center}
\noindent
In the left panel, throughout the interval \(1/2<x<3/2\), for instance, \(f(x)=g(x)\). In the right panel \(f(0)=g(0)=0\). Yet for negative \(x\) arbitrarily close to zero we have \(f(x)=x\ne-x=g(x)\). Every open interval about zero contains such points.
Hence \([f]_1=[g]_1\) whereas \([f]_0\ne[g]_0\).
\end{exam}

\begin{exam}[Different formulas and domains]
Consider the two functions
\[
 F(\xi)=\frac{1}{1-\xi}\quad(\xi\ne1),\qquad
 G(\xi)=\sum_{k=0}^\infty \xi^k\quad(|\xi|<1).
\]
By the geometric series formula, for \(|\xi|<1\) we have \(F(\xi)=G(\xi)\). Hence \([F]_0=[G]_0\). The fact that \(F(2)\) exists while \(G(2)\) is undefined has no bearing on this comparison at the origin.
\end{exam}

\begin{exam}[Identical central data and distinct germs]
Compare the solutions for \(n=0,1\) in Proposition~\ref{pr:three} at zero, using the extension in Example~\ref{sec:sinc} for the latter.
\[
 \theta_0(\xi)=1-\frac{\xi^2}{6},\qquad
 \theta_1(\xi)=1-\frac{\xi^2}{6}+\frac{\xi^4}{120}+\cdots .
\]
Both have value \(1\) and slope \(0\) at the centre. Agreement near zero would force equal fourth derivatives there. The coefficients of \(\xi^4\) give \(\theta_0^{(4)}(0)=0\) and \(\theta_1^{(4)}(0)=4!/120=1/5\), respectively. Thus \([\theta_0]_0\ne[\theta_1]_0\).
\end{exam}

\begin{defn}[Meromorphic germs]\label{def:mer}
A \textbf{holomorphic germ} at \(a\) is the germ of a function holomorphic there. Given holomorphic germs \(p,q\), a quotient \(p/q\) with \(q\) a nonzero germ is a \textbf{meromorphic germ}. Write \(\mathcal M_a\) for the set of such germs. Test equality by cross multiplication.
\end{defn}

\begin{propn}[The field of meromorphic germs]\label{pr:mer}
Under ordinary addition and multiplication, \(\mathcal M_a\) is a field containing \(\C(\xi)\) as a subfield.
\end{propn}
\begin{proof}
We add and multiply holomorphic germs on a common small disk. Changing representatives gives the same result on a sufficiently small disk. In the product of two nonzero series the leading coefficients have nonzero product. This permits cancellation, so the proofs of Lemma~\ref{lem:equiv} and Proposition~\ref{pr:field} apply. A nonzero polynomial remains nonzero when rewritten in powers of \(\xi-a\) and thus gives a nonzero germ. Hence distinct rational functions remain distinct in \(\mathcal M_a\).
\end{proof}

\subsection*{Adjoining a function to a field}\addcontentsline{toc}{subsection}{Adjoining a function to a field}

\begin{defn}[Adjoining an element and algebraicity]\label{def:adj}
Let \(L\) be a field, \(K\) a subfield and \(t\in L\). The smallest subfield containing \(K\) and \(t\) inside \(L\) is denoted by \(K(t)\). We say that we \textbf{adjoin} to \(K\) the element \(t\). If \(P(t)=0\) for some nonzero polynomial \(P(T)\in K[T]\), we call \(t\) \textbf{algebraic} over \(K\). Otherwise it is \textbf{transcendental}.
\end{defn}

\begin{lem}[The elements of a simple extension]\label{lem:adj}
Under the assumptions of Definition~\ref{def:adj}, there exists a smallest subfield of \(L\) containing \(K\) and \(t\), and it is given by
\[
 K(t)=\left\{\frac{P(t)}{Q(t)}\ \middle|\ P,Q\in K[T],\ Q(t)\ne0\right\}.
\]
Its elements are precisely those obtainable from elements of \(K\) and \(t\) by finitely many arithmetic operations. At each division the divisor must be nonzero.
\end{lem}

\stephead{A point about notation.}
Using \(T\) as the variable in Definition~\ref{def:poly}, we write \(K[T]\) for all polynomials in \(T\) with coefficients in \(K\). The lower-case letter \(t\) denotes a fixed element of \(L\). For instance, take the field of rational numbers \(K=\mathbb Q\), the field of real numbers \(L=\mathbb R\), and \(t=\sqrt{2}\). The polynomial \(Q(T)=T^2-2\) is nonzero, yet \(Q(t)=(\sqrt{2})^2-2=0\). We cannot divide by this \(Q(t)\). This explains why the condition on the denominator concerns its value after substitution.

\begin{proof}
Let \(S\) denote the set on the right. In Definition~\ref{def:adj}, the word \emph{smallest} refers to inclusion. We therefore have two assertions to prove.
\begin{enumerate}
\item[(i)] \(S\) is a subfield of \(L\) with \(K\subseteq S\) and \(t\in S\).
\item[(ii)] If \(H\) is a subfield of \(L\) with \(K\subseteq H\) and \(t\in H\), then \(S\subseteq H\).
\end{enumerate}

\stephead{Step 1. Showing that \(S\) contains \(K\) and \(t\).}
For any \(a\in K\), take \(P(T)=a,\ Q(T)=1\). Then \(P(t)/Q(t)=a\). Hence \(K\subseteq S\), and in particular \(0,1\in S\). Taking \(P(T)=T,\ Q(T)=1\) gives \(P(t)/Q(t)=t\), so \(t\in S\) as well.

\stephead{Step 2. Showing that \(S\) is a subfield of \(L\).}
Take any \(x,y\in S\). By the definition of \(S\) we can write
\[
 x=\frac{P_1(t)}{Q_1(t)},\qquad y=\frac{P_2(t)}{Q_2(t)},\qquad
 P_1,P_2,Q_1,Q_2\in K[T],\quad Q_1(t),Q_2(t)\ne0.
\]
Taking a common denominator and multiplying fractions in \(L\) gives
\[
 \begin{aligned}
 x\pm y
 &=\frac{P_1(t)Q_2(t)\pm P_2(t)Q_1(t)}{Q_1(t)Q_2(t)}
   =\frac{(P_1Q_2\pm P_2Q_1)(t)}{(Q_1Q_2)(t)},\\
 xy&=\frac{P_1(t)P_2(t)}{Q_1(t)Q_2(t)}
   =\frac{(P_1P_2)(t)}{(Q_1Q_2)(t)} .
 \end{aligned}
\]
For example, \((P_1Q_2)(t)\) means the value of the polynomial \(P_1(T)Q_2(T)\) at \(T=t\). All coefficients of the new numerators and denominators belong to \(K\), since we obtained them by adding, subtracting and multiplying elements of \(K\).

We must also check the denominator. If \(Q_1(t)Q_2(t)=0\), we can multiply both sides by \(Q_1(t)^{-1}\), since \(Q_1(t)\ne0\). This gives \(Q_2(t)=0\), contrary to our assumption. Thus \((Q_1Q_2)(t)\ne0\), and \(x+y,x-y,xy\in S\).

In particular, \(0-x=-x\in S\). If \(x\ne0\), then \(P_1(t)=xQ_1(t)\ne0\), so we can interchange numerator and denominator to obtain
\[
 x^{-1}=\frac{Q_1(t)}{P_1(t)}\in S.
\]
It follows that \(x/y=xy^{-1}\in S\) whenever \(y\ne0\). The associative, commutative and distributive laws hold for all elements of \(L\), so they hold for elements of \(S\). This verifies all the requirements of Definition~\ref{def:field} and proves (i).

\stephead{Step 3. Showing that \(S\) is the smallest such subfield.}
Let \(H\) be any subfield satisfying the assumptions in (ii). To prove \(S\subseteq H\), take an arbitrary element \(P(t)/Q(t)\) of \(S\). Writing \(P(T)=a_0+a_1T+\cdots+a_mT^m\), we have
\[
 P(t)=a_0+a_1t+\cdots+a_mt^m\in H.
\]
Indeed, each coefficient \(a_j\) belongs to \(K\) and hence to \(H\). Also \(t\in H\), so the right-hand side uses only finitely many additions and multiplications of elements of \(H\). Similarly \(Q(t)\in H\). Since \(Q(t)\ne0\) and \(H\) is a field,
\[
 Q(t)^{-1}\in H,\qquad \frac{P(t)}{Q(t)}=P(t)Q(t)^{-1}\in H .
\]
Thus \(S\subseteq H\). By (i), \(S\) itself is a subfield containing \(K\) and \(t\). By (ii), every such subfield contains \(S\). Hence \(S\) is the smallest such subfield, namely \(K(t)\).

\stephead{Finitely many arithmetic operations.}
Step 3 also gives a procedure for constructing any element of \(S\). Form \(P(t)\) and \(Q(t)\) from elements of \(K\) and \(t\) by addition and multiplication, then divide once. Conversely, if we start with elements of \(K\) and \(t\), Step 1 shows that all our starting elements lie in \(S\). By Step 2, every single arithmetic operation on elements of \(S\) again gives an element of \(S\). Induction on the number of operations shows that every element obtained in finitely many steps belongs to \(S\).
\end{proof}

\begin{exam}[Adjoining a square root]
To \(\C(\xi)\) adjoin the germ with value \(1\) at zero of \(s=\sqrt{1+\xi^2}\). Since \(s^2=1+\xi^2\) belongs to \(\C(\xi)\), all higher powers of \(s\) are linear combinations of \(1\) and \(s\) with coefficients in \(\C(\xi)\). Even a denominator involving \(s\) can be handled as follows.

\[
 \frac{1}{\xi+s}=\frac{s-\xi}{s^2-\xi^2}=s-\xi .
\]

This calculation required just one new function, \(s\). Section~5 uses bases to organise similar calculations.
\end{exam}

\subsection*{Elementary functions and representations of central solutions}\addcontentsline{toc}{subsection}{Elementary functions and representations of central solutions}

\begin{defn}[Elementary functions]\label{def:tower}
Fix \(a\in\C\) and work in the field \(\mathcal M_a\) of Proposition~\ref{pr:mer}, starting with \(K_0=\C(\xi)\).
A germ \(f\in\mathcal M_a\) is \textbf{elementary} over \(\C(\xi)\) if there exist an integer \(r\ge0\) and a finite chain
\[
 K_0\subseteq K_1\subseteq\cdots\subseteq K_r,\qquad K_j=K_{j-1}(t_j)
\]
such that \(f\in K_r\) and at each step \(t_j\) is one of the following.
\begin{enumerate}
\item \textbf{A branch of an algebraic function.} With coefficients in \(K_{j-1}\) there is a polynomial \(P(T)\) of positive degree satisfying \(P(t_j)=0\). The degree is arbitrary, so this includes square and cube roots.
\item \textbf{An exponential.} For a function holomorphic at \(a\) with germ \(g\in K_{j-1}\) we have \(t_j=\exp g\).
\item \textbf{A branch of a logarithm.} For a function holomorphic at \(a\) with \(g(a)\ne0\) and germ \(g\in K_{j-1}\) we have \(\exp(t_j)=g\).
\end{enumerate}
Choosing a branch means choosing one solution of the stated relation that is holomorphic near \(a\). We allow \(r=0\). We call a function representing such a germ an \textbf{elementary function}.
\end{defn}

\begin{defn}[Elementary representation of a regular central solution]\label{def:representation}
A regular central solution \(\theta\) has an \textbf{elementary representation} if there exist a radius \(r>0\) as in Definition~\ref{def:center}, a point \(a\in B_r(0)\) and an elementary function \(f\) in the sense of Definition~\ref{def:tower} such that
\[
 [f]_a=[\theta]_a.
\]
We require \(a\) to be an \textbf{ordinary point} of the expression for \(f\). Each function in the expression, with its chosen branch, must be holomorphic near \(a\), and every denominator must have nonzero value at \(a\).
\end{defn}

\begin{remk}[Branches and denominators]
Of the two solutions of \(s^2=1+\xi^2\), specifying the one with \(s(0)=1\) selects a branch. In Lemma~\ref{lem:adj} a nonzero denominator is one that does not vanish identically. Definition~\ref{def:representation} additionally requires a point \(a\) at which every denominator has nonzero value.
\end{remk}

\begin{exam}[A comparison point for \(n=1\)]\label{ex:rep}
Let \(0<|a|<1\). The disk \(|\xi-a|<|a|/2\) excludes the origin. Throughout this disk \(\sin\xi/\xi\) agrees with \(\theta_1\). Thus
\[
 \left[\frac{\sin\xi}{\xi}\right]_a=[\theta_1]_a.
\]
To compare at zero, use the series in Example~\ref{sec:sinc} to extend \(\sin\xi/\xi\) holomorphically to the origin.
\end{exam}

\begin{exam}[Three ways to construct elementary functions]\label{ex:elem}
\begin{enumerate}
\setlength{\itemsep}{.15em}
\item \textbf{Rational functions and square roots.} For \(n=0\) the solution \(1-\xi^2/6\) of Proposition~\ref{pr:three} belongs to \(K_0\). For \(n=5\) choose the branch with \(s^2=1+\xi^2/3,\ s(0)=1\). Adjoining \(s\) gives the field \(K_1=K_0(s)\), which contains the reciprocal \(1/s\). This is \(\theta_5=(1+\xi^2/3)^{-1/2}\).
\item \textbf{Trigonometric functions.} For \(n=1\) we can construct the sine from exponentials. Adjoining \(t=e^{i\xi}\) also gives \(e^{-i\xi}=t^{-1}\), so
\[
 \theta_1(\xi)=\frac{\sin\xi}{\xi}
              =\frac{t-t^{-1}}{2i\xi}\in K_0(t).
\]
The equality of germs in Example~\ref{ex:rep} therefore gives an elementary representation of \(\theta_1\) in the sense of Definition~\ref{def:representation}.
\item \textbf{Using a logarithm in the next step.} For any constant \(\alpha\in\C\) take the branch of \(t_1=\log(1+\xi^2)\) with value \(0\) at zero. Adjoin \(t_2=\exp(\alpha t_1)\) to obtain \(t_2=(1+\xi^2)^\alpha\). These two steps work even for irrational \(\alpha\).
\end{enumerate}
\end{exam}

\subsection*{Differentiation as a map on a field}\addcontentsline{toc}{subsection}{Differentiation as a map on a field}

Differentiating a member of a function field \(K\) may take us outside \(K\). We now consider the case in which all derivatives belong to \(K\) and formalise differentiation as a map from \(K\) to \(K\).

\begin{defn}[Derivation and differential field]\label{def:diff}
Let \((K,+,\cdot,0,1)\) be a field as in Definition~\ref{def:field}. A map
\[
 \delta\colon K\longrightarrow K,\qquad x\longmapsto\delta(x)
\]
is a \textbf{derivation} on \(K\) if it satisfies both of the following axioms.
\[
 \begin{array}{@{}lll@{}}
 \text{Additivity} & \forall x,y\in K, & \delta(x+y)=\delta(x)+\delta(y),\\[3pt]
 \text{Leibniz rule} & \forall x,y\in K, & \delta(xy)=\delta(x)y+x\delta(y).
 \end{array}
\]
We call \((K,+,\cdot,0,1,\delta)\) a \textbf{differential field}, abbreviated to \((K,\delta)\). We also write \(\delta x\) for \(\delta(x)\).
\end{defn}

\begin{defn}[Differential subfields and constants]\label{def:subdiff}
Let \(K\) be a subfield of \(L\). If \((L,\partial)\) is a differential field with \(\partial(K)\subseteq K\), the restriction \(\delta=\partial|_K\colon K\to K\) makes \((K,\delta)\) a \textbf{differential subfield} and \((L,\partial)\) its \textbf{differential extension}. Thus for every \(x\in K\) we have \(\partial x=\delta x\). We call \(c\in K\) a \textbf{constant} if \(\delta c=0\), and denote the set of constants by \(C_\delta\).
\end{defn}

\begin{propn}[The quotient rule and the field of constants]\label{pr:quot}
In a differential field \((K,\delta)\) we have \(\delta0=\delta1=0\) and for \(x,y\in K,\ y\ne0\),
\[
 \delta(y^{-1})=-\frac{\delta y}{y^2},\qquad
 \delta\left(\frac{x}{y}\right)=\frac{(\delta x)y-x\,\delta y}{y^2}.
\]
The set \(C_\delta\) is a subfield of \(K\), called the \textbf{field of constants}, and \(\delta\) is linear over \(C_\delta\).
\end{propn}
\begin{proof}
From \(\delta(0+0)=\delta 0+\delta 0\) we get \(\delta 0=0\), and from \(\delta(1\cdot1)=2\delta 1\) we get \(\delta 1=0\). For \(y\ne0\),
\[
 0=\delta(yy^{-1})=(\delta y)y^{-1}+y\delta(y^{-1}).
\]
Solving for \(\delta(y^{-1})\) and applying the product rule to \(x/y=xy^{-1}\) gives both identities.

The constants contain \(0,1\) and are closed under addition and multiplication. Also \(\delta(x+(-x))=0\) gives \(\delta(-x)=-\delta x\). Together with the quotient rule this gives closure under subtraction and division by nonzero constants. For a constant \(c\) we have \(\delta(cx)=c\,\delta x\), so \(\delta\) is linear over the constant field. A general \(c\in K\) contributes the additional term \((\delta c)x\).
\end{proof}

\begin{propn}[Differentiating rational functions]\label{pr:diff}
Let \(K=\C(\xi)\). For a polynomial \(P=\sum_j p_j\xi^j\) write \(P'=\sum_{j\ge1}j p_j\xi^{j-1}\). The map
\[
 \delta\colon K\longrightarrow K,\qquad
 \frac P Q\longmapsto\frac{P'Q-PQ'}{Q^2}
 \qquad (P,Q\in\C[\xi],\ Q\ne0)
\]
is a derivation, denoted by \(d/d\xi\).
\end{propn}
\begin{proof}
The expression on the right, denoted by \(H(P,Q)\), belongs to \(K\) since \(Q^2\) is a nonzero polynomial. The polynomial product rule follows term by term from \((\xi^i\xi^j)'=(i+j)\xi^{i+j-1}\) for \(i+j>0\), with derivative zero for a constant. For any nonzero polynomial \(S\),
\[
 H(PS,QS)=\frac{(P'S+PS')QS-PS(Q'S+QS')}{Q^2S^2}
          =H(P,Q).
\]
If \(P/Q=A/B\), then \(PB=AQ\), so \(H(P,Q)=H(PB,QB)=H(AQ,BQ)=H(A,B)\). Thus the map is independent of the representative.

Write two fractions with a common denominator as \(x=P/Q,\ y=R/Q\). Additivity in the numerator gives \(H(P+R,Q)=H(P,Q)+H(R,Q)\). For the product,
\[
 \begin{aligned}
 \delta(xy)&=H(PR,Q^2)
 =\frac{(P'R+PR')Q-2PRQ'}{Q^3}\\
 &=H(P,Q)\frac R Q+\frac P Q H(R,Q)
   =(\delta x)y+x\delta y.
 \end{aligned}
\]
This verifies both axioms.
\end{proof}

\begin{corol}[Differentiating meromorphic germs]\label{cor:germder}
The field \(\mathcal M_a\) with the ordinary derivative \(d/d\xi\) is a differential field with \(\C(\xi)\) as a differential subfield.
\end{corol}
\begin{proof}
Termwise differentiation of a convergent power series gives another holomorphic germ. Functions that agree on a neighbourhood have equal derivatives there. Hence the calculation in Proposition~\ref{pr:diff} applies to quotients and restricts to the usual derivation on rational functions.
\end{proof}

\begin{exam}[Two derivations on the same field]
On \(L=\C(\xi)\) let \(\delta=d/d\xi\) and define \(D\colon L\to L\) by \(Df=\xi\,\delta f\). Additivity is immediate, and \(D(fg)=\xi((\delta f)g+f\delta g)=(Df)g+fDg\) shows that \(D\) is a derivation.

Every element of \(K=\C(\xi^2)\) is invariant under \(\xi\mapsto-\xi\). Thus \(\delta(\xi^2)=2\xi\notin K\), so \(K\) is not closed under \(\delta\). On the other hand, \(D(\xi^2)=2\xi^2\in K\), and complex constants have derivative zero. For any rational expression in \(\xi^2\), applying \(D\) therefore gives an element of \(K\) by the sum, product and quotient rules. Hence \(K\) is a differential subfield of \((L,D)\).
\end{exam}

\phantomsection\addcontentsline{toc}{subsection}{Liouvillian and elementary functions}

\begin{defn}[Liouvillian towers and functions]\label{def:liouv}
Starting from a differential field \((M,\delta)\), consider a finite tower
\[
 M=K_0\subseteq K_1\subseteq\cdots\subseteq K_r,\qquad
 K_j=K_{j-1}(t_j),\qquad r\ge0.
\]
Each step extends differential fields with the same derivation \(\delta\). If for every \(j\) the pair \(K=K_{j-1},\ t=t_j\) satisfies one of the following conditions, we call the chain a \textbf{Liouvillian tower} and the elements of \(K_r\) \textbf{Liouvillian functions} over \(M\).
\begin{enumerate}
\setlength{\itemsep}{.15em}\setlength{\parskip}{0pt}
\item The element \(t\) is algebraic over \(K\).
\item For some \(a\in K\) we have \(\delta t=a\). This amounts to adjoining a primitive.
\item We have \(t\ne0\) and for some \(a\in K\) we have \(\delta t/t=a\). This amounts to adjoining the exponential of a primitive.
\end{enumerate}
\end{defn}

\begin{defn}[Liouvillian representation of a regular central solution]\label{def:localL}
A regular central solution \(\theta\) is Liouvillian over \(\C(\xi)\) if there exist \(r>0\) as in Definition~\ref{def:center} and a point \(a\in B_r(0)\) such that, in some differential extension of \((\mathcal M_a,d/d\xi)\) from Corollary~\ref{cor:germder}, the germ \([\theta]_a\) belongs to the top field of a Liouvillian tower over \(\C(\xi)\).
\end{defn}

\begin{exam}[A tower containing a primitive]
Let \(\delta=d/d\xi\). First adjoin \(a(\xi)=e^{-\xi^2}\). Since \(\delta a/a=-2\xi\in\C(\xi)\), the third condition holds. Next adjoin
\[
 G(\xi)=\int_0^\xi e^{-s^2}\,ds.
\]
As \(G'=a\), this step satisfies the second condition. We need only check that the derivative lies in the preceding field. Proving that a primitive is elementary requires constructing it by arithmetic, algebraic functions, exponentials and logarithms. For example, a primitive of \(1/(1+\xi)\) is \(\log(1+\xi)\), obtained by adjoining one logarithm.
\end{exam}

\begin{lem}[Inclusion of function classes]\label{lem:elem}
Every elementary germ in Definition~\ref{def:tower} is Liouvillian over \(\C(\xi)\). In particular, a regular central solution satisfying Definition~\ref{def:representation} satisfies Definition~\ref{def:localL}.
\end{lem}
\begin{proof}
At a point \(a\) take an elementary germ \(f\). By Definition~\ref{def:tower} we have \(f\in K_r\) in a finite chain
\[
 \C(\xi)=K_0\subseteq K_1\subseteq\cdots\subseteq K_r,\qquad
 K_j=K_{j-1}(t_j)\quad(1\le j\le r).
\]
We show that this very chain is a Liouvillian tower in the sense of Definition~\ref{def:liouv}. Put \(\delta=d/d\xi\) and also write \(\delta x\) as \(x'\).

\stephead{The induction statement.}For each integer \(j\) with \(0\le j\le r\), consider the assertion
\begin{quote}
\(\boldsymbol{P(j)}\)\quad The field \(K_j\) is a differential field with derivation \(\delta\), and the chain up to step \(j\),
\(K_0\subseteq\cdots\subseteq K_j\), is a Liouvillian tower.
\end{quote}
We prove \(P(j)\) by mathematical induction on the number \(j\) of adjunctions.

\stephead{Step 1. Proving \(P(0)\).}By Proposition~\ref{pr:diff}, differentiating a rational function gives a rational function. Thus \(K_0=\C(\xi)\) is a differential field. Definition~\ref{def:liouv} allows length \(0\), so the chain consisting of \(K_0\) alone is a Liouvillian tower. This proves \(P(0)\).

\stephead{Step 2. The induction hypothesis.}Let \(1\le j\le r\) and assume \(P(j-1)\). Abbreviate \(K=K_{j-1},\ t=t_j\). Then \(K_j=K(t)\). By hypothesis the chain up to \(K\) is already a Liouvillian tower and
\[
 x\in K\quad\Longrightarrow\quad x'\in K.
\]
It remains to check the last step \(K\subseteq K(t)\).

\stephead{Step 3. From \(P(j-1)\) to \(P(j)\).}We need to check two facts. First, \(K(t)\) is closed under differentiation. Second, \(t\) satisfies one of the three conditions of Definition~\ref{def:liouv}.

\stephead{A criterion for closure under differentiation.}By Lemma~\ref{lem:adj} every element of \(K(t)\) is built from elements of \(K\) and \(t\) by finitely many arithmetic operations. By induction the derivatives of elements of \(K\) belong to \(K\). Thus once we know \(t'\in K(t)\), the sum, difference, product and quotient rules (Proposition~\ref{pr:quot}) put every derivative in \(K(t)\).

\stephead{Case 1. An exponential.}Suppose \(t=e^g,\ g\in K\). By induction \(g'\in K\). We have \(t\ne0\) and
\[
 t'=g't\in K(t),\qquad \frac{t'}{t}=g'\in K.
\]
This is the third condition of Definition~\ref{def:liouv}.

\stephead{Case 2. A logarithm.}Suppose \(t=\log g,\ g\in K,\ g\ne0\). Again \(g'\in K\), so
\[
 t'=\frac{g'}{g}\in K\subseteq K(t).
\]
This gives the second condition of Definition~\ref{def:liouv}.

\stephead{Case 3. An algebraic function.}Here \(t\) is algebraic over \(K\), so the first condition of Definition~\ref{def:liouv} holds. We still need \(t'\in K(t)\). Differentiate an equation for \(t\). Among the nonzero polynomials satisfying \(Q(t)=0\) with coefficients in \(K\), choose one of least degree, say \(Q(T)=\sum_{k=0}^d b_kT^k\). Differentiating both the coefficients \(b_k\) and \(t\) with respect to \(\xi\) gives
\[
 0=\sum_{k=0}^d b_k't^k+Q'(t)t',\qquad
 Q'(T)=\sum_{k=1}^d k b_k T^{k-1}.
\]
Here \(Q'(T)\) denotes differentiation with respect to the indeterminate \(T\). We have \(d\ge1,\ b_d\ne0\) and \(K\) contains \(\C\), so \(db_d\ne0\). Thus \(Q'\) is a nonzero polynomial of degree \(d-1\). If \(Q'(t)=0\), this contradicts the minimality of the degree of \(Q\). Hence \(Q'(t)\ne0\). By induction each \(b_k'\in K\), so
\[
 t'=-\frac{\sum_{k=0}^d b_k't^k}{Q'(t)}\in K(t).
\]

\stephead{Conclusion.}Both requirements hold in every case. Thus \(P(j-1)\) implies \(P(j)\). Induction gives \(P(r)\), so the original chain is a Liouvillian tower. The chosen germ \(f\) belongs to the top field \(K_r\) and is Liouvillian by Definition~\ref{def:liouv}. Applying this to the equality \([\theta]_a=[f]_a\) of Definition~\ref{def:representation} proves the claim for the regular central solution.
\end{proof}

\begin{exam}[Differentiating a fraction and a square root after adjunction]
To see where the induction step in Lemma~\ref{lem:elem} uses the differential field property of \(K\), take \(a,b,c,d\in K\) with \(ct+d\ne0\). By the quotient rule,
\[
 y=\frac{at+b}{ct+d}
 \quad\Longrightarrow\quad
 y'=\frac{(a't+at'+b')(ct+d)-(at+b)(c't+ct'+d')}{(ct+d)^2}.
\]
By induction \(a',b',c',d'\) all belong to \(K\). Thus \(t'\in K(t)\) implies \(y'\in K(t)\). The derivative \(t'\) itself need not belong to the original field \(K\). For example, if \(t=\sqrt{1+\xi^2}\), then
\[
 t^2=1+\xi^2\quad\Longrightarrow\quad 2tt'=2\xi
 \quad\Longrightarrow\quad t'=\frac{\xi}{t}\in K(t).
\]
\end{exam}

\subsection*{Determining the coefficients and proving convergence}\addcontentsline{toc}{subsection}{Determining the coefficients and proving convergence}

\begin{exam}[The quadratic coefficient at the centre]
In \eqref{eq:le} the coefficient \(2/\xi\) diverges at zero, yet the product \(2\theta'/\xi\) extends holomorphically. If the solution begins with \(1+a\xi^2+\cdots\), then \(\theta''\) has constant term \(2a\) and \(2\theta'/\xi\) has constant term \(4a\). The equation requires \(2a+4a+1=0\), so \(a=-1/6\).
\end{exam}

\begin{propn}[Existence and uniqueness at the centre]\label{pr:center}
For each \(n\ge0\) there is a unique regular central solution \(\theta_n\). It is even and has real Taylor coefficients, with expansion

\[
\theta=1-\xi^2/6+n\xi^4/120+O(\xi^6).
\]
\end{propn}
\begin{proof}
\textbf{Step 1. Expanding the power.}\enspace Put \(b_0=1,\ b_{j+1}=b_j(n-j)/(j+1)\). We use the series

\[
 (1+w)^n=\sum_{j\ge0}b_jw^j
       =1+nw+\frac{n(n-1)}{2}w^2+\cdots,\qquad |w|<1 .
\]

The series either terminates or has successive terms whose absolute ratio tends to \(|w|<1\). For its sum \(B\) the recurrence gives \((1+w)B'=nB\). Hence \(B(w)\exp(-n\log(1+w))\) has zero derivative and value \(1\) at zero. Here \(\log(1+w)\) comes from integrating the geometric series for \(1/(1+w)\) term by term.

\stephead{Step 2. Uniqueness of the coefficients.}Write \([\,\xi^k\,]f\) for the coefficient in \(f\) of \(\xi^k\). Set \(a_0=1,\ a_1=0,\ \theta=\sum_{j\ge0}a_j\xi^j\). The differential part of \eqref{eq:le} sends \(\xi^j\) to \(j(j+1)\xi^{j-2}\). Thus

\begin{equation}\label{eq:rec}
 a_{k+2}=-\frac{[\xi^k]\big(1+\sum_{j=1}^{k}a_j\xi^j\big)^n}
 {(k+2)(k+3)}\qquad(k\ge0).
\end{equation}

Only known coefficients occur on the right. All are real because the binomial coefficients and initial data are real. Induction gives zero for every odd coefficient. Taking \(k=0,2\) gives \(a_2=-1/6,\ a_4=-na_2/20=n/120\). Thus the power series of any solution is uniquely determined.

\stephead{Step 3. Convergence.}For \(W_N=\sum_{j=1}^N a_j\xi^j\) put \(S_N=\sum_{j=1}^N |a_j|r^j\). Expand a product and use the triangle inequality. The sum of the absolute coefficients of \(W_N^m\), weighted by the corresponding powers of \(r\), is at most \(S_N^m\). For a square this reads

\[
 \sum_{k\ge0}\left|\sum_{\substack{i+j=k\\1\le i,j\le N}}a_i a_j\right|r^k
 \le \sum_{i,j=1}^N|a_i|r^i |a_j|r^j=S_N^2
 .
\]

By Step 1, \(C_n=\sum_{m\ge0}|b_m|2^{-m}<\infty\). Choose \(r>0\) so that \(r^2 C_n/6\le1/2\). If \(S_N\le1/2\), the denominators in \eqref{eq:rec} are at least \(6\), so

\[
 S_{N+2}\le\frac{r^2}{6}
  \sum_{k=0}^{N}\big|[\xi^k](1+W_N)^n\big|r^k
 \le\frac{r^2}{6}\sum_{m\ge0}|b_m|S_N^m
 \le\frac12 .
\]

In the first inequality the coefficient of degree \(k\le N\) is already determined by \(W_N\). Since \(S_0=S_1=0\), induction gives for every \(N\) the bound \(S_N\le1/2\). The series converges absolutely, so in \(|\xi|<r\) we may differentiate term by term and expand products. Substitution in \eqref{eq:le} gives zero in every degree on the left. The sum is therefore the required solution.
\end{proof}

\begin{propn}[Three explicit solutions]\label{pr:three}
The regular central profiles at the indices \(0,1,5\) are the elementary functions

\begin{equation}\label{eq:three}
 \theta_0=1-\xi^2/6,\qquad \theta_1=\sin(\xi)/\xi,\qquad
 \theta_5=(1+\xi^2/3)^{-1/2}.
\end{equation}
\end{propn}
\begin{proof}
\textbf{\(n=0\).}\enspace Integration from the centre gives \(\xi^2\theta'=-\xi^3/3\). A second integration gives \(1-\xi^2/6\).

\stephead{\(n=1\).}Put \(w=\xi\theta\). Then \(w''=\xi\theta''+2\theta'=-\xi\theta=-w\). The function \(w=\sin\xi\) satisfies \(w(0)=0,\ w'(0)=1\), and its series divided by \(\xi\) gives both central conditions.

\stephead{\(n=5\).}For \(f=(1+\xi^2/3)^{-1/2}\) we have \(f'=-\xi f^3/3\), so

\[
 f''+\frac{2}{\xi} f'=-f^3+\frac{\xi^2}{3}f^5
 =-\left(1+\frac{\xi^2}{3}\right)f^5+\frac{\xi^2}{3}f^5=-f^5.
\]

Also \(f(0)=1,\ f'(0)=0\). Uniqueness in Proposition~\ref{pr:center} identifies all three solutions. Each satisfies Definition~\ref{def:representation}. Indeed, \(\theta_0\) is a polynomial. To obtain \(\theta_5\), adjoin the square root with value \(1\) at zero and take its reciprocal. For \(\theta_1\), adjoining \(t=e^{i\xi}\) gives the formula \((t-t^{-1})/(2i\xi)\). At any sufficiently small \(a\ne0\) this expression is holomorphic and has the same germ as the solution.
\end{proof}

\Needspace{8\baselineskip}
\section{Phase variables and invariant algebraic curves}\label{sec:phase}

How can we exclude all indices other than \(n=0,1,5\) at once? Equation \eqref{eq:le} contains \(\xi\) explicitly. When \(n\) is nonintegral, \(\theta^n\) is not a polynomial in \(\theta\). We introduce two variables measuring relative rates of change.

\begin{defn}[Phase variables]\label{def:phase}
Write \(\theta\) for the regular central solution. Define the enclosed mass \(m=-\xi^2\theta'\), the derivative \(D\) with respect to logarithmic radius, and the phase variables \(U,V\) as follows, taking quotients wherever their denominators are nonzero.

\begin{equation}\label{eq:uv}
 D=\xi\frac{d}{d\xi},\qquad
 U=\frac{\xi m'}{m},\qquad
 V=-\frac{D\theta}{\theta}.
\end{equation}

Thus \(U\) is the logarithmic slope of the mass, and \(-V\) is the logarithmic slope of the profile. Lower-case \(u,v\) denote independent coordinates in the phase plane.
\end{defn}

\begin{propn}[Reduction to an autonomous system]\label{pr:phase}
The mass \(m\) in Definition~\ref{def:phase} satisfies \(m'=\xi^2\theta^n\) and we have \(U=-\xi\theta^n/\theta'\). Both \(U,V\) extend holomorphically to the centre, with \(U=3+O(\xi^2),\ V=\xi^2/3+O(\xi^4)\). They satisfy

\begin{equation}\label{eq:lv}
 DU=U(3-U-nV),\qquad DV=V(U+V-1).
\end{equation}

For any solution of \eqref{eq:lv}, the differential operator \(X\) below satisfies \(DF(U,V)=(XF)(U,V)\) for every polynomial \(F\).

\[
 X=u(3-u-nv)\partial_u+v(u+v-1)\partial_v .
\]
\end{propn}
\begin{proof}
\textbf{Cancellation at the centre.}\enspace Termwise differentiation of the series in Proposition~\ref{pr:center} gives \(\theta'=-\xi/3+O(\xi^3)\). Writing \(-\theta'=\xi h(\xi)\), we find that \(h\) is holomorphic at zero and
\[
 h=\frac13+O(\xi^2),\qquad m=-\xi^2\theta'=\xi^3h.
\]
By \eqref{eq:le}, \(m'=-2\xi\theta'-\xi^2\theta''=\xi^2\theta^n\). Together with \(m=-\xi^2\theta'\) this gives \(U=-\xi\theta^n/\theta'\). For all sufficiently small \(\xi\ne0\) we also have
\[
 U=\frac{\xi m'}m=\frac{\xi^3\theta^n}{\xi^3h}=\frac{\theta^n}{h},
 \qquad V=-\frac{\xi\theta'}{\theta}=\xi^2\frac{h}{\theta}.
\]
Since \(h(0)=1/3,\ \theta(0)=1\), Proposition~\ref{sec:cancel} gives holomorphic extensions of both expressions to zero.

\stephead{Why division by \(h\) still gives \(U-3=O(\xi^2)\).}First, \(U(0)=1/(1/3)=3\). Subtract this value and put the terms over a common denominator to obtain
\[
 U-3=\frac{\theta^n-3h}{h}
     =\frac{(\theta^n-1)-3(h-1/3)}{h}.
\]
Since \(\theta-1=O(\xi^2)\), the expansion of \((1+w)^n\) used in Proposition~\ref{pr:center}, with \(w=\theta-1\), gives \(\theta^n-1=O(\xi^2)\). Thus for functions \(A,B\) holomorphic at the centre,
\[
 \theta^n-1=\xi^2 A(\xi),\qquad h-\frac13=\xi^2 B(\xi)
 \quad\Longrightarrow\quad
 U-3=\xi^2\frac{A(\xi)-3B(\xi)}{h(\xi)}.
\]
Since \(h(0)=1/3\), continuity gives \(|h|>1/6\) sufficiently close to zero. Hence \(1/h\) is bounded and holomorphic there. A denominator \(\xi\) would lower the order, as in \(\xi^2/\xi=\xi\). Division by \(h\) leaves the factor \(\xi^2\) intact. This proves \(U=3+O(\xi^2)\).

\stephead{Expansion of \(V\).}Similarly, since \(\theta(0)=1\),
\[
 \frac h\theta-\frac13
 =\frac{(h-1/3)-(\theta-1)/3}{\theta}=O(\xi^2).
\]
Thus \(V=\xi^2\bigl(1/3+O(\xi^2)\bigr)=\xi^2/3+O(\xi^4)\). In particular, \(V\) is nonconstant.

\stephead{Preparing to differentiate logarithms.}First take \(\xi\) real, positive and sufficiently small. Then \(\theta,h\) are positive, as are \(m=\xi^3h,\ -\theta'=\xi h,\ U,\ V\). For any positive function \(f\) the chain rule gives
\[
 D\log f=\xi\frac{d}{d\xi}\log f=\xi\frac{f'}f=\frac{Df}{f}.
\]
In particular \(D\log\xi=1\), and Definition~\ref{def:phase} gives \(D\log m=U,\ D\log\theta=-V\).

\stephead{Logarithmic differentiation of \(U\).}Take logarithms in \(U=\xi^3\theta^n/m\) and apply \(D\) to each term.
\[
 \begin{aligned}
 \log U&=3\log\xi+n\log\theta-\log m,\\
 \frac{DU}{U}&=3D\log\xi+nD\log\theta-D\log m
              =3-nV-U.
 \end{aligned}
\]

\stephead{Logarithmic differentiation of \(V\).}Write \(V=\xi(-\theta')/\theta\). Since \(\theta'<0\), the quantity whose logarithm we take is the positive number \(-\theta'\).
\[
 \begin{aligned}
 \log V&=\log\xi+\log(-\theta')-\log\theta,\\
 \frac{DV}{V}&=1+\xi\frac{-\theta''}{-\theta'}-\frac{D\theta}{\theta}
              =1+\frac{\xi\theta''}{\theta'}+V.
 \end{aligned}
\]
Solve \eqref{eq:le} for \(\theta''\) and multiply both sides by \(\xi/\theta'\) to obtain
\[
 \frac{\xi\theta''}{\theta'}
 =\frac{\xi}{\theta'}\left(-\frac{2}{\xi}\theta'-\theta^n\right)
 =-2-\frac{\xi\theta^n}{\theta'}=-2+U.
\]
It follows that \(DV/V=1+(-2+U)+V=U+V-1\).

\stephead{The autonomous system and the chain rule.}Multiplying the two logarithmic derivative identities by \(U,V\), respectively, gives
\[
 DU=U(3-U-nV),\qquad DV=V(U+V-1).
\]
This system is called autonomous because \(\xi\) does not appear explicitly on the right. At the centre \(V(0)=0\), so division by \(V\) would be invalid there. In \eqref{eq:lv} we have already multiplied through by \(V\).

Both sides of \eqref{eq:lv} are holomorphic at zero, so the identities hold on a complex neighbourhood of zero as well. Indeed, if the difference had a first nonzero term \(c\xi^k\), dividing by \(\xi^k\) as \(\xi\to0^+\) would give a limit \(c\ne0\). Yet the difference vanishes for all sufficiently small positive \(\xi\).

Finally, denoting by \(F_u,F_v\) the partial derivatives of \(F(u,v)\), we obtain by the chain rule
\[
 \begin{aligned}
 D F(U,V)&=F_u(U,V)\,DU+F_v(U,V)\,DV\\
 &=U(3-U-nV)F_u(U,V)+V(U+V-1)F_v(U,V)=(XF)(U,V).
 \end{aligned}
 \qedhere
\]
\end{proof}

\begin{exam}[Logarithmic slope of a power law]
For \(c>0,\ k\in\mathbb R,\ \xi>0\) put \(f(\xi)=c\xi^k\). Then \(Df/f=\xi f'/f=k\). A \(1\%\) increase in radius gives a relative change of \(k\%\) to first order. In the logarithmic radius \(t=\log\xi\), the derivative is \(d/dt=\xi\,d/d\xi\).
\end{exam}

\subsection*{Testing an orbit with a polynomial}\addcontentsline{toc}{subsection}{Testing an orbit with a polynomial}

\begin{defn}[Orbits and restriction of a polynomial]\label{def:orbit}
Let \(I\subset(0,\infty)\) be an open interval and let \(U,V\colon I\to\mathbb R\) solve \eqref{eq:lv}. The point \(P(\xi)=(U(\xi),V(\xi))\) traces a set \(P(I)\) called the \textbf{orbit} of the solution. Evaluate a polynomial \(F\in\C[u,v]\) along the orbit by writing
\[
 f(\xi)=F\bigl(U(\xi),V(\xi)\bigr).
\]
The point \(P(\xi)\) lies on the curve \(F=0\) exactly when \(f(\xi)=0\).
\end{defn}

\begin{exam}[Testing membership in a line]\label{ex:point}
Consider the line \(u+3v-3=0\). The point \((9/4,1/4)\) lies on it because \(9/4+3\cdot(1/4)-3=0\). Similarly, to decide whether the moving point \(P(\xi)\) lies on the line, we test whether \(U(\xi)+3V(\xi)-3\) vanishes.
\end{exam}

\begin{defn}[Invariant algebraic curve and cofactor]\label{def:curve}
For a nonconstant polynomial \(F\in\C[u,v]\) suppose that there exists a polynomial \(H\in\C[u,v]\) such that
\[
(XF)(u,v)=H(u,v)F(u,v)
\]
holds identically as a polynomial equation. We call \(F(u,v)=0\) an \textbf{invariant algebraic curve} and \(H(u,v)\) its \textbf{cofactor}. We call \(F\) \textbf{irreducible} if it cannot be factored into two nonconstant polynomials.
\end{defn}

\begin{lem}[A first-order equation and its initial value]\label{lem:initial}
On an open real interval \(I\) let \(a\colon I\to\C\) be continuous and \(f\colon I\to\C\) differentiable, with \(f'=af\). Then for any \(\xi_0,\xi\in I\),
\[
 f(\xi)=f(\xi_0)\exp\left(\int_{\xi_0}^{\xi}a(s)\,ds\right).
\]
In particular, if for some \(\xi_0\in I\) we have \(f(\xi_0)=0\), then throughout \(I\) we have \(f=0\).
\end{lem}
\begin{proof}
To cover the case \(f(\xi_0)=0\), we avoid dividing by \(f\). Instead, for the given \(f\) we seek a function \(g\) making the product \(gf\) constant. The product rule gives
\[
 (gf)'=g'f+gf'=g'f+gaf=(g'+ag)f.
\]
It suffices to solve \(g'=-ag\) with \(g\) nowhere zero.

Using a primitive of \(a\), set
\[
 A(\xi)=\int_{\xi_0}^{\xi}a(s)\,ds,\qquad g(\xi)=e^{-A(\xi)}.
\]
Since \(A'(\xi)=a(\xi)\), we have \(g'=-A'e^{-A}=-ag\) and indeed \((gf)'=0\).

Thus \(gf\) is constant on \(I\). Since \(A(\xi_0)=0\) gives \(g(\xi_0)=1\), we obtain
\[
 e^{-A(\xi)}f(\xi)=g(\xi_0)f(\xi_0)=f(\xi_0)
 \quad\Longrightarrow\quad f(\xi)=e^{A(\xi)}f(\xi_0).
\]
This proves the formula. When \(f(\xi_0)=0\), the right side vanishes for every \(\xi\).
\end{proof}

\begin{exam}[Constant coefficient]
For \(f'=2f\) choose \(g=e^{-2\xi}\), so \(g'=-2g\). Indeed \((e^{-2\xi}f)'=e^{-2\xi}(f'-2f)=0\). Lemma~\ref{lem:initial} replaces \(2\xi\) by a primitive of \(a\).
\end{exam}

\begin{remk}[Value and slope at a single point]
In \(f'=af\), substituting \(f(\xi_0)=0\) gives \(f'(\xi_0)=0\). Vanishing value and slope at a single point alone are insufficient, as \((\xi-\xi_0)^2\) illustrates. Lemma~\ref{lem:initial} uses the equation \(f'=af\) throughout the interval.
\end{remk}

\begin{propn}[Orbits on invariant algebraic curves]\label{pr:invariant}
Take \(I,U,V,P\) as in Definition~\ref{def:orbit}, and let \(F=0\) be an invariant algebraic curve as in Definition~\ref{def:curve}. If for some \(\xi_0\in I\) the point \(P(\xi_0)\) lies on \(F=0\), then for every \(\xi\in I\) the point \(P(\xi)\) lies on the same curve.
In symbols,
\[
 F(U(\xi_0),V(\xi_0))=0\quad\Longrightarrow\quad
 F(U(\xi),V(\xi))=0\quad(\xi\in I).
\]
\end{propn}
\begin{proof}
Put \(f(\xi)=F(U(\xi),V(\xi))\). Recall that \(D=\xi\,d/d\xi\). Applying the chain rule of Proposition~\ref{pr:phase} and then the identity \(XF=HF\) of Definition~\ref{def:curve}, we find
\[
 \begin{aligned}
 \xi f'(\xi)=Df(\xi)&=(XF)\bigl(U(\xi),V(\xi)\bigr)\\
 &=H\bigl(U(\xi),V(\xi)\bigr)\,F\bigl(U(\xi),V(\xi)\bigr)\\
 &=H\bigl(U(\xi),V(\xi)\bigr)\,f(\xi).
 \end{aligned}
\]
Since \(\xi>0\) we may divide by \(\xi\), obtaining
\[
 f'(\xi)=a(\xi)f(\xi),\qquad
 a(\xi)=\frac{H\bigl(U(\xi),V(\xi)\bigr)}{\xi}.
\]
Here \(a\) is continuous on \(I\).
The hypothesis is \(f(\xi_0)=0\). Thus Lemma~\ref{lem:initial} gives, throughout \(I\), the identity \(f=0\).
\end{proof}

\begin{remk}[Invariance and the limit at the centre]
The coordinates \(U(\xi),V(\xi)\) can change. What persists is the relation \(F(U(\xi),V(\xi))=0\) between them.

Proposition~\ref{pr:invariant} required division by \(\xi\), so we cannot take \(\xi_0=0\). For example, put \(F(u,v)=v\). Since \(Xv=(u+v-1)v\), the horizontal axis \(v=0\) is invariant. Yet for the regular central solution Proposition~\ref{pr:phase} gives
\[
 (U(0),V(0))=(3,0),\qquad V(\xi)=\frac{\xi^2}{3}+O(\xi^4).
\]
The central point \((3,0)\) lies on the horizontal axis. But \(V(\xi)/\xi^2\to1/3>0\), so for sufficiently small positive \(\xi\) we have \(V(\xi)>0\). Each of the three orbits in Figure~\ref{fig:phase} approaches a point on that axis as \(\xi\to0\) while moving off the axis.
\end{remk}

\begin{propn}[The coordinate axes and the line for index five]\label{pr:axesline}
For every \(n\ge0\), the axes \(u=0,\ v=0\) are invariant algebraic curves. For \(n=5\) the line \(u+3v-3=0\) is also invariant and contains the regular central orbit.
\end{propn}
\begin{proof}
Since \(Xu=u(3-u-nv),\ Xv=v(u+v-1)\), both axes are invariant for every index. When \(n=5\), taking \(F=u+3v-3\) gives \(XF=Xu+3Xv=(v-u)F\). By \eqref{eq:three} we have \(U=9/(3+\xi^2),\ V=\xi^2/(3+\xi^2)\). In particular, at radius \(\xi_0=1\) we have \(P(1)=(9/4,1/4)\). As \(9/4+3(1/4)-3=0\), this point lies on the line \(F=0\). Now \(\xi_0>0\), so Proposition~\ref{pr:invariant} gives for every \(\xi>0\) the identity \(U+3V-3=0\).
\end{proof}

\begin{exam}[Recovering a solution from an invariant line]\label{ex:line}
Let \(n=5\). On the line of Proposition~\ref{pr:axesline}, \(U=3-3V\), so the second equation of \eqref{eq:lv} reduces to \(DV=2V(1-V)\) in one variable. Separation and integration give \(V/(1-V)=c\xi^2\). The central behaviour \(V\sim\xi^2/3\) fixes \(c=1/3\). Integrating \(D\log\theta=-V\) with \(\theta(0)=1\) recovers \(\theta=(1+\xi^2/3)^{-1/2}\). The straight line in Figure~\ref{fig:phase} thus gives a way to discover the square-root formula.
\end{exam}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=.71\linewidth,height=56mm,axis lines=left,xlabel={$U$},ylabel={$V$},xmin=1.45,xmax=3.2,ymin=0,ymax=1.6,xtick={1.5,2,2.5,3},ytick={0,0.5,1,1.5},legend style={at={(0.02,0.98)},anchor=north west,draw=none,font=\footnotesize},tick label style={font=\footnotesize}]
\addplot[blue!70!black,solid,thick,no marks] coordinates {(3.00000,0.00000) (3.00000,0.00053) (3.00000,0.00214) (3.00000,0.00481) (3.00000,0.00857) (3.00000,0.01342) (3.00000,0.01939) (3.00000,0.02648) (3.00000,0.03473) (3.00000,0.04415) (3.00000,0.05479) (3.00000,0.06669) (3.00000,0.07987) (3.00000,0.09439) (3.00000,0.11030) (3.00000,0.12766) (3.00000,0.14654) (3.00000,0.16700) (3.00000,0.18914) (3.00000,0.21304) (3.00000,0.23881) (3.00000,0.26655) (3.00000,0.29639) (3.00000,0.32847) (3.00000,0.36295) (3.00000,0.40000) (3.00000,0.43982) (3.00000,0.48262) (3.00000,0.52866) (3.00000,0.57821) (3.00000,0.63158) (3.00000,0.68914) (3.00000,0.75128) (3.00000,0.81849) (3.00000,0.89129) (3.00000,0.97030) (3.00000,1.05623) (3.00000,1.14994) (3.00000,1.25239) (3.00000,1.36474) (3.00000,1.48837)};
\addlegendentry{$n=0$}
\addplot[only marks,black,mark=*,mark size=1.6pt,forget plot] coordinates {(3.00000,0.40000)};
\addplot[black,dashed,thick,no marks] coordinates {(3.00000,0.00000) (2.99968,0.00053) (2.99872,0.00213) (2.99712,0.00480) (2.99488,0.00855) (2.99199,0.01337) (2.98846,0.01927) (2.98428,0.02627) (2.97946,0.03437) (2.97398,0.04358) (2.96785,0.05391) (2.96106,0.06538) (2.95361,0.07801) (2.94550,0.09180) (2.93671,0.10679) (2.92725,0.12298) (2.91710,0.14041) (2.90627,0.15910) (2.89475,0.17908) (2.88252,0.20038) (2.86959,0.22303) (2.85594,0.24706) (2.84157,0.27253) (2.82647,0.29946) (2.81062,0.32790) (2.79402,0.35791) (2.77666,0.38953) (2.75852,0.42284) (2.73959,0.45788) (2.71987,0.49473) (2.69934,0.53346) (2.67797,0.57417) (2.65577,0.61692) (2.63271,0.66183) (2.60877,0.70899) (2.58394,0.75853) (2.55819,0.81057) (2.53152,0.86525) (2.50389,0.92272) (2.47529,0.98316) (2.44569,1.04674)};
\addlegendentry{$n=1$}
\addplot[only marks,black,mark=*,mark size=1.6pt,forget plot] coordinates {(2.79402,0.35791)};
\addplot[red!65!black,dashdotted,thick,no marks] coordinates {(3.00000,0.00000) (2.99840,0.00053) (2.99361,0.00213) (2.98567,0.00478) (2.97462,0.00846) (2.96053,0.01316) (2.94349,0.01884) (2.92360,0.02547) (2.90098,0.03301) (2.87577,0.04141) (2.84810,0.05063) (2.81814,0.06062) (2.78603,0.07132) (2.75196,0.08268) (2.71608,0.09464) (2.67857,0.10714) (2.63961,0.12013) (2.59935,0.13355) (2.55798,0.14734) (2.51565,0.16145) (2.47253,0.17582) (2.42876,0.19041) (2.38448,0.20517) (2.33985,0.22005) (2.29498,0.23501) (2.25000,0.25000) (2.20502,0.26499) (2.16014,0.27995) (2.11546,0.29485) (2.07106,0.30965) (2.02703,0.32432) (1.98343,0.33886) (1.94032,0.35323) (1.89777,0.36741) (1.85582,0.38139) (1.81452,0.39516) (1.77389,0.40870) (1.73397,0.42201) (1.69479,0.43507) (1.65636,0.44788) (1.61871,0.46043)};
\addlegendentry{$n=5$}
\addplot[only marks,black,mark=*,mark size=1.6pt,forget plot] coordinates {(2.25000,0.25000)};
\end{axis}
\end{tikzpicture}
\caption{Orbits of the three regular solutions for \(0\le\xi\le1.6\). The dots mark the same radius \(\xi=1\). The \(n=0\) orbit follows the vertical line \(U=3\), and the \(n=5\) orbit follows \(U+3V=3\). The point \((3,0)\) is the central limit.}
\label{fig:phase}
\end{figure}

\begin{remk}[From an orbit to an invariant curve]
Proposition~\ref{pr:invariant} starts with a given invariant curve. In Section~\ref{sec:rational} we shall obtain an irreducible invariant curve from a polynomial relation along the orbit (proof of Lemma~\ref{lem:ind}). We first classify the invariant curves in the plane.
\end{remk}

\Needspace{8\baselineskip}
\section{Classification of invariant algebraic curves}\label{sec:axes}

Throughout this section \(X\) is the operator in Proposition~\ref{pr:phase}. We first restrict an invariant polynomial to each coordinate axis. The two intersection multiplicities, denoted by \(p,q\), satisfy a compatibility condition independent of the degree of the curve.

\subsection*{Extracting two integers}\addcontentsline{toc}{subsection}{Extracting two integers}

\begin{defn}[Order of a polynomial and multiplicity of a root]\label{def:mult}
Let \(A\in\C[u]\) be a nonzero polynomial and let \(c\in\C\). For a nonnegative integer \(p\) suppose there is a polynomial \(L\in\C[u]\) satisfying both conditions
\[
 \text{(i)}\quad A(u)=(u-c)^pL(u),\qquad
 \text{(ii)}\quad L(c)\ne0.
\]
We call \(p\) the \textbf{order at \(c\) of \(A\)}, denoted by \(\order_c A\).
If \(p>0\) then \(c\) is a root of \(A\), and \(p\) is the \textbf{multiplicity of the root \(c\)}.
If \(A(c)\ne0\) then \(p=0\) and we can take \(L=A\).
\end{defn}

\begin{proof}[Proof of existence and uniqueness of the order]
For every nonzero polynomial \(A\) and every \(c\in\C\) we show that exactly one \(p\) satisfies these conditions. Substitute \(u=c+t\) and collect powers of \(t\) to write
\[
 A(c+t)=d_0+d_1t+\cdots+d_Nt^N.
\]
If all coefficients vanished, substituting \(t=u-c\) would make \(A\) the zero polynomial. Take the index of the first nonzero coefficient,
\[
 p=\min\{k\in\{0,\ldots,N\}\mid d_k\ne0\}.
\]
All terms of degree less than \(p\) vanish, so we can factor out \((u-c)^p\). The polynomial left over is precisely \(L\) in the definition. Indeed,
\[
 L(u)=\sum_{k=p}^{N}d_k(u-c)^{k-p}
 \quad\Longrightarrow\quad A(u)=(u-c)^pL(u),\qquad L(c)=d_p\ne0.
\]
This proves existence.

Suppose also that \(A(u)=(u-c)^r M(u)\) with \(M(c)\ne0\).
On the right side of \(A(c+t)=t^r M(c+t)\), the polynomial \(M(c+t)\) has constant term \(M(c)\ne0\). Thus the first nonzero term is \(M(c)t^r\). Its degree is uniquely determined by the polynomial, so \(r=p\).
\end{proof}

\begin{exam}[A double root on restriction to an axis]
Take \(A(u)=(u-3)^2(u+1)\) and \(c=3\). Choosing \(p=2\) gives \(L(u)=u+1\) with \(L(3)=4\ne0\). Choosing \(p=1\) would leave the polynomial \((u-3)(u+1)\), which vanishes at \(u=3\). Condition (ii) ensures that we have removed every factor \(u-3\).

Now restrict the polynomial \(F(u,v)=(1-u/3)^2+v\) to the axis \(v=0\). This gives
\[
 F(u,0)=\left(1-\frac{u}{3}\right)^2=(u-3)^2\cdot\frac19.
\]
Here \(L(u)=1/9\), and again \(u=3\) is a double root. Since \(F(0,0)=1\), the same polynomial \(F(u,0)\) has order at \(u=0\) equal to \(0\).
\end{exam}

\Needspace{8\baselineskip}
\begin{lem}[Restriction to the axes]\label{lem:axes}
Suppose \(0\ne F\in\C[u,v]\) is divisible by neither of the variables \(u,v\) and that for some \(H\in\C[u,v]\) we have \((XF)(u,v)=H(u,v)F(u,v)\). Then \(F(0,0)\ne0\). Normalise by \(F(0,0)=1\) and put \(A(u)=F(u,0)\) and \(B(v)=F(0,v)\). For some \(p,q\in\mathbb Z_{\ge0}\) we have
\begin{equation}\label{eq:pq}
 A(u)=(1-u/3)^p,\qquad B(v)=(1-v)^q,\qquad H(u,v)=-p u+qv
\end{equation}

\end{lem}
\begin{proof}
\textbf{Restriction to the two axes.}\enspace
The total degree of \(u^k v^\ell\) is \(k+\ell\). A partial derivative lowers the degree by at least one, and multiplication by a coefficient of \(X\) increases it by at most two. Comparing degrees in \((XF)(u,v)=H(u,v)F(u,v)\) shows that if \(H(u,v)\not\equiv0\) then \(\deg H\le1\). Including the case \(H(u,v)\equiv0\) we may write \(H(u,v)=h_0+h_1u+h_2v\).

Before normalising \(F\), put \(A(u)=F(u,0)\) and \(B(v)=F(0,v)\). If \(A(u)\) vanished identically then every term of \(F\) would contain \(v\), contrary to hypothesis. Similarly, if \(B(v)\) vanished identically then \(F\) would be divisible by \(u\). Thus \(A(u),B(v)\) are both nonzero polynomials. In \((XF)(u,v)=H(u,v)F(u,v)\) substitute first \(v=0\) and then \(u=0\) to obtain
\begin{equation}\label{eq:restr}
u(3-u)A'(u)=(h_0+h_1u)A(u),\qquad
v(v-1)B'(v)=(h_0+h_2v)B(v)
\end{equation}

\stephead{Preparing to find the orders at the origin.}
Write \(A(u),B(v)\) in ascending powers, and let \(i,j\) denote the respective degrees of their first nonzero terms. Explicitly,
\[
\begin{aligned}
 A(u)&=\sum_{k=0}^{N}a_k u^k,& i&=\min\{k\in\{0,\ldots,N\}\mid a_k\ne0\},\\
 B(v)&=\sum_{k=0}^{M}b_k v^k,& j&=\min\{k\in\{0,\ldots,M\}\mid b_k\ne0\}.
\end{aligned}
\]
By Definition~\ref{def:mult}, \(i=\order_0 A(u)\) and \(j=\order_0 B(v)\). We do not yet know whether \(i,j\) vanish. In \eqref{eq:restr} we compare the coefficient of \(u^i\) in the first equation and of \(v^j\) in the second.

\stephead{The coefficient of \(u^i\) in the first equation.}
First suppose \(i\ge1\). The factor multiplying \(A'(u)\) is \(u(3-u)\). Writing it as \(3u-u^2\) and expanding both sides gives
\[
\begin{aligned}
 3uA'(u)-u^2A'(u)
 &=\sum_{k=1}^{N}3k a_k u^k-\sum_{k=1}^{N}k a_k u^{k+1},\\
 h_0A(u)+h_1uA(u)
 &=\sum_{k=0}^{N}h_0 a_k u^k+\sum_{k=0}^{N}h_1 a_k u^{k+1}.
\end{aligned}
\]
In each row take \(k=i\) in the first sum and \(k+1=i\), or \(k=i-1\), in the second. Equating coefficients of \(u^i\) gives
\[
 \underbrace{3i a_i}_{3uA'(u)}-\underbrace{(i-1)a_{i-1}}_{u^2A'(u)}
 =\underbrace{h_0 a_i}_{h_0 A(u)}+\underbrace{h_1a_{i-1}}_{h_1uA(u)}.
\]
When \(i=1\) the expression \(u^2A'(u)\) has no linear term, so the coefficient is \(0\), in agreement with \((i-1)a_{i-1}=0\cdot a_0\) in the formula.

We now use the choice of \(i\) as the degree of the first nonzero term. Thus
\[
 a_0=\cdots=a_{i-1}=0,\qquad a_i\ne0.
\]
The terms containing \(a_{i-1}\) vanish on both sides, leaving \(3i a_i=h_0a_i\). Since \(a_i\ne0\) we may divide by \(a_i\) to obtain \(h_0=3i\).

Next suppose \(i=0\). Then \(a_0\ne0\). Both \(3uA'(u)\) and \(u^2A'(u)\) on the left have a factor \(u\), so their constant terms vanish. On the right the constant term is \(h_0a_0\). Thus \(0=h_0a_0\) gives \(h_0=0=3i\).

\stephead{The coefficient of \(v^j\) in the second equation.}
Let \(j\ge1\). The left side is now \(v^2B'(v)-vB'(v)\). Keeping track of the signs, we have
\[
\begin{aligned}
 v^2B'(v)-vB'(v)&=\sum_{k=1}^{M} k b_k v^{k+1}-\sum_{k=1}^{M} k b_k v^k,\\
 h_0B(v)+h_2vB(v)&=\sum_{k=0}^{M}h_0b_k v^k+\sum_{k=0}^{M}h_2b_k v^{k+1}.
\end{aligned}
\]
Equating coefficients of \(v^j\) gives
\[
 (j-1)b_{j-1}-jb_j=h_0 b_j+h_2b_{j-1}.
\]
Again \(b_{j-1}=0\) and \(b_j\ne0\), so \(-jb_j=h_0b_j\) gives \(h_0=-j\).
If \(j=0\) the constant terms give \(0=h_0b_0\), and since \(b_0\ne0\) we obtain \(h_0=0=-j\).

\stephead{Normalising the value at the origin.}
The two values of \(h_0\) are the constant term of the same polynomial \(H(u,v)\). Hence
\[
 0\le 3i=h_0=-j\le0.
\]
Thus \(i=j=0\) and \(h_0=0\), proving \(F(0,0)=a_0=b_0\ne0\). Dividing \(F(u,v)\) by \(F(0,0)\) preserves the identity \((XF)(u,v)=H(u,v)F(u,v)\) with the same cofactor \(H(u,v)\). We use \(F\) again for the normalised polynomial, so \(A(0)=B(0)=1\).

\stephead{Finding the orders at \(u=3\) and \(v=1\).}
Set \(h_0=0\) in \eqref{eq:restr}. Cancel \(u\) in the first equation and \(v\) in the second to get
\[
 (3-u)A'(u)=h_1 A(u),\qquad (v-1)B'(v)=h_2 B(v).
\]
Now change the points of expansion. Write \(A(u)=\sum_{k=0}^{N}c_k(u-3)^k\). Since \(3-u=-(u-3)\), we have
\[
 (3-u)A'(u)=\sum_{k=0}^{N}(-k)c_k(u-3)^k,\qquad
 h_1 A(u)=\sum_{k=0}^{N}h_1c_k(u-3)^k.
\]
Comparing coefficients gives \(-kc_k=h_1c_k\). Whenever \(c_k\ne0\) we have \(k=-h_1\), leaving exactly one nonzero term. Denote its degree by \(p\). Then \(h_1=-p\) and \(A(u)=c_p(u-3)^p\). The condition \(A(0)=1\) gives \(c_p=(-3)^{-p}\).

Similarly, write \(B(v)=\sum_{k=0}^{M}d_k(v-1)^k\). The second equation gives \(kd_k=h_2d_k\). Denote the degree of the unique nonzero term by \(q\). Then \(h_2=q\) and \(B(v)=d_q(v-1)^q\). Since \(B(0)=1\) we get \(d_q=(-1)^{-q}\).

This proves \eqref{eq:pq}. The first pair \(i,j\) measured orders at the origin. The new pair \(p,q\) measures \(\order_3 A(u),\order_1 B(v)\), respectively.
\end{proof}

\subsection*{The restriction at degree three}\addcontentsline{toc}{subsection}{The restriction at degree three}

\Needspace{5\baselineskip}
\begin{lem}[Compatibility of the multiplicities]\label{lem:compat}
The integers \(p,q\) in Lemma~\ref{lem:axes} satisfy

\begin{equation}\label{eq:resonance}
 n(n-1)\big[(n-2)p-3q\big]=0 .
\end{equation}
\end{lem}
\begin{proof}
\textbf{Finding the coefficient of the first power of \(u\).}\enspace
Write \(F_u(u,v)\) and \(F_v(u,v)\) for the partial derivatives of \(F(u,v)\) with respect to \(u,v\), respectively. Recall that \(F(0,v)=B(v)\) and set
\[
 g(v)=\frac{F_u(0,v)}{B(v)}.
\]
Since \(B(0)=1\) we have \(B(v)\ne0\) near zero, so \(g(v)\) has a power series in \(v\). First hold \(v\) fixed and collect powers of \(u\) to obtain
\[
 F(u,v)=B(v)+uF_u(0,v)+O(u^2)=B(v)\bigl(1+u g(v)+O(u^2)\bigr).
\]
The reciprocal of the parenthesis on the right is \(1-u g(v)+O(u^2)\). Using this expansion after partial differentiation gives
\[
 \frac{F_u(u,v)}{F(u,v)}=g(v)+O(u),\qquad
 \frac{F_v(u,v)}{F(u,v)}=\frac{B'(v)}{B(v)}+u g'(v)+O(u^2).
\]
Substitute these into
\[
 \frac{(XF)(u,v)}{F(u,v)}
 =u(3-u-nv)\frac{F_u(u,v)}{F(u,v)}
  +v(u+v-1)\frac{F_v(u,v)}{F(u,v)}
 =-pu+qv
\]
and equate the coefficients of the first power of \(u\) to get
\[
 (3-nv)g(v)+v\frac{B'(v)}{B(v)}+v(v-1)g'(v)=-p.
\]
Since \(B(v)=(1-v)^q\) gives \(B'(v)/B(v)=-q/(1-v)\), it follows that
\[
 v(v-1)g'(v)+(3-nv)g(v)=-p+\frac{qv}{1-v}
\]

\stephead{Comparing coefficients through degree three in \(v\).}
Write \(g(v)=\sum_{j\ge0}g_jv^j\) and use \(qv/(1-v)=qv+qv^2+qv^3+\cdots\) on the right. In successive degrees we obtain
\[
\begin{array}{c|rl}
 v^0&3g_0&=-p\\
 v^1&2g_1-ng_0&=q\\
 v^2&g_2+(1-n)g_1&=q\\
 v^3&0\cdot g_3+(2-n)g_2&=q
\end{array}
\]

The first three rows determine \(g_0,g_1,g_2\) in order. In the fourth row the coefficient of \(g_3\) vanishes, so the value of \(g_2\) already determined must satisfy \((2-n)g_2=q\). In fact the first three rows give

\[
 g_1=\frac q2-\frac{np}{6},\qquad
 g_2=\frac{n+1}{2}q-\frac{n(n-1)}{6}p.
\]
Substituting this value of \(g_2\) into the fourth row and simplifying yields
\[
 0=6\big((2-n)g_2-q\big)
   =n(n-1)\big((n-2)p-3q\big). \qedhere
\]
\end{proof}

\begin{exam}[Integer pairs allowed by compatibility for \(n=3\)]
For \(n=3\) we obtain \(p=3q\). This still allows \(p=q=0\) and \((p,q)=(3,1),(6,2),\ldots\). For a nonconstant polynomial Lemma~\ref{lem:positive} excludes the first possibility. For an irreducible one Lemma~\ref{lem:saddle} further gives \(p\le1\).
\end{exam}

\Needspace{9\baselineskip}
\begin{lem}[Positivity of the first multiplicity]\label{lem:positive}
Under the hypotheses of Lemma~\ref{lem:axes}, assume \(n\notin\{0,1,5\}\). If \(F(u,v)\) is nonconstant, then the order of \(F(u,0)\) at \(u=3\), denoted by \(p\), is positive.
\end{lem}
\begin{proof}
Normalise by \(F(0,0)=1\). For a contradiction assume \(p=0\). We shall apply Lemmas~\ref{lem:axes} and~\ref{lem:compat} first to \(F(u,v)\), then to a polynomial constructed from \(F(u,v)-1\), which we denote by \(G(u,v)\). To distinguish the two applications, for \(F(u,v)\) we use orders \(p,q\), and for \(G(u,v)\) we use \(p_G,q_G\).

\stephead{Values of \(F(u,v)\) on both axes.}
Since \(n\ne0,1\), division of \eqref{eq:resonance} in Lemma~\ref{lem:compat} by \(n(n-1)\) gives
\[
 3q=(n-2)p=0.
\]
Thus \(p=q=0\). Substitution in \eqref{eq:pq} of Lemma~\ref{lem:axes} gives
\[
 F(u,0)=1,\qquad F(0,v)=1,\qquad H_F(u,v)=-pu+qv=0
\]
where \(H_F(u,v)\) is the cofactor of \(F(u,v)\). Hence
\[
 (XF)(u,v)=H_F(u,v)F(u,v)=0.
\]

\stephead{Extracting from \(F(u,v)-1\) a polynomial \(G(u,v)\).}
As \(F(u,v)\) is nonconstant, \(F(u,v)-1\) is a nonzero polynomial. Since \(F(u,0)-1=0\), every term of \(F(u,v)-1\) contains \(v\). Similarly \(F(0,v)-1=0\) means that every term contains \(u\). Among the terms \(c_{rs}u^rv^s\) with nonzero coefficient, let the minimum of \(r\) be \(a\) and the minimum of \(s\) be \(b\). Then
\[
 F(u,v)-1=u^av^bG(u,v),\qquad a\ge1,\quad b\ge1.
\]
A term with \(r=a\) leaves a term free of \(u\), and a term with \(s=b\) leaves a term free of \(v\). Thus \(G(u,v)\) is divisible by neither \(u\) nor \(v\).

\stephead{Deriving the equation for \(G(u,v)\).}
Put \(M(u,v)=u^av^b\). Applying the operator \(X\) of Proposition~\ref{pr:phase} gives
\[
\begin{aligned}
 (XM)(u,v)
 &=u(3-u-nv)\,a u^{a-1}v^b+v(u+v-1)\,b u^a v^{b-1}\\
 &=M(u,v)\{a(3-u-nv)+b(u+v-1)\}.
\end{aligned}
\]
Since \(X\) kills constants, the product rule gives
\[
\begin{aligned}
 0&=\bigl(X(F-1)\bigr)(u,v)\\
  &=(XM)(u,v)G(u,v)+M(u,v)(XG)(u,v).
\end{aligned}
\]
Substitute the expression for \((XM)(u,v)\) and cancel the common polynomial factor \(M(u,v)\). Moving the first term to the other side gives
\[
\begin{aligned}
 (XG)(u,v)&=H_G(u,v)G(u,v),\\
 H_G(u,v)&=-a(3-u-nv)-b(u+v-1)\\
          &=(b-3a)+(a-b)u+(na-b)v.
\end{aligned}
\]
Although \(M(u,v)\) vanishes on the axes, \(M(u,v)\) is a nonzero polynomial. We can therefore cancel in the polynomial identity first and then set \(v=0\) or \(u=0\).

\stephead{Why \(b=3a\).}
The polynomial \(G(u,v)\) is nonzero, is divisible by neither of the variables \(u,v\) and satisfies the identity just derived. This verifies every hypothesis of Lemma~\ref{lem:axes}. That lemma applies even if \(G(u,v)\) is constant or reducible.

Let us repeat the part of the proof of Lemma~\ref{lem:axes} that forces the constant term of the cofactor to vanish. Denote the restrictions to the axes by
\[
 A_G(u)=G(u,0),\qquad B_G(v)=G(0,v).
\]
Both are nonzero polynomials. This fact alone does not imply \(G(0,0)\ne0\). For example, \(u+v\) is divisible by neither \(u\) nor \(v\), yet it vanishes at the origin.

Now use \((XG)(u,v)=H_G(u,v)G(u,v)\). The left side in terms of partial derivatives is
\[
 (XG)(u,v)=u(3-u-nv)G_u(u,v)+v(u+v-1)G_v(u,v).
\]
Setting \(v=0\) removes the second term and leaves \(G_u(u,0)=A_G'(u)\) in the first. Setting \(u=0\) removes the first term and leaves \(G_v(0,v)=B_G'(v)\) in the second. Making the same substitutions on the right gives the two equations corresponding to \eqref{eq:restr},
\[
\begin{aligned}
 u(3-u)A_G'(u)&=\{(b-3a)+(a-b)u\}A_G(u),\\
 v(v-1)B_G'(v)&=\{(b-3a)+(na-b)v\}B_G(v)
\end{aligned}
\]

\stephead{Determining the same constant term from both axes.}
Let the first nonzero term of \(A_G(u)\) be \(\alpha u^i\), and that of \(B_G(v)\) be \(\beta v^j\). Comparing coefficients of \(u^i\) in the first equation and of \(v^j\) in the second yields
\[
 3i\alpha=(b-3a)\alpha,\qquad -j\beta=(b-3a)\beta.
\]
In the first equation \(3i\alpha\) comes from \(3uA_G'(u)\). Neither \(-u^2A_G'(u)\) nor \((a-b)uA_G(u)\) has terms of degree at most \(i\). In the second equation \(-vB_G'(v)\) contributes \(-j\beta\). Neither \(v^2B_G'(v)\) nor \((na-b)vB_G(v)\) has terms of degree at most \(j\). For \(i=0\) or \(j=0\) the corresponding left side has zero constant term, so the same formulas hold.

Since \(\alpha,\beta\ne0\), divide the two equations by \(\alpha,\beta\), respectively. The numbers \(i,j\) are nonnegative integers, so
\[
 0\le 3i=b-3a=-j\le0.
\]
Hence \(b-3a=0\), or \(b=3a\). We also have \(i=j=0\), proving \(G(0,0)=\alpha=\beta\ne0\).

\stephead{Reading off the two orders for \(G(u,v)\).}
Substituting \(b=3a\) in the formula for \(H_G(u,v)\) gives
\[
 H_G(u,v)=(a-3a)u+(na-3a)v=-2au+(n-3)av.
\]
Now set \(\widetilde G(u,v)=G(u,v)/G(0,0)\). Division by a nonzero constant preserves the equation,
\[
 (X\widetilde G)(u,v)=H_G(u,v)\widetilde G(u,v).
\]
Applying \eqref{eq:pq} in Lemma~\ref{lem:axes} to \(\widetilde G(u,v)\) yields
\[
 \widetilde G(u,0)=(1-u/3)^{p_G},\qquad
 \widetilde G(0,v)=(1-v)^{q_G},\qquad
 H_G(u,v)=-p_Gu+q_Gv.
\]
Here \(p_G\) is the order of \(G(u,0)\) at \(u=3\) and \(q_G\) is the order of \(G(0,v)\) at \(v=1\). Division by a nonzero constant preserves these orders. In the two expressions for the same cofactor \(H_G(u,v)\), comparison of the coefficients of \(u\) and \(v\) gives
\[
 -p_G=-2a,\qquad q_G=(n-3)a.
\]
In particular \(p_G=2a>0\). Recall that \(p\) was the order of \(F(u,0)\). Consequently \(p_G>0\) by itself is consistent with our assumption \(p=0\).

\stephead{Applying Lemma~\ref{lem:compat} again.}
This time apply \eqref{eq:resonance} to \(\widetilde G(u,v)\). Since \(n\ne0,1\), we have \((n-2)p_G=3q_G\). Substituting the values just obtained gives
\[
 2(n-2)a=3(n-3)a.
\]
Since \(a\ge1\) we can divide by \(a\) to obtain \(2n-4=3n-9\), or \(n=5\). This contradicts \(n\ne5\). Thus \(p=0\) is impossible, and since \(p\) is a nonnegative integer, \(p>0\).
\end{proof}

\subsection*{Preparation for eliminating a variable}\addcontentsline{toc}{subsection}{Preparation for eliminating a variable}

\begin{exam}[Eliminating one variable by calculation]
Take \(F(x,y)=x^2-y,\ G(x,y)=x-1\). Then \(F(x,y)-(x+1)G(x,y)=1-y\). At any common zero of the two polynomials on the left, \(1-y=0\) must hold. Proposition~\ref{prep:elim} guarantees such an elimination in general.
\end{exam}

\begin{lem}[Division and the Euclidean algorithm in one variable]\label{lem:euclid}
Over a field \(K\) let \(A,B\in K[x]\) with \(B\ne0\). Then \(A=BQ+R\) with \(R=0\) or \(\deg R<\deg B\) for some \(Q,R\in K[x]\). In particular, if \(A,B\) have no common nonconstant factor, we can obtain \(SA+TB=1\) with \(S,T\in K[x]\).
\end{lem}
\begin{proof}
For univariate polynomials \(A,B\) over the same field with \(B\ne0\), successively cancelling the leading terms gives \(A=BQ+R\) with \(R=0\) or \(\deg R<\deg B\). As long as the remainder is nonzero, replace \((A,B)\) by \((B,R)\) and repeat the division. The degrees of the remainders strictly decrease, so eventually the remainder is zero. Each step preserves the common factors. The divisor in the last division is a greatest common divisor. Reversing the divisions expresses it in the form \(SA+TB\). If there is no common nonconstant factor we can scale to obtain \(SA+TB=1\). This is the Euclidean algorithm.
\end{proof}

\begin{lem}[Fundamental Theorem of Algebra]\label{lem:fta}
Every nonconstant univariate complex polynomial has a root and factors as a nonzero constant times a product of linear factors.
\end{lem}
\begin{proof}
For a nonconstant polynomial \(P(z)\) the leading term dominates as \(|z|\to\infty\), giving \(|P(z)|\to\infty\). Thus a point \(z_0\) minimising the modulus on a sufficiently large closed disk is also a global minimum. Suppose \(P(z_0)\ne0\) and write
\[
 \frac{P(z_0+h)}{P(z_0)}=1+c h^k+O(h^{k+1}),\qquad c\ne0,\quad k\ge1 .
\]

Write \(c=|c|e^{i\phi}\) and choose \(h=r e^{i(\pi-\phi)/k}\) so that \(ch^k=-|c|r^k\). For sufficiently small \(r>0\) the sum of the absolute values of all higher terms is less than \(|c|r^k/2\), giving modulus less than \(1\) on the right. This contradicts minimality. We have found a root. Repeatedly removing linear factors gives the claimed factorisation.
\end{proof}

\Needspace{12\baselineskip}
\begin{defn}[Polynomials primitive in \(x\)]\label{def:primitive}
Let \(F\in\C[x,y]\) be nonzero. Collect terms with the same power of \(x\) and write
\[
 F(x,y)=\sum_{j=0}^{m}c_j(y)x^j,
 \qquad c_j\in\C[y],\quad c_m\ne0.
\]
Here \(m=\deg_x F\), and \(c_0(y)\) is the constant term with respect to \(x\). It may still depend on \(y\).

We call \(F\) \textbf{primitive in \(x\)} if no nonconstant polynomial \(h\in\C[y]\) divides all the coefficients \(c_0(y),\ldots,c_m(y)\).
\end{defn}

\stephead{How to read the definition.}
To test whether \(F\) is primitive in \(x\), ask whether we can factor a nonconstant polynomial in \(y\) alone out of the entire expression. Indeed, if for each \(j=0,\ldots,m\) we can write \(c_j(y)=h(y)b_j(y)\) with \(b_j\in\C[y]\), then
\[
 F(x,y)=h(y)\sum_{j=0}^m b_j(y)x^j.
\]
Conversely, given this factorisation, comparing the coefficients of each power of \(x\) shows that \(h(y)\) divides every \(c_j(y)\). Any nonzero constant can be factored out of every coefficient, so we consider only \(h(y)\) of degree at least one.

\stephead{Example. What changes if we add one to the constant term?}
Consider the following two polynomials, arranged in powers of \(x\).
\[
 \begin{aligned}
 P(x,y)&=(y-2)x+(y^2-4),\\
 Q(x,y)&=(y-2)x+(y^2-3).
 \end{aligned}
\]
In both cases the coefficient of \(x\) is \(y-2\). Since this polynomial has degree one, any nonconstant common factor must be a nonzero constant multiple of \(y-2\). It therefore suffices to test whether \(y-2\) divides the constant term in \(x\).

For \(P\) the constant term is \(y^2-4=(y-2)(y+2)\), so we can write
\[
 P(x,y)=(y-2)(x+y+2).
\]
Thus \(P\) is not primitive in \(x\). For \(Q\) the constant term satisfies
\[
 y^2-3=(y-2)(y+2)+1.
\]
Division by \(y-2\) leaves a remainder of one. Hence \(Q\) is primitive in \(x\).

\stephead{Remark. Why specify the variable?}
Collect the terms of the same polynomial \(P\) in powers of \(y\). We obtain
\[
 P(x,y)=y^2+xy-(2x+4).
\]
The coefficients are \(1,\ x,\ -(2x+4)\). Only nonzero constants in \(\C[x]\) divide the leading coefficient \(1\). Thus \(P\) \textbf{is primitive in \(y\)}. The factor \(y-2\) found above involves \(y\), so it cannot be a common factor of these coefficients in \(\C[x]\).

\stephead{Connection with Lemma~\ref{lem:primitive}.}
Setting \(y=2\) gives \(P(x,2)\equiv0\) and \(Q(x,2)\equiv1\). In the next proof we shall use substitution at \(y=c\) to decide whether we can factor out \(y-c\).

\begin{lem}[Divisibility over a field of rational functions]\label{lem:primitive}
Let \(F(x,y),G(x,y)\in\C[x,y]\). Suppose that \(F(x,y)\) is irreducible in \(\C[x,y]\) and that \(\deg_x F>0\). Then the following statements hold.
\begin{enumerate}
\item[(i)] \(F(x,y)\) remains irreducible in \(\C(y)[x]\).
\item[(ii)] If \(F(x,y)\mid G(x,y)\) in \(\C(y)[x]\), then \(F(x,y)\mid G(x,y)\) in \(\C[x,y]\).
\end{enumerate}
\end{lem}
\begin{proof}
In \(\C(y)[x]\) the coefficients of a polynomial in \(x\) may be rational functions of \(y\). For instance, in \(yx+1=y(x+1/y)\), the factor \(y\) is a nonzero scalar in \(\C(y)\). Only \(x+1/y\) has positive degree in \(x\). In (i) we must rule out a factorisation in which \emph{both} factors have positive degree in \(x\).

The notation \(F(x,y)\mid G(x,y)\) means that \(G(x,y)=F(x,y)Q(x,y)\) for some quotient \(Q(x,y)\) in the ring under consideration. In (ii) we must show that every coefficient of this quotient is a polynomial in \(y\).

In both proofs we first clear denominators to obtain a polynomial identity. We then cancel factors of the form \(y-c\) from both sides, one at a time.

\stephead{Preliminary 1. When can we factor out \(y-c\)?}
Write \(P(x,y)=\sum_{j=0}^m p_j(y)x^j\in\C[x,y]\). For each \(c\in\C\) we have
\[
 \begin{aligned}
 P(x,c)\equiv0
 &\ \Longleftrightarrow\ p_0(c)=p_1(c)=\cdots=p_m(c)=0\\
 &\ \Longleftrightarrow\ (y-c)\mid P(x,y).
 \end{aligned}
\]
The first equivalence expresses what it means for a polynomial in \(x\) to be the zero polynomial. For the second, dividing \(p_j(y)\) by \(y-c\) leaves the remainder \(p_j(c)\). If all these remainders vanish, we can factor \(y-c\) out of every term.

For example, take \(P(x,y)=(y-2)x+y^2-4\). We have \(P(x,2)\equiv0\), and indeed
\[
 P(x,y)=(y-2)(x+y+2).
\]
At the point \((0,-2)\) we also have \(P(0,-2)=0\). Yet \(P(x,-2)=-4x\), so \(y+2\) does not divide \(P(x,y)\). The test requires \textbf{every coefficient} of the polynomial in \(x\) to vanish at the chosen value of \(y\).

\stephead{Preliminary 2. For every \(c\), the polynomial \(F(x,c)\) is nonzero.}
If the coefficients of \(F(x,y)\) had a common nonconstant factor \(h(y)\), we could write
\[
 F(x,y)=h(y)K(x,y),\qquad \deg_x K=\deg_x F>0.
\]
Both \(h(y)\) and \(K(x,y)\) would be nonconstant, contradicting irreducibility in \(\C[x,y]\). Thus \(F(x,y)\) is primitive in the sense of Definition~\ref{def:primitive}. In particular, \(y-c\) cannot divide all its coefficients. Preliminary 1 now gives
\[
 F(x,c)\not\equiv0\qquad(c\in\C).
\]
We shall use this property in part (ii).

\stephead{Proof of (i). Removing denominators from a factorisation.}
Suppose for a contradiction that \(F(x,y)=R(x,y)S(x,y)\) in \(\C(y)[x]\), where \(\deg_x R>0\) and \(\deg_x S>0\). Let \(a(y)\) be the product of the denominators of the coefficients of \(R(x,y)\), and define \(b(y)\) in the same way for \(S(x,y)\). Then
\[
 A(x,y)=a(y)R(x,y),\qquad B(x,y)=b(y)S(x,y)
\]
both belong to \(\C[x,y]\). Since \(a(y)\) and \(b(y)\) are nonzero and independent of \(x\), multiplication by them preserves degree in \(x\). Putting \(d(y)=a(y)b(y)\), we obtain
\[
 d(y)F(x,y)=A(x,y)B(x,y),\qquad \deg_x A>0,\quad\deg_x B>0.
 \tag{*}
\]

If \(d(y)\) is nonconstant, it has a root \(c\in\C\) by Lemma~\ref{lem:fta}. We have cleared the denominators, so \((*)\) is a polynomial identity. We can therefore set \(y=c\) even though \(d(c)=0\). This gives
\[
 0=A(x,c)B(x,c).
\]
If both factors were nonzero polynomials in \(x\), the leading coefficient of their product would be the product of their leading coefficients and hence nonzero. Thus \(A(x,c)\equiv0\) or \(B(x,c)\equiv0\).

Suppose, for example, that \(A(x,c)\equiv0\). By Preliminary 1 we can exhibit and cancel one common factor on the two sides as follows.
\[
 \begin{aligned}
  (y-c)d_1(y)F(x,y)&=(y-c)A_1(x,y)B(x,y),\\
  d_1(y)F(x,y)&=A_1(x,y)B(x,y).
 \end{aligned}
\]
If \(B(x,c)\equiv0\), we can take \(y-c\) out of \(B(x,y)\) instead. Either way, the degree of \(d(y)\) drops by one, and both factors on the right retain their degrees in \(x\).

After finitely many cancellations the multiplier on the left is a nonzero constant \(k\). Denote the remaining factors by \(A_*(x,y)\) and \(B_*(x,y)\). Then
\[
 F(x,y)=\bigl(k^{-1}A_*(x,y)\bigr)B_*(x,y).
\]
Both factors belong to \(\C[x,y]\) and have positive degree in \(x\). This contradicts the irreducibility of \(F(x,y)\) in \(\C[x,y]\), proving (i).

\stephead{Proof of (ii). Removing denominators from the quotient.}
If \(G(x,y)\equiv0\), the quotient is zero. Suppose now that \(G(x,y)\not\equiv0\). By hypothesis \(G(x,y)=F(x,y)Q(x,y)\) for some \(Q(x,y)\in\C(y)[x]\). Clearing the denominators of the coefficients of the quotient gives
\[
 d(y)G(x,y)=F(x,y)B(x,y),\qquad
 B(x,y)=d(y)Q(x,y)\in\C[x,y],
 \tag{**}
\]
where \(d(y)\) is a nonzero polynomial. This time we must keep the factor \(F(x,y)\) intact. If \(d(y)\) is nonconstant, choose a root \(c\) by Lemma~\ref{lem:fta}. Setting \(y=c\) in \((**)\) and using Preliminary 2 gives
\[
 0=F(x,c)B(x,c)
 \quad\text{and}\quad F(x,c)\not\equiv0
 \quad\Longrightarrow\quad B(x,c)\equiv0.
\]
Thus Preliminary 1 guarantees that we can take \(y-c\) out of \(B(x,y)\). Dividing both sides by \(y-c\) gives
\[
 \frac{d(y)}{y-c}\,G(x,y)=F(x,y)\,\frac{B(x,y)}{y-c},
\]
where both fractions are polynomials. Repeating this step until \(d(y)\) reduces to a nonzero constant \(k\), we obtain a polynomial \(B_*(x,y)\in\C[x,y]\) such that
\[
 G(x,y)=F(x,y)\underbrace{\bigl(k^{-1}B_*(x,y)\bigr)}_{\text{quotient in }\C[x,y]}.
\]
This proves (ii).
\end{proof}

\begin{propn}[Elimination of one variable]\label{prep:elim}
Let \(F,G\in\C[x,y]\). If \(F\) is irreducible, \(\deg_x F>0\) and \(F\nmid G\), then there exist \(A,B\in\C[x,y]\) and \(d\in\C[y]\) such that
\begin{equation}\label{eq:elim}
 A(x,y)F(x,y)+B(x,y)G(x,y)=d(y),\qquad d(y)\not\equiv0 .
\end{equation}

\end{propn}
\begin{proof}
By Lemma~\ref{lem:primitive}, \(F,G\) have no common nonconstant factor in \(\C(y)[x]\). Lemma~\ref{lem:euclid} gives \(SF+TG=1\) for some \(S,T\in\C(y)[x]\). Let \(d(y)\) be the product of all the denominators in the coefficients. Multiplying both sides by it gives \(A=dS,\ B=dT\).
\end{proof}

\begin{corol}[Irreducible factors and divisibility of products]\label{cor:prime}
Every nonconstant polynomial in \(\C[x,y]\) factors into irreducibles. Moreover, if \(F\) is irreducible and \(F\mid GH\), then \(F\mid G\) or \(F\mid H\).
\end{corol}
\begin{proof}
Factoring terminates since the total degrees of the factors decrease at each step. Suppose \(F\nmid G\). If the variable \(x\) occurs in \(F\), multiply the identity \(SF+TG=1\) from the proof of Proposition~\ref{prep:elim} by \(H\). In \(\C(y)[x]\) we obtain \(F\mid H\), which descends to the original ring by Lemma~\ref{lem:primitive}. If \(F\) involves only \(y\), Lemma~\ref{lem:fta} says that \(F\) is a scalar multiple of \(y-c\). Then \(G(x,c)\ne0\) and \(G(x,c)H(x,c)=0\) imply \(H(x,c)=0\), again giving \(F\mid H\).
\end{proof}

\subsection*{Why the multiplicity at a saddle is at most one}\addcontentsline{toc}{subsection}{Why the multiplicity at a saddle is at most one}

\begin{defn}[Equilibria and saddles]\label{def:saddle}
In a planar system \(\dot x=P(x,y),\ \dot y=R(x,y)\), a point where both \(P,R\) vanish is an \textbf{equilibrium}. It is a \textbf{saddle} if the Jacobian there has two real eigenvalues of opposite signs. A dot denotes the time derivative. For this system define invariant polynomials by replacing \(X\) in Definition~\ref{def:curve} with \(P\partial_x+R\partial_y\).
\end{defn}

\begin{exam}[Different behaviour in two directions]
The system \(\dot x=-3x,\ \dot y=2y\) has solutions \(x(t)=x(0)e^{-3t},\ y(t)=y(0)e^{2t}\). The eigenvalues \(-3,2\) make the origin a saddle.
\end{exam}

\begin{defn}[Formal power series and order]\label{def:series}
Over a field \(K\) a sequence \((a_j)_{j\ge0}\) written as \(\sum_{j\ge0}a_jy^j\) is called a \textbf{formal power series}. We impose no convergence condition. Sums and products use the coefficient formulas of Definition~\ref{def:poly}. Differentiation replaces each positive-degree term by \(j a_jy^{j-1}\) and kills the constant term. Write \(\order_y\) for the degree of the first nonzero term of a nonzero series.
\end{defn}

\begin{lem}[Products of formal power series]\label{lem:series}
The product rule holds for formal power series. For nonzero series \(A,B\) we have \(AB\ne0\) and \(\order_y(AB)=\order_y A+\order_y B\).
\end{lem}
\begin{proof}
Only finitely many terms enter each coefficient, so the polynomial proof of the product rule applies. The lowest term of the product is the product of the two leading terms, with nonzero coefficient.
\end{proof}

\Needspace{5\baselineskip}
\begin{lem}[Intersection multiplicity at a saddle]\label{lem:saddle}
Let \(P,Q\in\C[x,y]\) and put
\[
 X=P(x,y)\partial_x+yQ(x,y)\partial_y,\qquad
 P(x,y)=\alpha x+\beta y+O(2),\qquad Q(0,0)=\gamma.
\]
Here \(O(2)\) denotes a sum of terms of total degree at least \(2\), and
\(\alpha,\gamma\) are real numbers with \(\alpha\gamma<0\).

Suppose that \(F\in\C[x,y]\) is irreducible, is not a constant multiple of \(y\), and satisfies
\begin{equation*}\tag{I}\label{eq:sad-inv}
 P(x,y)F_x(x,y)+yQ(x,y)F_y(x,y)=H(x,y)F(x,y)
\end{equation*}
for some \(H\in\C[x,y]\). Then \(A(x)=F(x,0)\) satisfies
\[
 A(x)\not\equiv0,\qquad \order_0 A\le1.
\]
Equivalently, either \(A(0)\ne0\), or \(A(0)=0\) and \(A'(0)\ne0\).
\end{lem}

\stephead{Remark (the line \(y=0\) and the polynomial \(F\)).}
Put \(G(x,y)=y\). Then
\[
 (XG)(x,y)=P(x,y)\cdot0+yQ(x,y)\cdot1=Q(x,y)G(x,y).
\]
Thus \(G\) is an invariant polynomial with cofactor \(Q\) by Definition~\ref{def:curve}.
The invariance of the line \(y=0\) follows from the form of \(X\).
Equation~\eqref{eq:sad-inv} concerns a second invariant polynomial \(F\), with cofactor \(H\).

\stephead{Notation and proof outline.}
Write \(\C[\![s]\!]\) for the formal power series with complex coefficients as in Definition~\ref{def:series}.
Using Sublemmas~\ref{sp:coef}--\ref{sp:sub}, we show that if \(k=\order_0 A\ge2\), then \(F\) and \(F_x\) have a common formal root \(x=h(y)\) (Sublemmas~\ref{sp:value} and~\ref{sp:deriv}). Proposition~\ref{prep:elim} then gives a contradiction.

\begin{saddlepart}[Comparing coefficients in one variable]\label{sp:coef}
Let \(a(s),b(s),B(s)\in\C[\![s]\!]\) satisfy
\[
 s\,a(s)B'(s)=b(s)B(s).
\]
If \(B(s)\not\equiv0\) and \(m=\order_s B\), then \(b(0)=m a(0)\).
In particular, if \(a(0)\) and \(b(0)\) are real numbers of opposite signs, then \(B(s)\equiv0\).
\end{saddlepart}
\begin{proof}
Suppose \(B(s)\not\equiv0\) and write \(B(s)=\sum_{j\ge m}c_js^j\) with \(c_m\ne0\).
Termwise differentiation gives
\[
 sB'(s)=m c_m s^m+\sum_{j>m}j c_j s^j.
\]
This also holds for \(m=0\), when the constant term on the right vanishes.
Both \(sB'(s)\) and \(B(s)\) have zero coefficients in degrees below \(m\). Comparing the coefficients of \(s^m\) gives
\[
 a(0)m c_m=b(0)c_m.
\]
Since \(c_m\ne0\), we have \(b(0)=m a(0)\). As \(m\) is a nonnegative integer, this is impossible if \(a(0)\) and \(b(0)\) have opposite signs.
\end{proof}

\begin{saddlepart}[Order on the line \(y=0\) and the cofactor]\label{sp:axis}
Under the hypotheses of Lemma~\ref{lem:saddle}, the polynomial \(A(x)=F(x,0)\) is nonzero.
Moreover, for \(k=\order_0 A\) we have
\[
 H(0,0)=k\alpha.
\]
\end{saddlepart}
\begin{proof}
If \(A(x)\equiv0\), every term of \(F(x,y)\) is divisible by \(y\).
Irreducibility then gives \(F(x,y)=cy\) with \(c\in\C\), \(c\ne0\), contrary to hypothesis.
Hence \(k=\order_0 A\) is defined by Definition~\ref{def:mult}.

The constant and linear terms of \(P(x,0)\) are \(0\) and \(\alpha x\), respectively.
Thus \(P(x,0)=x a(x)\) for a polynomial \(a(x)\) with \(a(0)=\alpha\).
Setting \(y=0\) in \eqref{eq:sad-inv} and using \(F_x(x,0)=A'(x)\) gives
\[
 x a(x) A'(x)=H(x,0)A(x).
\]
Apply Sublemma~\ref{sp:coef} with \(s=x,\ B(x)=A(x),\ b(x)=H(x,0)\).
\end{proof}

\stephead{Example (the lowest term of a derivative).}
Suppose \(k\ge1\), \(A(x)=x^k L(x)\) and \(L(x)=a_0+\sum_{j=1}^m a_jx^j\) with \(a_0\ne0\). Termwise differentiation gives
\[
 A'(x)=k a_0x^{k-1}+\sum_{j=1}^m(k+j)a_jx^{k+j-1}.
\]
For \(j\ge1\), we have \(k+j-1\ge k\), so the lowest term is \(kL(0)x^{k-1}\).
For example, if \(A(x)=x^3(2+5x+x^2)\), then \(A'(x)=6x^2+20x^3+5x^4\).

\begin{saddlepart}[Existence and uniqueness of a formal series \(h(y)\)]\label{sp:series}
Let \(P,Q\) satisfy the hypotheses of Lemma~\ref{lem:saddle}. There is a unique \(h(y)\in\C[\![y]\!]\) with \(h(0)=0\) satisfying
\begin{equation*}\tag{II}\label{eq:saddle-graph}
 yQ(h(y),y)h'(y)=P(h(y),y).
\end{equation*}
\end{saddlepart}
\begin{proof}
Write \(P(x,y)=\alpha x+\beta y+P_2(x,y)\) and \(Q(x,y)=\gamma+Q_1(x,y)\).
Every term of \(P_2\) has total degree at least \(2\), and every term of \(Q_1\) has total degree at least \(1\).
For \(h(y)=\sum_{j\ge1}h_j y^j\), equation~\eqref{eq:saddle-graph} is equivalent to
\[
 \gamma yh'(y)-\alpha h(y)
 =\beta y+P_2(h(y),y)-yh'(y)Q_1(h(y),y).
\]
Both constant terms vanish. For \(j\ge1\), the coefficient of \(y^j\) on the left is \((j\gamma-\alpha)h_j\).

Apart from \(\beta y\), each term on the right is a constant times a product of at least two factors chosen from \(h(y),y,yh'(y)\).
Each factor has zero constant term. Choosing a term of degree at least \(j\) from one factor forces the product to have degree at least \(j+1\), since a second factor contributes at least one more power of \(y\).
Thus the coefficient of \(y^j\) on the right depends only on \(h_1,\ldots,h_{j-1}\).

For \(j=1\) we obtain \((\gamma-\alpha)h_1=\beta\).
Once \(h_1,\ldots,h_{j-1}\) are known, the condition \(\alpha\gamma<0\) gives \(j\gamma-\alpha\ne0\), so the equation determines \(h_j\) uniquely.
Induction gives all coefficients and proves \eqref{eq:saddle-graph} in every degree.
\end{proof}

\begin{saddlepart}[Substitution and differentiation]\label{sp:sub}
Let \(h(y)\) be the series of Sublemma~\ref{sp:series} and put \(q(y)=Q(h(y),y)\).
For every \(T\in\C[x,y]\), the following identity holds in \(\C[\![y]\!]\).
\begin{equation*}\tag{III}\label{eq:sad-sub}
 yq(y)\frac{d}{dy}T(h(y),y)=(XT)(h(y),y).
\end{equation*}
\end{saddlepart}
\begin{proof}
Substitution into a polynomial uses finitely many sums and products.
Applying the product rule of Lemma~\ref{lem:series} to each monomial \(h(y)^i y^j\) gives
\[
 \frac{d}{dy}T(h(y),y)=T_x(h(y),y)h'(y)+T_y(h(y),y).
\]
Multiplication by \(yq(y)\) and equation~\eqref{eq:saddle-graph} give
\[
 \begin{aligned}
 yq(y)\frac{d}{dy}T(h(y),y)
 &=P(h(y),y)T_x(h(y),y)+yq(y)T_y(h(y),y)\\
 &=(XT)(h(y),y).
 \end{aligned}
\]
This calculation requires no convergence assumption.
\end{proof}

\stephead{Notation.}
In the next two sublemmas we use the series \(h(y)\) from Sublemma~\ref{sp:series} and write
\[
 q(y)=Q(h(y),y),\qquad b(y)=H(h(y),y).
\]
Since \(h(0)=0\), we have \(q(0)=\gamma\) and \(b(0)=H(0,0)\).

\begin{saddlepart}[Substitution into \(F\)]\label{sp:value}
Under the hypotheses of Lemma~\ref{lem:saddle}, if \(k=\order_0 A\ge1\), then \(F(h(y),y)\equiv0\).
\end{saddlepart}
\begin{proof}
Put \(B_0(y)=F(h(y),y)\). Taking \(T=F\) in \eqref{eq:sad-sub} and applying \eqref{eq:sad-inv} gives
\[
 yq(y)B_0'(y)=b(y)B_0(y).
\]
By Sublemma~\ref{sp:axis}, \(b(0)=k\alpha\). Since \(k\ge1\), the numbers \(q(0)=\gamma\) and \(b(0)=k\alpha\) have opposite signs.
Sublemma~\ref{sp:coef} yields \(B_0(y)\equiv0\).
\end{proof}

\begin{saddlepart}[Substitution into \(F_x\)]\label{sp:deriv}
Under the hypotheses of Lemma~\ref{lem:saddle}, if \(k=\order_0 A\ge2\), then \(F_x(h(y),y)\equiv0\).
\end{saddlepart}
\begin{proof}
Put \(B_1(y)=F_x(h(y),y)\). Sublemma~\ref{sp:value} gives \(F(h(y),y)\equiv0\).
Differentiation with respect to \(y\) gives
\[
 0=B_1(y)h'(y)+F_y(h(y),y),\qquad F_y(h(y),y)=-h'(y)B_1(y).
\]

Next differentiate \eqref{eq:sad-inv} with respect to \(x\), keeping \(x,y\) independent. The product rule gives
\[
 \begin{aligned}
 &P_x(x,y)F_x(x,y)+P(x,y)F_{xx}(x,y)\\
 &\quad +yQ_x(x,y)F_y(x,y)+yQ(x,y)F_{xy}(x,y)\\
 &=H_x(x,y)F(x,y)+H(x,y)F_x(x,y).
 \end{aligned}
\]
The second and fourth terms on the left sum to \((X F_x)(x,y)\).
Now substitute \(x=h(y)\). By \eqref{eq:sad-sub} with \(T=F_x\), this sum becomes \(yq(y)B_1'(y)\).
The first term on the right vanishes because \(F(h(y),y)=0\). Hence
\[
 P_x(h(y),y)B_1(y)+yq(y)B_1'(y)-yQ_x(h(y),y)h'(y)B_1(y)=b(y)B_1(y).
\]
Rearranging gives
\[
 \begin{aligned}
 yq(y)B_1'(y)&=c(y)B_1(y),\\
 c(y)&=b(y)-P_x(h(y),y)+yQ_x(h(y),y)h'(y).
 \end{aligned}
\]
Using \(P_x(0,0)=\alpha\) and Sublemma~\ref{sp:axis}, we obtain
\[
 c(0)=k\alpha-\alpha+0=(k-1)\alpha.
\]
Since \(k\ge2\), the numbers \(c(0)\) and \(q(0)=\gamma\) have opposite signs.
Sublemma~\ref{sp:coef} gives \(B_1(y)\equiv0\).
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[\textbf{Proof of Lemma~\ref{lem:saddle}}]
By Sublemma~\ref{sp:axis}, \(A(x)\not\equiv0\).
Suppose \(k=\order_0 A\ge2\). For the same series \(h(y)\) from Sublemma~\ref{sp:series}, Sublemmas~\ref{sp:value} and~\ref{sp:deriv} give
\[
 F(h(y),y)=F_x(h(y),y)=0.
\]
Since \(\deg_x F\ge\deg A\ge k\ge2\), we have \(F_x\not\equiv0\) and \(\deg_x F_x<\deg_x F\).
Thus \(F\nmid F_x\). Irreducibility of \(F\) allows us to apply Proposition~\ref{prep:elim} to \(F,F_x\).
There exist \(M,N\in\C[x,y]\) and a nonzero polynomial \(d\in\C[y]\) such that
\[
 M(x,y)F(x,y)+N(x,y)F_x(x,y)=d(y).
\]
Substituting \(x=h(y)\) makes the left side the zero series. The polynomial \(d(y)\) on the right has at least one nonzero coefficient, so it is nonzero as a formal series. This contradiction proves \(k\le1\).
\end{proof}

\stephead{Remark (interpretation in terms of solutions).}
The following interpretation of \eqref{eq:saddle-graph} is independent of the proof.
For a solution of \(\dot x(t)=P(x(t),y(t)),\ \dot y(t)=y(t)Q(x(t),y(t))\), Lemma~\ref{lem:initial} gives
\[
 y(t)=y(0)\exp\!\left(\int_0^t Q(x(s),y(s))\,ds\right).
\]
Thus \(y(0)=0\) implies \(y(t)=0\) throughout the interval of existence, by the same argument as in Proposition~\ref{pr:invariant}.

For a differentiable function \(g\), the graph \(x=g(y)\) is invariant if every solution satisfies
\[
 x(0)=g(y(0))\quad\Longrightarrow\quad x(t)=g(y(t))
\]
on each interval containing \(0\) where the solution exists and \(y(t)\) belongs to the domain of \(g\).
If a solution with initial value \((g(c),c)\) satisfies this relation, the chain rule gives
\[
 P(g(c),c)=\dot x(0)=g'(c)\dot y(0)=g'(c)cQ(g(c),c).
\]
When this holds for each \(c\), the identity has the form of \eqref{eq:saddle-graph}.
Sublemma~\ref{sp:series} treats \(h(y)\) as a formal series, without assuming that it is a polynomial or that it converges.

\stephead{Example (the line \(x=y\)).}
For \(\dot x=-x+2y,\ \dot y=y\) we have \(\frac{d}{dt}(x(t)-y(t))=-(x(t)-y(t))\).
Hence \(x(t)-y(t)=(x(0)-y(0))e^{-t}\) and the line \(x=y\) is invariant.
The solution with initial value \((1,1)\) is \((x(t),y(t))=(e^t,e^t)\).

\Needspace{10\baselineskip}
\subsection*{Orders on the axes and the remaining index}\addcontentsline{toc}{subsection}{Orders on the axes and the remaining index}

\Needspace{5\baselineskip}
\begin{theo}[Classification of the irreducible invariant curves]\label{th:axes}
Let \(n\ge0\) with \(n\notin\{0,1,5\}\). The irreducible invariant algebraic curves of \(X\) are precisely the two coordinate axes \(u=0,\ v=0\).
\end{theo}
\begin{proof}
By Proposition~\ref{pr:axesline}, both coordinate axes are invariant. The linear polynomials \(u\) and \(v\) defining them are irreducible. Suppose there is another irreducible invariant algebraic curve \(F(u,v)=0\). For the operator
\[
 X=u(3-u-nv)\partial_u+v(u+v-1)\partial_v
\]
of Proposition~\ref{pr:phase}, we then have \((XF)(u,v)=H(u,v)F(u,v)\) for some \(H\in\C[u,v]\). We shall express \(X\) in coordinates centred at each equilibrium where we use Lemma~\ref{lem:saddle} and check its hypotheses.

\stephead{The orders \(p,q\) on the axes.}
If \(u\) or \(v\) divided \(F\), irreducibility would make \(F\) a constant multiple of that variable. This would give one of the two axes, which we have excluded. Lemma~\ref{lem:axes} therefore applies. After normalising \(F(0,0)=1\), we have nonnegative integers \(p,q\) such that
\[
 F(u,0)=(1-u/3)^p,\qquad F(0,v)=(1-v)^q,\qquad H(u,v)=-pu+qv.
\]
Lemma~\ref{lem:compat} and \(n\notin\{0,1\}\) give \(3q=(n-2)p\). Lemma~\ref{lem:positive} gives \(p>0\).

\stephead{Coordinates at the equilibrium \((3,0)\).}
Put \(x=u-3,\ y=v\). The point \((3,0)\) becomes the origin and the line \(v=0\) becomes \(y=0\). We have \(u=x+3,\ v=y\), and the chain rule gives \(\partial_u=\partial_x,\ \partial_v=\partial_y\). Hence
\[
\begin{aligned}
 X&=(x+3)\bigl(3-(x+3)-ny\bigr)\partial_x+y\bigl((x+3)+y-1\bigr)\partial_y\\
  &=(x+3)(-x-ny)\partial_x+y(2+x+y)\partial_y\\
  &=\underbrace{(-3x-3ny-x^2-nxy)}_{P_1(x,y)}\partial_x
       +y\underbrace{(2+x+y)}_{Q_1(x,y)}\partial_y .
\end{aligned}
\]
Take \(P=P_1,\ Q=Q_1\) in Lemma~\ref{lem:saddle}. The constant term of \(P_1\) is zero, its linear part is \(-3x-3ny\), and the remaining terms are quadratic. Thus
\[
 \alpha=-3,\qquad \beta=-3n,\qquad \gamma=Q_1(0,0)=2,\qquad
 \alpha\gamma=-6<0.
\]

\stephead{The transformed polynomial and the bound on \(p\).}
Put \(\widetilde F(x,y)=F(x+3,y)\) and \(\widetilde H(x,y)=H(x+3,y)\). If \(\widetilde F\) were a product of two nonconstant polynomials, substituting \(x=u-3,\ y=v\) would give such a factorisation of \(F\). Hence \(\widetilde F\) is irreducible. Also, \(\widetilde F(x,y)=cy\) would give \(F(u,v)=cv\), so \(\widetilde F\) is not a constant multiple of \(y\).

Since \(\widetilde F_x(x,y)=F_u(x+3,y)\) and \(\widetilde F_y(x,y)=F_v(x+3,y)\), we have
\[
\begin{aligned}
 P_1(x,y)\widetilde F_x(x,y)+yQ_1(x,y)\widetilde F_y(x,y)
   &=(XF)(x+3,y)\\
   &=\widetilde H(x,y)\widetilde F(x,y).
\end{aligned}
\]
This is precisely \eqref{eq:sad-inv} in Lemma~\ref{lem:saddle}. We have now checked all its hypotheses. For \(A_1(x)=\widetilde F(x,0)\), the lemma gives \(\order_0 A_1\le1\). But
\[
 A_1(x)=F(x+3,0)=\left(1-\frac{x+3}{3}\right)^p
       =\left(-\frac13\right)^p x^p.
\]
Consequently \(\order_0 A_1=p\). The integer \(p\) satisfies \(0<p\le1\), so \(p=1\). Substituting in \(3q=(n-2)p\) gives
\[
 n=2+3q.
\]
We distinguish the cases \(q\ge1\) and \(q=0\).

\stephead{Case \(q\ge1\). Coordinates at the equilibrium \((0,1)\).}
In this case \(n=2+3q\ge5\). To make \(u=0\) the line \(y=0\), put \(x=v-1,\ y=u\). This sends \((0,1)\) to the origin. Now \(u=y,\ v=x+1\) and \(\partial_u=\partial_y,\ \partial_v=\partial_x\), so
\[
\begin{aligned}
 X&=y\bigl(3-y-n(x+1)\bigr)\partial_y+(x+1)\bigl(y+(x+1)-1\bigr)\partial_x\\
  &=(x+1)(x+y)\partial_x+y(3-n-nx-y)\partial_y\\
  &=\underbrace{(x+y+x^2+xy)}_{P_2(x,y)}\partial_x
        +y\underbrace{(3-n-nx-y)}_{Q_2(x,y)}\partial_y .
\end{aligned}
\]
The constant term of \(P_2\) is zero, its linear part is \(x+y\), and the remaining terms are quadratic. Thus
\[
 \alpha=1,\qquad\beta=1,\qquad\gamma=Q_2(0,0)=3-n,\qquad
 \alpha\gamma=3-n<0.
\]
The last inequality uses \(n\ge5\).

\stephead{The transformed polynomial and the bound on \(q\).}
Put \(\widehat F(x,y)=F(y,x+1)\) and \(\widehat H(x,y)=H(y,x+1)\). Substituting \(x=v-1,\ y=u\) in any nontrivial factorisation of \(\widehat F\) would give one of \(F\). Hence \(\widehat F\) is irreducible. If \(\widehat F(x,y)=cy\), then \(F(u,v)=cu\), which we excluded. Thus \(\widehat F\) is not a constant multiple of \(y\).
This time \(\widehat F_x(x,y)=F_v(y,x+1)\) and \(\widehat F_y(x,y)=F_u(y,x+1)\), so
\[
\begin{aligned}
 P_2(x,y)\widehat F_x(x,y)+yQ_2(x,y)\widehat F_y(x,y)
   &=(XF)(y,x+1)\\
   &=\widehat H(x,y)\widehat F(x,y).
\end{aligned}
\]
All the hypotheses of Lemma~\ref{lem:saddle} hold. For \(A_2(x)=\widehat F(x,0)\), the lemma gives \(\order_0 A_2\le1\). Since
\[
 A_2(x)=F(0,x+1)=\bigl(1-(x+1)\bigr)^q=(-1)^q x^q,
\]
we have \(\order_0 A_2=q\). Thus \(1\le q\le1\), so \(q=1\). It follows that \(n=2+3q=5\), contrary to the hypothesis of the theorem.

\stephead{Case \(q=0\). Comparing coefficients at \((-1,2)\).}
In this case \(n=2\), so \(\alpha\gamma=3-n=1>0\) at \((0,1)\). Lemma~\ref{lem:saddle} therefore does not apply at that point.

Since \(p=1,\ q=0\), we have \(H(u,v)=-u\). The polynomial identity \((XF)(u,v)=H(u,v)F(u,v)\) holds even at points outside the physical trajectory. At \(u=-1,\ v=2\) both \(3-u-2v\) and \(u+v-1\) vanish. Thus \((XF)(-1,2)=0\). Since \(H(-1,2)=1\), we obtain \(F(-1,2)=0\).

\stephead{The coefficient matrix of the linear part.}
Put \(s=u+1,\ t=v-2\) to move the equilibrium \((-1,2)\) to the origin. Substituting \(u=s-1,\ v=t+2\) in \(X\) and expanding the two coefficients gives
\[
\begin{aligned}
 X&=A(s,t)\partial_s+B(s,t)\partial_t,\\
 A(s,t)&=(s-1)(-s-2t)=s+2t-s^2-2st,\\
 B(s,t)&=(t+2)(s+t)=2s+2t+st+t^2.
\end{aligned}
\]
Group the terms according to the total degree of the coefficients and write \(X=X_1+X_2\), where
\[
\begin{aligned}
 X_1&=(s+2t)\partial_s+(2s+2t)\partial_t,\\
 X_2&=(-s^2-2st)\partial_s+(st+t^2)\partial_t.
\end{aligned}
\]
The subscripts refer to the degrees of the coefficients. Both operators differentiate only once.

Apply \(X_1\) to the coordinate functions \(s\) and \(t\). For example, since \(\partial_s s=1\) and \(\partial_t s=0\), we get \(X_1s=(s+2t)\cdot1+(2s+2t)\cdot0=s+2t\). Similarly \(X_1t=2s+2t\). Writing the two results as a column gives
\[
 \begin{pmatrix}X_1s\\ X_1t\end{pmatrix}
 =\begin{pmatrix}s+2t\\2s+2t\end{pmatrix}
 =\underbrace{\begin{pmatrix}1&2\\2&2\end{pmatrix}}_{M}
  \begin{pmatrix}s\\t\end{pmatrix}.
\]
The first row of \(M\) lists the coefficients of \(s,t\) in \(s+2t\), and the second row lists those in \(2s+2t\). This is the Jacobian matrix of the map \((s,t)\mapsto(A(s,t),B(s,t))\) at the origin. Indeed,
\[
 M=\begin{pmatrix}
 A_s(0,0)&A_t(0,0)\\
 B_s(0,0)&B_t(0,0)
 \end{pmatrix}.
\]
Each first partial derivative of a quadratic term is either zero or a linear term, so it vanishes at the origin.

\stephead{Why we compare the terms of least degree.}
Put \(G(s,t)=F(s-1,t+2)\). Since \(H(s-1,t+2)=1-s\), the invariance identity becomes
\[
 (X_1G)(s,t)+(X_2G)(s,t)=(1-s)G(s,t).
\]
The polynomial \(G\) is nonzero and satisfies \(G(0,0)=F(-1,2)=0\). Let \(m\) be the least total degree among the nonzero terms of \(G\), and let \(G_m(s,t)\) be the sum of the terms of degree \(m\). Then \(m\ge1\).

Differentiating a monomial of degree \(k\) once gives zero or a term of degree \(k-1\). Multiplying the resulting nonzero term by a linear term gives degree \(k\), while multiplying by a quadratic term gives degree \(k+1\). Hence every term in \(X_2G\) and in \(-sG\) has degree at least \(m+1\). Equating the terms of degree \(m\) gives
\[
 (X_1G_m)(s,t)=G_m(s,t).
\]
This is an exact identity obtained by comparing coefficients.

\stephead{Diagonalising the matrix \(M\).}
The expression \(X_1s=s+2t\) involves both \(s\) and \(t\). We seek coordinates \(x,y\) such that \(X_1x\) is a constant multiple of \(x\) and \(X_1y\) is a constant multiple of \(y\). We first compute the characteristic polynomial of \(M\).
\[
 \det(\lambda I-M)
 =\begin{vmatrix}\lambda-1&-2\\-2&\lambda-2\end{vmatrix}
 =(\lambda-1)(\lambda-2)-4=\lambda^2-3\lambda-2.
\]
Thus the eigenvalues are \(\lambda_\pm=(3\pm\sqrt{17})/2\). Each eigenvalue \(\lambda\) satisfies \(\lambda^2=3\lambda+2\), so
\[
 M\begin{pmatrix}2\\\lambda-1\end{pmatrix}
 =\begin{pmatrix}2\lambda\\2+2\lambda\end{pmatrix}
 =\lambda\begin{pmatrix}2\\\lambda-1\end{pmatrix}.
\]
Let \(S\) have these two eigenvectors as its columns. Since \(\det S=2(\lambda_--\lambda_+)\ne0\), the matrix is invertible. We obtain
\[
 S=\begin{pmatrix}2&2\\\lambda_+-1&\lambda_--1\end{pmatrix}
 ,\qquad
 S^{-1}MS=\begin{pmatrix}\lambda_+&0\\0&\lambda_-\end{pmatrix}.
\]

\stephead{From the diagonal matrix to the differential operator.}
Define the new coordinates by
\[
 \begin{pmatrix}x\\y\end{pmatrix}=S^{-1}\begin{pmatrix}s\\t\end{pmatrix},
 \qquad
 \begin{pmatrix}s\\t\end{pmatrix}=S\begin{pmatrix}x\\y\end{pmatrix}.
\]
The entries of \(S^{-1}\) are constants. Applying \(X_1\) to each component therefore gives
\[
\begin{aligned}
 \begin{pmatrix}X_1x\\X_1y\end{pmatrix}
 &=S^{-1}\begin{pmatrix}X_1s\\X_1t\end{pmatrix}
 =S^{-1}M\begin{pmatrix}s\\t\end{pmatrix}\\
 &=S^{-1}MS\begin{pmatrix}x\\y\end{pmatrix}
 =\begin{pmatrix}\lambda_+x\\\lambda_-y\end{pmatrix}.
\end{aligned}
\]
For every polynomial \(T(x,y)\), the chain rule now gives
\[
\begin{aligned}
 X_1\bigl(T(x,y)\bigr)
 &=(X_1x)T_x(x,y)+(X_1y)T_y(x,y)\\
 &=\lambda_+xT_x(x,y)+\lambda_-yT_y(x,y).
\end{aligned}
\]
Thus in these coordinates \(X_1=\lambda_+x\partial_x+\lambda_-y\partial_y\).

\stephead{Comparing coefficients one monomial at a time.}
Write \(F_m(x,y)\) for the polynomial obtained by substituting \(s=2x+2y,\ t=(\lambda_+-1)x+(\lambda_--1)y\) in \(G_m(s,t)\). The substitution is invertible, so \(G_m\not\equiv0\) implies \(F_m\not\equiv0\). In the new coordinates our identity reads
\[
 (\lambda_+x\partial_x+\lambda_-y\partial_y)F_m(x,y)=F_m(x,y).
\]
For nonnegative integers \(i,j\) we have
\[
\begin{aligned}
 X_1(x^iy^j)
 &=\lambda_+x\partial_x(x^iy^j)+\lambda_-y\partial_y(x^iy^j)\\
 &=i\lambda_+x^iy^j+j\lambda_-x^iy^j
 =(i\lambda_++j\lambda_-)x^iy^j.
\end{aligned}
\]
This formula also holds when \(i=0\) or \(j=0\). Each monomial maps to a constant multiple of itself. Thus no other monomial can contribute to the coefficient of \(x^iy^j\).

Choose a nonzero term \(cx^iy^j\) of \(F_m(x,y)\). Comparing the coefficients of \(x^iy^j\) on both sides gives \(c(i\lambda_++j\lambda_-)=c\). Since \(c\ne0\), we obtain
\[
 i\lambda_++j\lambda_-=1,\qquad
 3(i+j)+(i-j)\sqrt{17}=2.
\]
Since \(\sqrt{17}\) is irrational, we must have \(i=j\). This leaves \(3i=1\), which is impossible for an integer \(i\). Both cases lead to a contradiction, so the only irreducible invariant algebraic curves are the two coordinate axes.
\end{proof}

\Needspace{9\baselineskip}
\section{The differential field of the phase variables}\label{sec:rational}

Fix \(n\ge0,\ n\notin\{0,1,5\}\) throughout this section. In Section~\ref{sec:axes}, \(u,v\) were two independent indeterminates. The phase variables \(U(\xi),V(\xi)\) of the regular central solution \(\theta\) are functions of the same variable \(\xi\). We first describe what we can obtain from these two functions by arithmetic operations.

\Needspace{6\baselineskip}
\begin{defn}[Field generated by two elements]\label{def:generated}
Let \(L\) be a field, \(M\) a subfield of \(L\), and \(s,t\in L\). A subfield \(E\) of \(L\) is the \textbf{field generated by \(s,t\) over \(M\)}, written \(M(s,t)\), if it satisfies both conditions below.
\begin{enumerate}
\setlength{\itemsep}{.1em}
\item[(i)] \(M\subseteq E\) and \(s,t\in E\).
\item[(ii)] For every subfield \(H\) of \(L\), if \(M\subseteq H\) and \(s,t\in H\), then \(E\subseteq H\).
\end{enumerate}
Condition (ii) says that \(E\) is the smallest subfield, with respect to inclusion, satisfying condition (i).
\end{defn}

\stephead{Existence.}
By Definition~\ref{def:adj} and Lemma~\ref{lem:adj}, we may first adjoin \(s\) to \(M\) to obtain the subfield \(M(s)\). We then adjoin \(t\) to \(M(s)\) and write \(E=M(s)(t)\) for the resulting subfield. We have
\[
 M\subseteq M(s)\subseteq E,\qquad s\in M(s),\qquad t\in E.
\]
Thus \(E\) satisfies condition (i) of Definition~\ref{def:generated}.

To verify condition (ii), take any subfield \(H\) of \(L\) with \(M\subseteq H\) and \(s,t\in H\). Since \(H\) contains \(M\) and \(s\), the minimality of \(M(s)\) gives \(M(s)\subseteq H\). We now know that \(H\) contains \(M(s)\) and \(t\). The minimality of \(M(s)(t)\) therefore gives \(M(s)(t)\subseteq H\). This is \(E\subseteq H\), as required by condition (ii).

\stephead{Uniqueness.}
Suppose that \(E_1\) and \(E_2\) are subfields of \(L\) and that each satisfies both conditions of Definition~\ref{def:generated}. In condition (ii) we may take \(H\) to be any subfield satisfying condition (i). We use this observation twice.

\smallskip
\noindent\textbf{Proof of \(E_1\subseteq E_2\).}\quad
Condition (i) for \(E_2\) gives \(M\subseteq E_2\) and \(s,t\in E_2\). Thus we may choose \(H=E_2\) in condition (ii) for \(E_1\). With this choice, its conclusion \(E_1\subseteq H\) reads \(E_1\subseteq E_2\).

\smallskip
\noindent\textbf{Proof of \(E_2\subseteq E_1\).}\quad
Condition (i) for \(E_1\) gives \(M\subseteq E_1\) and \(s,t\in E_1\). Thus we may choose \(H=E_1\) in condition (ii) for \(E_2\). With this choice, its conclusion \(E_2\subseteq H\) reads \(E_2\subseteq E_1\).

Hence, for every \(x\in L\), we have \(x\in E_1\) if and only if \(x\in E_2\). This proves \(E_1=E_2\). Addition and multiplication also agree, since both fields use the operations of \(L\) restricted to this same set. We have proved existence and uniqueness and obtained \(M(s,t)=M(s)(t)\).

\stephead{Writing elements as fractions.}
In Lemma~\ref{lem:adj}, after adjoining one element, we expressed each element of the resulting field as a quotient of values of polynomials in one variable. For two elements \(s,t\) we shall prove that
\[
 M(s,t)=
 \left\{\frac{P(s,t)}{Q(s,t)}\ \middle|\;
 P,Q\in M[u,v],\quad Q(s,t)\ne0\right\}.
\]
Write \(S\) for the set on the right. The letters \(u,v\) are polynomial variables, while \(s,t\) are elements of \(L\). The notation \(P(s,t)\) denotes the value obtained by substituting \(s\) for \(u\) and \(t\) for \(v\) in \(P(u,v)\).

\stephead{Step 1. Proving \(S\subseteq M(s,t)\).}
Take any element \(P(s,t)/Q(s,t)\) of \(S\). Each term of \(P\) has the form \(a_{ij}u^iv^j\), where \(a_{ij}\in M\) and \(i,j\) are nonnegative integers. By condition (i), the field \(M(s,t)\) contains \(a_{ij},s,t\). It therefore contains the product \(a_{ij}s^it^j\). Adding these finitely many terms gives
\[
 P(s,t)=\sum_{i,j}a_{ij}s^it^j\in M(s,t).
\]
Likewise \(Q(s,t)\in M(s,t)\). As \(Q(s,t)\ne0\), we may divide in the field \(M(s,t)\) to obtain \(P(s,t)/Q(s,t)\in M(s,t)\).

\stephead{Step 2. Proving \(M(s,t)\subseteq S\).}
We would like to apply condition (ii) of Definition~\ref{def:generated} with \(E=M(s,t)\) and \(H=S\). To make this choice, we must verify that \(S\) is a subfield of \(L\) with \(M\subseteq S\) and \(s,t\in S\).

First take the constant polynomial \(1\) as denominator. For the numerator take in turn a constant \(a\in M\), the variable \(u\), and the variable \(v\). Substitution gives
\[
 \frac{a}{1}=a,\qquad \frac{s}{1}=s,\qquad \frac{t}{1}=t.
\]
Thus \(M\subseteq S\) and \(s,t\in S\). In particular \(0,1\in S\).

Next take any two elements of \(S\) and write them as
\[
 x=\frac{P_1(s,t)}{Q_1(s,t)},\qquad y=\frac{P_2(s,t)}{Q_2(s,t)}.
\]
Here \(P_1,P_2,Q_1,Q_2\in M[u,v]\), with \(Q_1(s,t)\ne0\) and \(Q_2(s,t)\ne0\). Taking a common denominator for the sum and difference, and multiplying the fractions for the product, we find
\[
 \begin{aligned}
 x\pm y
 &=\frac{P_1(s,t)Q_2(s,t)\pm P_2(s,t)Q_1(s,t)}
         {Q_1(s,t)Q_2(s,t)}
   =\frac{(P_1Q_2\pm P_2Q_1)(s,t)}{(Q_1Q_2)(s,t)},\\
 xy&=\frac{P_1(s,t)P_2(s,t)}{Q_1(s,t)Q_2(s,t)}
   =\frac{(P_1P_2)(s,t)}{(Q_1Q_2)(s,t)}.
 \end{aligned}
\]
For example, \((P_1Q_2)(s,t)\) means that we first multiply the two polynomials and then substitute \(u=s,\ v=t\). All the coefficients of the new numerators and denominators belong to \(M\), since they are obtained by adding, subtracting and multiplying the original coefficients. The product of two nonzero elements of \(L\) is nonzero, so
\[
 (Q_1Q_2)(s,t)=Q_1(s,t)Q_2(s,t)\ne0.
\]
It follows that \(x+y,x-y,xy\in S\). In particular \(0-x=-x\in S\).

If \(x\ne0\), then \(P_1(s,t)=xQ_1(s,t)\ne0\). Thus we may use \(P_1(s,t)\) as a denominator and obtain
\[
 x^{-1}=\frac{Q_1(s,t)}{P_1(s,t)}\in S.
\]
The associative, commutative and distributive laws hold for all elements of \(L\), so they hold for elements of \(S\). This proves that \(S\) is a subfield of \(L\).

We may now take \(H=S\) in condition (ii). Its conclusion is \(M(s,t)\subseteq S\). Together with \(S\subseteq M(s,t)\) from Step 1, this gives \(M(s,t)=S\).

\stephead{Example (combining several fractions into one).}
Suppose that \(s\ne0,\ t\ne0\) and \(s+t\ne0\). Then
\[
 \frac{1}{s}+\frac{1}{t}=\frac{s+t}{st}\ne0,\qquad
 \frac{1}{\,1/s+1/t\,}=\frac{st}{s+t}.
\]
Although the original expression involves several divisions, its value is a single fraction \(P(s,t)/Q(s,t)\) with \(P(u,v)=uv\) and \(Q(u,v)=u+v\).

\stephead{The field \(K\) used in this section.}
By Proposition~\ref{pr:phase}, \(U,V\) extend holomorphically to the centre. Write \(U,V\) for their germs \([U]_0,[V]_0\) and identify each complex number with the germ of the corresponding constant function. Take \(L=\mathcal M_0\) from Proposition~\ref{pr:mer} and set \(M=\C,\ s=U,\ t=V\). By the fraction formula just proved, the field generated by \(U,V\) over \(\C\) is
\[
 K=\C(U,V)=
 \left\{\frac{P(U,V)}{Q(U,V)}\ \middle|\;
 P,Q\in\C[u,v],\quad Q(U,V)\ne0\right\}.
\]
By \eqref{eq:lv}, \(DU,DV\) are polynomials in \(U,V\). Constants have derivative zero, so the sum, product and quotient rules give \(D(K)\subseteq K\). Thus \(K\) is a differential field for \(D=\xi\,d/d\xi\).

\stephead{Example (the value and the germ of a denominator).}
Although \(V(0)=0\), the coefficient of \(\xi^2\) in \(V(\xi)=\xi^2/3+O(\xi^4)\) is nonzero. Thus \(V\) is a nonzero germ and \(1/V\) belongs to \(K\). To decide whether we can form this fraction, we test whether the denominator vanishes identically near the origin.

\stephead{What can go wrong under substitution?}
In the fraction formula for \(K\) we required \(Q(U,V)\ne0\). Is it enough to know that \(Q(u,v)\) is a nonzero polynomial before substitution? The first row of the table in Example~\ref{ex:onecurve} shows that this can fail in general. Lemma~\ref{lem:ind} shows that it suffices for our phase variables.

\subsection*{When does one trajectory determine a polynomial identity?}\addcontentsline{toc}{subsection}{When does one trajectory determine a polynomial identity?}

\begin{defn}[Algebraic independence]\label{def:ind}
Let \(M\) be a subfield of \(\Omega\). We say that \(U,V\in\Omega\) are \textbf{algebraically independent} over \(M\) if for every \(F\in M[u,v]\) the equality \(F(U,V)=0\) implies that \(F\) is the zero polynomial.
\end{defn}

\begin{exam}[Algebraically independent and dependent pairs]\label{ex:onecurve}
We take \(\C\) as the coefficient field. Two functions \(f,g\) are \textbf{algebraically dependent} if some nonzero polynomial \(P\in\C[u,v]\) satisfies \(P(f,g)=0\) identically.

\par\smallskip
\begingroup
\renewcommand{\arraystretch}{1.34}
\setlength{\tabcolsep}{4pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}
\toprule
\textbf{Pair \((f,g)\)} & \textbf{Status over \(\C\)} & \textbf{Relation or reason}\\
\midrule
\(x^2,\ x^3\) & Dependent & \(g^2-f^3=0\)\\
\(x+y,\ x-y\) & Independent & \(x=(f+g)/2,\ y=(f-g)/2\)\\
\(x,\ e^x\) & Independent & \(e^x\) grows faster than any polynomial\\
\(\sin x,\ \cos x\) & Dependent & \(f^2+g^2-1=0\)\\
\(U(\xi),\ V(\xi)\) & Independent & \(n\ge0,\ n\notin\{0,1,5\}\) (Lemma~\ref{lem:ind})\\
\bottomrule
\end{tabular*}%
\endgroup
\par\smallskip
In the first row, the nonzero polynomial \(P(u,v)=v^2-u^3\) vanishes identically along the curve \((u,v)=(x^2,x^3)\). In the second row, \(x\) and \(y\) vary independently. Substituting \(x=(u+v)/2,\ y=(u-v)/2\) into the identity \(P(x+y,x-y)=0\) gives \(P(u,v)=0\) for all \(u,v\).

For the third row, write a nonzero polynomial \(P(u,v)\) in powers of \(v\) as \(P(u,v)=\sum_{k=0}^m p_k(u)v^k\) with \(p_m\ne0\). If \(P(x,e^x)=0\) for every real \(x\), division by \(e^{mx}\) gives
\[
 p_m(x)=-\sum_{k=0}^{m-1}p_k(x)e^{-(m-k)x}.
\]
As \(x\to+\infty\), each term on the right tends to zero. The nonzero polynomial \(p_m(x)\) on the left cannot tend to zero, so no such \(P\) exists.
\end{exam}

\begin{lem}[Identities on a disk and germs]\label{lem:transfer}
Let \(r>0\) and put \(B=B_r(0)\).
\begin{enumerate}
\setlength{\itemsep}{.25em}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
\item Let \(f\) be holomorphic on \(B\). If \([f]_a=0\) for some \(a\in B\), then \(f(\xi)=0\) for every \(\xi\in B\).
\item Let \(P,Q,S,T\) be holomorphic on \(B\), and suppose that neither \(Q\) nor \(T\) vanishes identically on \(B\). Then for every \(c\in B\),
\[
 \frac{[P]_c}{[Q]_c}=\frac{[S]_c}{[T]_c}\quad\text{in }\mathcal M_c
 \quad\Longleftrightarrow\quad
 P(\xi)T(\xi)=S(\xi)Q(\xi)\quad(\xi\in B).
\]
In particular, if the equality on the left holds at one point, it holds at every point.
\end{enumerate}
\end{lem}
\begin{proof}
\stephead{Step 1. What does it mean to have zero germ?}
By Definition~\ref{sec:germ}, \([f]_a=0\) means that for some \(\varepsilon>0\) we have \(B_\varepsilon(a)\subseteq B\) and \(f\) vanishes at every point of this smaller disk. For example, \(f(\xi)=\xi-a\) satisfies \(f(a)=0\), but it is nonzero at every other point, so \([f]_a\ne0\).

\stephead{Step 2. Two possibilities near each point.}
Fix \(c\in B\). By Definition~\ref{sec:extend}, near \(c\) we can write
\[
 f(\xi)=\sum_{j=0}^{\infty}b_j(\xi-c)^j.
\]
If all coefficients vanish, then \(f\) vanishes throughout some disk \(B_\rho(c)\). Around each point \(z\) of this disk we can fit a still smaller disk inside it. Hence \([f]_z=0\) at every such point.

Now suppose that at least one coefficient is nonzero. Let \(k\) be the first index with this property. Then
\[
 f(\xi)=(\xi-c)^k g(\xi),\qquad
 g(\xi)=\sum_{j=0}^{\infty}b_{k+j}(\xi-c)^j,\qquad
 g(c)=b_k\ne0.
\]
By continuity of \(g\), we can choose \(\rho>0\) so small that whenever \(|\xi-c|<\rho\),
\[
 |g(\xi)-g(c)|<\tfrac12|g(c)|,\qquad
 |g(\xi)|>\tfrac12|g(c)|>0.
\]
Thus \(0<|z-c|<\rho\) implies \(f(z)\ne0\), so \([f]_z\ne0\). At the centre \(c\) we also have \([f]_c\ne0\), since every disk about \(c\), however small, contains points where \(f\) is nonzero. This holds even when \(k>0\) and \(f(c)=0\).

We have proved that each point \(c\) has a small disk around it on which the question whether the germ of \(f\) is zero has the same answer everywhere.

\stephead{Step 3. The intermediate value theorem on a segment.}
Choose any \(b\in B\). The segment joining \(a\) to \(b\) is parametrised by
\[
 \gamma(t)=(1-t)a+tb\qquad(0\le t\le1).
\]
The whole segment lies in \(B\), since the triangle inequality gives \(|\gamma(t)|\le(1-t)|a|+t|b|<r\). Define a real-valued function \(h\colon[0,1]\to\mathbb R\) by
\[
 h(t)=\begin{cases}
 0 & \bigl([f]_{\gamma(t)}=0\bigr),\\
 1 & \bigl([f]_{\gamma(t)}\ne0\bigr).
 \end{cases}
\]
Fix any \(t_0\in[0,1]\). For \(t\) sufficiently close to \(t_0\), the point \(\gamma(t)\) lies in the small disk found in Step 2 about \(\gamma(t_0)\). Hence \(h(t)=h(t_0)\), which proves continuity at \(t_0\).

By hypothesis \(h(0)=0\). If \(h(1)=1\), the intermediate value theorem would give some \(t\) with \(h(t)=1/2\). This contradicts the definition of \(h\). Thus \(h(1)=0\), or equivalently \([f]_b=0\). In particular \(f(b)=0\). Since \(b\) was arbitrary, this proves (1).

\stephead{Step 4. Reducing quotients to holomorphic functions.}
If \([Q]_c=0\) at any \(c\in B\), then (1) would force \(Q\) to vanish everywhere on \(B\), contrary to the hypothesis. The same argument applies to \(T\). Thus both quotients exist at every point as meromorphic germs. Clearing denominators as in Definition~\ref{def:mer} gives
\[
 \frac{[P]_c}{[Q]_c}=\frac{[S]_c}{[T]_c}
 \quad\Longleftrightarrow\quad [PT-SQ]_c=0.
\]
Since \(PT-SQ\) is holomorphic on \(B\), part (1) shows that the right-hand side implies that \(PT-SQ\) vanishes on the whole disk. Conversely, a function that vanishes on the whole disk has zero germ at every point. This proves (2).
\end{proof}

\stephead{Example (comparison at a zero of the denominator).}
Direct substitution of \(\xi=0\) in \(\xi^2/\xi\) is undefined. Yet \([\xi]_0\ne0\), and after clearing denominators the identity \(\xi^2\cdot1=\xi\cdot\xi\) holds on the entire disk. Thus \([\xi^2]_0/[\xi]_0=[\xi]_0\).

\Needspace{5\baselineskip}
\begin{lem}[Algebraic independence of the phase variables]\label{lem:ind}
The elements \(U,V\) are algebraically independent over \(\C\). In other words, a polynomial \(F\in\C[u,v]\) satisfying \(F(U,V)=0\) must be the zero polynomial.
\end{lem}
\begin{proof}
\textbf{Step 1. Choosing an irreducible factor.}\enspace
Suppose that a nonzero polynomial \(P\in\C[u,v]\) satisfies \(P(U,V)=0\). A nonzero constant cannot vanish upon substitution, so \(P\) is nonconstant. By Corollary~\ref{cor:prime}, write \(P=cF_1\cdots F_k\), where \(c\in\C\setminus\{0\}\) and each \(F_i\) is irreducible.

Let \(G_i\) be the function of one variable obtained by substituting \(u=U(\xi)\) and \(v=V(\xi)\) into \(F_i(u,v)\). By Proposition~\ref{pr:phase}, \(U,V\) are holomorphic at the origin, so each \(G_i\) has a convergent power series there,
\[
 G_i(\xi)=F_i\bigl(U(\xi),V(\xi)\bigr)
   =\sum_{m=0}^{\infty}a_{i,m}\xi^m
 \qquad (1\le i\le k).
\]
By hypothesis, the product \(G_1(\xi)\cdots G_k(\xi)=P\bigl(U(\xi),V(\xi)\bigr)/c\) is the zero series in \(\xi\). Repeated application of Lemma~\ref{lem:series} to this product shows that at least one factor \(G_j\) is the zero series. For this fixed \(j\), the coefficient \(a_{j,m}\) of \(\xi^m\) in the power series of \(G_j(\xi)\) is zero for every \(m\ge0\). Write \(F\) for the corresponding irreducible factor \(F_j\).

\stephead{Step 2. Differentiating \(F(U,V)=0\).}
Set \(f(\xi)=F\bigl(U(\xi),V(\xi)\bigr)=G_j(\xi)\). Step 1 gives an identity on a disk of some radius \(\varepsilon>0\),
\[
 f(\xi)=0\qquad (|\xi|<\varepsilon).
\]
The value \(f(0)=0\) alone would tell us nothing about \(f'(\xi)\). Here \(f\) is the constant function zero throughout the disk. Hence \(f'(\xi)=0\) and \((Df)(\xi)=\xi f'(\xi)=0\) throughout that disk.

Write \(F_u=\partial F/\partial u\) and \(F_v=\partial F/\partial v\). Both \(U(\xi)\) and \(V(\xi)\) depend on \(\xi\), so the chain rule gives
\[
 \begin{aligned}
 0=(Df)(\xi)
 &=\xi\frac{d}{d\xi}F\bigl(U(\xi),V(\xi)\bigr)\\
 &=F_u\bigl(U(\xi),V(\xi)\bigr)\,\xi U'(\xi)
   +F_v\bigl(U(\xi),V(\xi)\bigr)\,\xi V'(\xi).
\end{aligned}
\]
By \eqref{eq:lv} in Proposition~\ref{pr:phase},
\[
 \begin{aligned}
 \xi U'(\xi)&=U(\xi)\bigl(3-U(\xi)-nV(\xi)\bigr),\\
 \xi V'(\xi)&=V(\xi)\bigl(U(\xi)+V(\xi)-1\bigr).
 \end{aligned}
\]
Substitution yields
\[
 \begin{aligned}
 0={}&U(\xi)\bigl(3-U(\xi)-nV(\xi)\bigr)F_u\bigl(U(\xi),V(\xi)\bigr)\\
    &+V(\xi)\bigl(U(\xi)+V(\xi)-1\bigr)F_v\bigl(U(\xi),V(\xi)\bigr).
\end{aligned}
\]
Now apply the operator \(X\) of Proposition~\ref{pr:phase} to the polynomial \(F\). By definition,
\[
 (XF)(u,v)=u(3-u-nv)F_u(u,v)+v(u+v-1)F_v(u,v).
\]
Substituting \(U(\xi)\) for \(u\) and \(V(\xi)\) for \(v\) gives exactly the right-hand side of the preceding calculation. We have therefore proved
\[
 \boxed{(XF)\bigl(U(\xi),V(\xi)\bigr)=(Df)(\xi)=0.}
\]

So far we know that \(F\) and \(XF\) both vanish identically along the same orbit. As the first row of the table in Example~\ref{ex:onecurve} illustrates, vanishing along a single curve does not by itself imply that \(XF\) is the zero polynomial.

\stephead{Step 3. Proving \(F\mid XF\).}
By Proposition~\ref{pr:phase}, \(V(\xi)=\xi^2/3+O(\xi^4)\), so \(V\) is nonconstant. Consequently, for every nonzero polynomial \(d\in\C[v]\), the function \(d(V(\xi))\) cannot vanish identically. This is clear if \(d\) is a nonzero constant. Otherwise, factor \(d\) into linear factors and apply the argument of Step 1. If \(d(V(\xi))\) vanished identically, then \(V(\xi)-c\) would vanish identically for some \(c\in\C\), contradicting the fact that \(V\) is nonconstant. In particular, \(F\) cannot be a polynomial in \(v\) alone. Thus \(\deg_u F>0\).

Suppose now that \(F\nmid XF\). Since \(F\) is irreducible and \(\deg_u F>0\), we can apply \eqref{eq:elim} of Proposition~\ref{prep:elim} with \(G=XF\). There exist \(A,B\in\C[u,v]\) and a nonzero polynomial \(d\in\C[v]\) such that
\[
 A(u,v)F(u,v)+B(u,v)(XF)(u,v)=d(v).
\]
Substituting \(u=U(\xi)\) and \(v=V(\xi)\) and using the identities from Steps 1 and 2 gives
\[
 d\bigl(V(\xi)\bigr)
 =A\bigl(U(\xi),V(\xi)\bigr)\cdot0+B\bigl(U(\xi),V(\xi)\bigr)\cdot0=0.
\]
We have just ruled out this possibility. Hence \(F\mid XF\).

\stephead{Step 4. Applying the classification of invariant algebraic curves.}
Since \(F\mid XF\), some polynomial \(H\in\C[u,v]\) satisfies \(XF=HF\). By Definition~\ref{def:curve}, \(F(u,v)=0\) is an irreducible invariant algebraic curve. Theorem~\ref{th:axes} shows that it must be either \(u=0\) or \(v=0\). Thus one of \(U,V\) must vanish identically along the orbit. But \(U(0)=3\), and the coefficient of \(\xi^2\) in \(V\) is \(1/3\). Neither function vanishes identically, a contradiction.
\end{proof}

\subsection*{Relating the two fields by substitution}\addcontentsline{toc}{subsection}{Relating the two fields by substitution}

\begin{defn}[Field isomorphism]\label{def:isomorphism}
Let \(E,L\) be fields. A map \(\varphi\colon E\to L\) is a \textbf{field isomorphism} from \(E\) to \(L\) if it is bijective and satisfies, for all \(x,y\in E\),
\[
\begin{aligned}
 \varphi(0_E)&=0_L,&\varphi(1_E)&=1_L,\\
 \varphi(x+y)&=\varphi(x)+\varphi(y),&
 \varphi(xy)&=\varphi(x)\varphi(y).
\end{aligned}
\]
Here bijectivity means that both of the following conditions hold.
\begin{itemize}
\setlength{\itemsep}{.1em}
\item \textbf{Injectivity.}\quad For \(x,y\in E\), if \(\varphi(x)=\varphi(y)\), then \(x=y\).
\item \textbf{Surjectivity.}\quad For every \(z\in L\) there is an \(x\in E\) with \(\varphi(x)=z\).
\end{itemize}
\end{defn}

\stephead{Why differences and quotients are preserved.}
Applying \(\varphi\) to \(x+(-x)=0_E\) gives \(\varphi(x)+\varphi(-x)=0_L\). Likewise, if \(y\ne0_E\), then \(yy^{-1}=1_E\) gives \(\varphi(y)\varphi(y^{-1})=1_L\). Thus \(\varphi(-x)=-\varphi(x)\) and \(\varphi(y^{-1})=\varphi(y)^{-1}\), so the map also preserves subtraction and division.

\begin{notation}[Rational functions in two variables]
For independent indeterminates \(u,v\), write \(\C(u,v)\) for the field of fractions \(P/Q\) with \(P,Q\in\C[u,v]\) and \(Q\ne0\). As in Definition~\ref{def:frac}, define equality by
\[
 \frac{P}{Q}=\frac{S}{T}\quad\Longleftrightarrow\quad PT=SQ
 \quad\text{in }\C[u,v].
\]
Regard two nonzero polynomials as polynomials in \(u\). The leading coefficient of their product is the product of their leading coefficients. These are nonzero polynomials in \(v\), so their product is nonzero. Thus we may cancel nonzero factors, and the proof of Proposition~\ref{pr:field} shows that \(\C(u,v)\) is a field.
\end{notation}

\begin{corol}[Identification with a rational function field]\label{cor:identify}
The substitution map
\[
 \Phi\colon\C(u,v)\longrightarrow K,\qquad
 \Phi\!\left(\frac{P}{Q}\right)=\frac{P(U,V)}{Q(U,V)}
\]
is a field isomorphism. Moreover, for every \(R\in\C(u,v)\),
\[
 D\bigl(\Phi(R)\bigr)=\Phi(XR).
\]
Here we extend the operator \(X\) of Proposition~\ref{pr:phase} to rational functions by the quotient rule. Both conclusions also hold when we take germs at any point \(a\) of the disk in Definition~\ref{def:center}.
\end{corol}
\begin{proof}
\stephead{Denominators and representatives.}
Since \(Q\) is a nonzero polynomial, Lemma~\ref{lem:ind} gives \(Q(U,V)\ne0\). Thus the quotient on the right is defined. For two fractions we have
\[
\begin{aligned}
 \frac{P(U,V)}{Q(U,V)}=\frac{S(U,V)}{T(U,V)}
 &\ \Longleftrightarrow\ (PT-SQ)(U,V)=0\\
 &\ \Longleftrightarrow\ PT-SQ=0\quad\text{in }\C[u,v]\\
 &\ \Longleftrightarrow\ \frac{P}{Q}=\frac{S}{T}.
\end{aligned}
\]
The downward implication in the middle step uses Lemma~\ref{lem:ind}. Reading from bottom to top shows that any two fractions representing the same rational function give the same result under substitution. Reading from top to bottom proves that \(\Phi\) is injective.

\stephead{Surjectivity and preservation of operations.}
By the description of \(K\) at the beginning of the section, every element has the form \(P(U,V)/Q(U,V)\). Since \(Q(U,V)\ne0\), the polynomial \(Q\) is nonzero, so this element is the image of \(P/Q\). Thus \(\Phi\) is surjective. Substitution preserves \(0,1\). Substituting in the numerators \(PT+SQ\) and \(PS\) of the sum and product gives the numerators of the sum and product of the images. In both cases the denominator becomes \((QT)(U,V)\). This proves that \(\Phi\) preserves sums and products. By Definition~\ref{def:isomorphism}, \(\Phi\) is a field isomorphism.

\stephead{Compatibility with differentiation.}
Proposition~\ref{pr:phase} gives \(D(P(U,V))=(XP)(U,V)\) and the corresponding formula for \(Q\). For \(R=P/Q\) the quotient rule now gives
\[
 D\bigl(\Phi(R)\bigr)
 =\frac{(XP)(U,V)Q(U,V)-P(U,V)(XQ)(U,V)}{Q(U,V)^2}
 =\Phi(XR).
\]

\stephead{Changing the base point from the origin to \(a\).}
To apply Lemma~\ref{lem:transfer}, we first show that \(\theta\) is holomorphic at every point of the disk \(B_r(0)\). Fix \(a\in B_r(0)\). The expansion on the left is given by Definition~\ref{def:center}. By Definition~\ref{sec:extend}, we seek the expansion on the right to prove holomorphy at \(a\).
\[
 \underbrace{\theta(\xi)=\sum_{k=0}^{\infty}a_k\xi^k}_{\text{expansion about the origin}}
 \qquad
 \underbrace{\theta(\xi)=\sum_{j=0}^{\infty}b_j(\xi-a)^j}_{\text{expansion about \(a\)}}
\]
Here \(a\) is the chosen center, and \(a_k\) is the coefficient of \(\xi^k\) in the original series.

\stephead{Choosing \(h\) before defining \(\xi\).}
Since \(a\in B_r(0)\), we have \(|a|<r\) and hence \(r-|a|>0\). Choose any complex number \(h\) satisfying
\[
 |h|<r-|a|.
\]
Now define \(\xi=a+h\). The inequality above is an \textbf{assumption} on our choice of \(h\). The identity \(h=\xi-a\) alone places no bound on \(|h|\).

By the triangle inequality and our assumption,
\[
 |\xi|=|a+h|\le |a|+|h|<|a|+(r-|a|)=r .
\]
Thus we may substitute \(\xi=a+h\) into the original series.

\stephead{Expanding each term by the binomial theorem.}
We write one row for each original degree \(k\) and align equal powers of \(h\) in columns.
\[
\begin{array}{@{}r@{\;}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
 \theta(a+h)={}&\phantom{{}+{}}a_0\\
 &{}+a_1a &{}+a_1h\\
 &{}+a_2a^2 &{}+2a_2ah &{}+a_2h^2\\
 &{}+a_3a^3 &{}+3a_3a^2h &{}+3a_3ah^2 &{}+a_3h^3\\
 &{}+a_4a^4 &{}+4a_4a^3h &{}+6a_4a^2h^2 &{}+4a_4ah^3 &{}+a_4h^4\\
 &{}+\cdots
\end{array}
\]
In general, the binomial theorem gives
\[
 a_k(a+h)^k=\sum_{j=0}^{k}a_k\binom{k}{j}a^{k-j}h^j,
 \qquad \binom{k}{j}=\frac{k!}{j!(k-j)!}
\]
and hence
\[
 \theta(a+h)=\sum_{k=0}^{\infty}\sum_{j=0}^{k}
 a_k\binom{k}{j}a^{k-j}h^j .
\]
The outer index \(k\) is the original power of \(\xi\). The inner index \(j\) is the power of \(h\) after expansion. For instance, to find the coefficient of \(h^2\), we take the term in \(h^2\) from each row \(k=2,3,4,\ldots\) and add the coefficients \(a_2,3a_3a,6a_4a^2,\ldots\).

\stephead{Why we may collect equal powers.}
We want to sum the terms column by column. To check that this change in the order of summation preserves the sum, we add the absolute values of the individual terms.
\[
\begin{aligned}
 \sum_{k=0}^{\infty}\sum_{j=0}^{k}
 \left|a_k\binom{k}{j}a^{k-j}h^j\right|
 &=\sum_{k=0}^{\infty}|a_k|
   \sum_{j=0}^{k}\binom{k}{j}|a|^{k-j}|h|^j\\
 &=\sum_{k=0}^{\infty}|a_k|(|a|+|h|)^k .
\end{aligned}
\]
In the first equality we take \(|a_k|\) outside the inner sum because it is independent of \(j\). In the second we apply the binomial theorem to \(|a|\) and \(|h|\).

\Needspace{6\baselineskip}
To see why the last sum is finite, put \(t=|a|+|h|<r\) and choose a real number \(s\) with \(t<s<r\). The original series converges at \(\xi=s\), so its \(k\)th term \(a_ks^k\) tends to zero as \(k\to\infty\). Thus there is a constant \(M>0\) such that \(|a_k|s^k\le M\) for every \(k\). Comparison with a geometric series gives
\[
 \sum_{k=0}^{\infty}|a_k|t^k
 \le M\sum_{k=0}^{\infty}(t/s)^k
 =\frac{M}{1-t/s}<\infty .
\]
This proves absolute convergence. In any order of summation, once we have included all the finitely many terms in rows \(k\le N\), the sum of the absolute values of the remaining terms is at most \(\sum_{k>N}|a_k|t^k\). This bound tends to zero as \(N\to\infty\). Collecting terms by powers of \(h\) therefore preserves the sum.

\stephead{Finding the coefficient of \(h^j\).}
Fix \(j\). For \(k<j\), the expansion of \((a+h)^k\) contains no term in \(h^j\). The sum of the coefficients of \(h^j\) therefore starts at \(k=j\). Reading the condition \(0\le j\le k\) with \(j\) fixed first gives \(k\ge j\), so
\[
\begin{aligned}
 \theta(a+h)
 &=\sum_{k=0}^{\infty}\sum_{j=0}^{k}
      a_k\binom{k}{j}a^{k-j}h^j\\
 &=\sum_{j=0}^{\infty}
   \underbrace{\left(\sum_{k=j}^{\infty}a_k\binom{k}{j}a^{k-j}\right)}_{b_j}h^j .
\end{aligned}
\]
To check absolute convergence of the series in parentheses, choose an auxiliary value \(h_*\) with \(0<|h_*|<r-|a|\). Set \(h=h_*\) in the double series and retain only the terms in \(h_*^j\). The resulting series still converges absolutely. Dividing each term by \(h_*^j\ne0\) gives the series in parentheses. The first three coefficients are
\[
\begin{aligned}
 b_0&=a_0+a_1a+a_2a^2+a_3a^3+\cdots=\theta(a),\\
 b_1&=a_1+2a_2a+3a_3a^2+4a_4a^3+\cdots,\\
 b_2&=a_2+3a_3a+6a_4a^2+\cdots .
\end{aligned}
\]
Each \(b_j\) is independent of \(h\). Since our initial choice of \(h\) was arbitrary subject to \(|h|<r-|a|\), the expansion holds for every such \(h\). Thus for any \(\xi\) satisfying \(|\xi-a|<r-|a|\), setting \(h=\xi-a\) gives
\[
 \boxed{\displaystyle\theta(\xi)=\sum_{j=0}^{\infty}b_j(\xi-a)^j}
 \qquad (|\xi-a|<r-|a|).
\]
The radius of convergence is at least \(r-|a|>0\). Hence \(\theta\) is holomorphic at \(a\) by Definition~\ref{sec:extend}.

\stephead{Germs of the phase variables at \(a\).}
The function \(m(\xi)=-\xi^2\theta'(\xi)\) of Definition~\ref{def:phase} is also holomorphic on the disk. Since \(m(\xi)=\xi^3/3+O(\xi^5)\) and \(\theta(0)=1\), neither function vanishes identically. By Lemma~\ref{lem:transfer} we can therefore define, at every \(a\in B_r(0)\),
\[
 U_a=\frac{[\xi m']_a}{[m]_a},\qquad
 V_a=-\frac{[\xi\theta']_a}{[\theta]_a},\qquad
 K^{(a)}=\C(U_a,V_a)\subseteq\mathcal M_a.
\]
In particular \(U_0=U,\ V_0=V,\ K^{(0)}=K\).

For any polynomial \(P\), taking a common denominator expresses \(P(U_a,V_a)\) as the germ of a quotient of holomorphic functions on the disk. Applying Lemma~\ref{lem:transfer} to this quotient and \(0/1\) gives
\[
 P(U_a,V_a)=0\quad\Longleftrightarrow\quad P(U,V)=0.
\]
Thus \(U_a,V_a\) are algebraically independent as well, and the same argument shows that substitution gives a field isomorphism from \(\C(u,v)\) to \(K^{(a)}\). Both sides of \eqref{eq:lv} are also quotients of holomorphic functions, so the same lemma gives compatibility with differentiation at every point.
\end{proof}

\subsection*{Differentiating rational functions and reading their coefficients}\addcontentsline{toc}{subsection}{Differentiating rational functions and reading their coefficients}

\begin{defn}[Laurent series]\label{def:laurent}
For an integer \(k_0\) we consider series \(\sum_{k\ge k_0}a_k\xi^k\) converging in some punctured disk about zero. In this text a \textbf{Laurent expansion} has only finitely many negative powers.
\end{defn}

\begin{lem}[Meromorphic germs and logarithmic radius]\label{lem:laurent}
Let \(w\in\mathcal M_0\) be a meromorphic germ at the origin. We write \(w(\xi)\) for the value of a function representing \(w\). The following three statements hold.
\begin{enumerate}
\setlength{\itemsep}{.25em}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
\item \textbf{Existence.}\quad There are an integer \(k_0\), a real number \(r>0\), and complex coefficients \((a_k)_{k\ge k_0}\) such that the following series converges to \(w(\xi)\) throughout the indicated region.
\[
 w(\xi)=\sum_{k=k_0}^{\infty}a_k\xi^k
 \qquad (0<|\xi|<r).
\]
\item \textbf{Uniqueness.}\quad For each integer \(k\), the germ \(w\) uniquely determines the coefficient of \(\xi^k\). We assign coefficient zero to any power absent from the expansion.
\item \textbf{Differentiation.}\quad Applying \(D=\xi\,d/d\xi\) changes the coefficient of \(\xi^k\) from \(a_k\) to \(k a_k\). Thus
\[
 (Dw)(\xi)=\sum_{k=k_0}^{\infty}k a_k\xi^k
 \qquad (0<|\xi|<r).
\]
\end{enumerate}
\end{lem}
\begin{proof}
\textbf{(1) Existence.}\enspace
We first show that \(w\) has a Laurent expansion in the sense of Definition~\ref{def:laurent}. A function holomorphic at the origin has an ordinary power series there. We therefore seek a nonnegative integer \(m\) such that \(\xi^m w\) is holomorphic at the origin. We will then use its power series to obtain an expansion of \(w\).

\stephead{Step 1. Factor \(\xi^m\) out of the denominator.}
By Definition~\ref{def:mer}, there are functions \(P,Q\) holomorphic near the origin such that
\[
 w=\frac{[P]_0}{[Q]_0},\qquad [Q]_0\ne0.
\]
Expand the denominator as \(Q(\xi)=\sum_{i=0}^{\infty}q_i\xi^i\). If all the \(q_i\) vanished, \(Q\) would vanish identically near the origin. Since \([Q]_0\ne0\), at least one coefficient is nonzero. Let \(m\) be the least index for which \(q_m\ne0\). All coefficients of lower powers vanish, so
\[
\begin{aligned}
 Q(\xi)&=q_m\xi^m+q_{m+1}\xi^{m+1}+q_{m+2}\xi^{m+2}+\cdots\\
       &=\xi^m\underbrace{(q_m+q_{m+1}\xi+q_{m+2}\xi^2+\cdots)}_{B(\xi)} .
\end{aligned}
\]
Here \(B\) is holomorphic at the origin and \(B(0)=q_m\ne0\).

\stephead{Step 2. Write \(\xi^m w\) as an ordinary power series.}
Since \(B(0)\ne0\), the proof of Proposition~\ref{sec:cancel} shows that \(1/B\) is holomorphic at the origin. Hence \(P/B\) is also holomorphic there. For nonzero \(\xi\) sufficiently close to the origin,
\[
 \xi^m w(\xi)=\xi^m\frac{P(\xi)}{Q(\xi)}
 =\xi^m\frac{P(\xi)}{\xi^m B(\xi)}
 =\frac{P(\xi)}{B(\xi)} .
\]
The right side is defined at \(\xi=0\) as well, so it gives a holomorphic extension of the left side to the origin. By Definition~\ref{sec:extend}, there are \(r>0\) and complex numbers \((c_j)_{j\ge0}\) such that
\[
 \frac{P(\xi)}{B(\xi)}=\sum_{j=0}^{\infty}c_j\xi^j
 \qquad (|\xi|<r).
\]
Since \(B\) is continuous and \(B(0)\ne0\), we may shrink \(r\) if necessary so that \(B(\xi)\ne0\) for \(|\xi|<r\).

\stephead{Step 3. Divide by \(\xi^m\) to obtain the expansion of \(w\).}
For \(0<|\xi|<r\), we have \(\xi^m\ne0\). We can therefore divide both sides of \(\xi^m w(\xi)=\sum_{j=0}^{\infty}c_j\xi^j\) by \(\xi^m\). This reduces each exponent by \(m\), giving
\[
\begin{aligned}
 w(\xi)
 &=\frac{c_0+c_1\xi+c_2\xi^2+\cdots}{\xi^m}\\
 &=c_0\xi^{-m}+c_1\xi^{1-m}+c_2\xi^{2-m}+\cdots\\
 &=\sum_{j=0}^{\infty}c_j\xi^{j-m}.
\end{aligned}
\]
For each fixed \(\xi\) in this region, we have multiplied a convergent series by the constant \(\xi^{-m}\), so the last series still converges. Set \(k=j-m\). Then \(j=0\) corresponds to \(k=-m\), and \(j=k+m\). Thus
\[
 w(\xi)=\sum_{k=-m}^{\infty}c_{k+m}\xi^k
 \qquad (0<|\xi|<r).
\]
Taking \(k_0=-m\) and \(a_k=c_{k+m}\) gives the expansion in (1). The only possible negative exponents satisfy \(-m\le k\le-1\), so at most \(m\) terms have negative powers. This proves existence of the Laurent expansion.

\stephead{(2) Uniqueness.}
Suppose two Laurent expansions represent the same germ \(w\). Choosing \(\rho>0\) small enough that both represent \(w\), we have
\[
 \sum_{k=p}^{\infty}a_k\xi^k
 =\sum_{k=q}^{\infty}b_k\xi^k
 \qquad (0<|\xi|<\rho).
\]
Put \(N=\max\{0,-p,-q\}\). Set \(a_k=0\) for \(k<p\) and \(b_k=0\) for \(k<q\). Multiplying both sides by \(\xi^N\) removes all negative powers. With \(j=k+N\), we obtain
\[
 \sum_{j=0}^{\infty}a_{j-N}\xi^j
 =\sum_{j=0}^{\infty}b_{j-N}\xi^j .
\]
\Needspace{7\baselineskip}
Both sides are continuous at the origin, so letting \(\xi\to0\) gives equality there as well. Fix any \(j\ge0\). Differentiate both series \(j\) times and evaluate at \(\xi=0\). Differentiation removes all terms of degree less than \(j\), and evaluation at zero removes all terms of higher degree. Hence
\[
 j!\,a_{j-N}=j!\,b_{j-N}.
\]
Thus the coefficients agree at every degree. We can change the starting index by inserting initial terms with zero coefficients. This is why (2) states uniqueness of the coefficients.

\stephead{(3) Differentiation.}
There are only finitely many terms with negative powers, so we can differentiate them individually for \(0<|\xi|<r\). The remaining terms form an ordinary power series, which we may differentiate term by term inside its disk of convergence. For each integer \(k\),
\[
 D(a_k\xi^k)=\xi\frac{d}{d\xi}(a_k\xi^k)
 =\xi\cdot k a_k\xi^{k-1}=k a_k\xi^k .
\]
Applying this identity to every term proves (3). In particular, the coefficient at \(k=0\) is \(0\cdot a_0=0\), so the constant term of \(Dw\) always vanishes.
\end{proof}

\begin{exam}[An expansion with two negative powers]
For \(0<|\xi|<1\) the geometric series gives
\[
 \frac{1}{\xi^2(1-\xi)}=\xi^{-2}+\xi^{-1}+1+\xi+\cdots,
 \qquad D(\xi^k)=k\xi^k .
\]
In particular, applying \(D\) removes the constant term.
\end{exam}

\Needspace{5\baselineskip}
\begin{lem}[Two linear equations in the rational function field]\label{lem:lin}
For \(R\in K\setminus\C\), neither \(DR=1\) nor \(DR=\lambda R\) with \(\lambda\in\C\) can hold.
\end{lem}
\begin{proof}
\textbf{(1) Ruling out \(DR=1\).}\enspace
Every element \(R\) of \(K=\C(U,V)\) is a meromorphic germ at the origin. By Lemma~\ref{lem:laurent}, if the coefficient of \(\xi^k\) in the Laurent expansion of \(R\) is \(a_k\), then the coefficient of the same power in \(DR\) is \(k a_k\). The constant term of \(DR\) is therefore \(0\cdot a_0=0\). The constant function \(1\) has constant term \(1\). Uniqueness of the Laurent coefficients rules out \(DR=1\).

\stephead{(2) Ruling out \(DR=\lambda R\).}
Suppose \(DR=\lambda R\) for some \(\lambda\in\C\). We will write the rational function corresponding to \(R\) as a fraction and show that each irreducible factor remaining after cancellation defines an invariant algebraic curve. Theorem~\ref{th:axes} will then tell us which factors can remain.

\stephead{Step 1. Identify the rational function corresponding to \(R\).}
By Corollary~\ref{cor:identify}, the substitution map \(\Phi\colon\C(u,v)\to K\) is a field isomorphism. Set
\[
 \widetilde R=\Phi^{-1}(R)\in\C(u,v).
\]
Here \(u,v\) are independent variables, and \(U,V\) are germs of functions of \(\xi\). Keeping this distinction explicit, we write
\[
 \widetilde R(u,v)=\frac{P(u,v)}{Q(u,v)},\qquad
 R=\Phi(\widetilde R)=\frac{P(U,V)}{Q(U,V)}.
\]
We have \(P,Q\in\C[u,v]\), with \(Q\) a nonzero polynomial. Since \(\Phi\) fixes the complex constants and \(R\) is nonconstant, \(\widetilde R\) is nonconstant as well. In particular, \(P\) is also a nonzero polynomial.

By compatibility with differentiation in Corollary~\ref{cor:identify} and the assumption \(DR=\lambda R\),
\[
 \Phi(X\widetilde R)=D\bigl(\Phi(\widetilde R)\bigr)
 =DR=\lambda R=\Phi(\lambda\widetilde R).
\]
Injectivity of \(\Phi\) gives \(X\widetilde R=\lambda\widetilde R\). Since \(\widetilde R\ne0\), we obtain the following identity in \(\C(u,v)\).
\[
 \frac{X\widetilde R}{\widetilde R}=\lambda .
\]
We now examine what this identity implies for the factors of the numerator and denominator.

\Needspace{12\baselineskip}
\stephead{Step 2. Collect the irreducible factors of the numerator and denominator.}
To see how to count the exponents, first consider the rational function
\[
 S(u,v)=\frac{6(u+v)^3(u-v)}{2(u+v)(v+1)^2}.
\]
The three irreducible factors are \(u+v,\ u-v,\ v+1\). A factor absent from the numerator or denominator has exponent \(0\) there.
\par\smallskip
\begingroup
\renewcommand{\arraystretch}{1.24}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
\textbf{Factor} & \textbf{Numerator exponent} & \textbf{Denominator exponent} & \textbf{Difference}\\
\midrule
\(u+v\) & \(3\) & \(1\) & \(3-1=2\)\\
\(u-v\) & \(1\) & \(0\) & \(1-0=1\)\\
\(v+1\) & \(0\) & \(2\) & \(0-2=-2\)\\
\bottomrule
\end{tabular*}%
\endgroup
\par\smallskip
Thus \(S(u,v)=3(u+v)^2(u-v)(v+1)^{-2}\). The negative exponent \(-2\) records the factor \((v+1)^2\) left in the denominator after cancellation.

Now apply the same procedure to \(\widetilde R(u,v)=P(u,v)/Q(u,v)\). The first part of Corollary~\ref{cor:prime} says that every nonconstant polynomial in two variables factors into irreducible polynomials. List all the factors occurring in either \(P\) or \(Q\). Whenever several differ only by nonzero constant multiples, choose one representative. Denote the resulting polynomials by \(F_1,\ldots,F_s\). Collecting the constants gives
\[
 P(u,v)=c_1\prod_{i=1}^s F_i(u,v)^{p_i},\qquad
 Q(u,v)=c_2\prod_{i=1}^s F_i(u,v)^{q_i}.
\]
Here \(c_1,c_2\) are nonzero complex numbers, and \(p_i,q_i\) are nonnegative integers. For instance, if \(P\) is constant, all \(p_i\) are zero. Thus
\[
 \widetilde R(u,v)=\frac{c_1}{c_2}
 \prod_{i=1}^s F_i(u,v)^{p_i-q_i}.
\]
A factor cancels completely when \(p_i=q_i\). Omit these factors and renumber the remaining factors and their exponents from \(1\) to \(t\). With \(c=c_1/c_2\) and \(m_i=p_i-q_i\), we obtain
\[
 \boxed{\displaystyle \widetilde R(u,v)=c\prod_{i=1}^t F_i(u,v)^{m_i}},
 \qquad m_i\in\mathbb Z\setminus\{0\}.
\]
Since \(\widetilde R\) is nonconstant, at least one factor remains, so \(t\ge1\).

\stephead{Step 3. Compute the logarithmic derivative of the product.}
For nonzero rational functions \(A,B\), the product rule gives
\[
 \frac{X(AB)}{AB}
 =\frac{(XA)B+A(XB)}{AB}
 =\frac{XA}{A}+\frac{XB}{B}.
\]
Repeated application gives \(X(A^d)/A^d=d(XA)/A\) for every positive integer \(d\). Applying the same identity to \(AA^{-1}=1\) gives
\[
 0=\frac{X(1)}{1}=\frac{XA}{A}+\frac{X(A^{-1})}{A^{-1}}.
\]
Since \(A^{-d}=(A^{-1})^d\), we also have \(X(A^{-d})/A^{-d}=-d(XA)/A\). This covers the negative exponents contributed by the denominator. Using \(Xc=0\), the identity in Step 1 and the factorization in Step 2 give
\[
 \lambda=\frac{X\widetilde R}{\widetilde R}
 =\sum_{i=1}^t \frac{X(F_i^{m_i})}{F_i^{m_i}}
 =\sum_{i=1}^t m_i\frac{XF_i}{F_i}.
\]
Here the logarithmic derivative of a function means its derivative divided by the function itself.

\stephead{Step 4. Prove that \(F_j\mid XF_j\) for every irreducible factor \(F_j\).}
Multiply both sides of the last identity by \(F_1\cdots F_t\) to clear the denominators. This gives a polynomial identity
\[
 \lambda\prod_{\ell=1}^t F_\ell
 =\sum_{i=1}^t m_i(XF_i)
   \prod_{\substack{1\le\ell\le t\\ \ell\ne i}}F_\ell .
\]
In the \(i\)th term on the right, the denominator cancels just \(F_i\) from the product \(F_1\cdots F_t\). Fix \(j\in\{1,\ldots,t\}\). The left side contains the factor \(F_j\). On the right, every term with \(i\ne j\) still contains \(F_j\). Subtract all those terms from the left side. The difference is divisible by \(F_j\) and equals the \(j\)th term on the right. Thus
\[
 F_j\mid m_j(XF_j)\prod_{\substack{1\le\ell\le t\\ \ell\ne j}}F_\ell .
\]
An empty product is understood to be \(1\). The nonconstant polynomial \(F_j\) cannot divide the nonzero constant \(m_j\). Nor can it divide \(F_\ell\) for \(\ell\ne j\). Indeed, if \(F_\ell=F_jG\), irreducibility of \(F_\ell\) forces \(G\) to be a nonzero constant, contrary to our choice of distinct representatives.

By the second part of Corollary~\ref{cor:prime}, an irreducible polynomial dividing a product must divide at least one factor. The only possibility left is \(XF_j\). Hence
\[
 \boxed{F_j\mid XF_j}\qquad (j=1,\ldots,t).
\]

\stephead{Step 5. Apply the classification of invariant algebraic curves.}
Step 4 means that for each \(j\) there is a polynomial \(H_j\in\C[u,v]\) such that
\[
 (XF_j)(u,v)=H_j(u,v)F_j(u,v).
\]
By Definition~\ref{def:curve}, \(F_j(u,v)=0\) is an irreducible invariant algebraic curve. Throughout this section \(n\ge0,\ n\notin\{0,1,5\}\), so Theorem~\ref{th:axes} implies that each \(F_j\) is a nonzero constant multiple of \(u\) or \(v\). Collecting the constants again gives
\[
 \widetilde R(u,v)=Cu^av^b
\]
for some nonzero complex number \(C\) and integers \(a,b\). An absent factor has exponent \(0\).

The operator \(X\) of Proposition~\ref{pr:phase} satisfies \(Xu=u(3-u-nv)\) and \(Xv=v(u+v-1)\). Repeating the calculation in Step 3 gives
\begin{equation}\label{eq:mono}
\begin{aligned}
 \lambda=\frac{X\widetilde R}{\widetilde R}
 &=a\frac{Xu}{u}+b\frac{Xv}{v}\\
 &=a(3-u-nv)+b(u+v-1)\\
 &=(3a-b)+(b-a)u+(b-na)v .
\end{aligned}
\end{equation}
The left side is constant, and the right side is a polynomial in the independent variables \(u,v\). The coefficients of \(u\) and \(v\) must therefore vanish. Thus \(b-a=0\) and \(b-na=0\), giving \((n-1)a=0\). Since \(n\ne1\), we obtain \(a=b=0\). It follows that \(R=\Phi(\widetilde R)=\Phi(C)=C\), contradicting \(R\notin\C\).
\end{proof}

\subsection*{How large is the span of successive derivatives?}\addcontentsline{toc}{subsection}{How large is the span of successive derivatives?}

\begin{exam}[Differentiation as a diagonal matrix]
The span of \(1,\xi^2,\xi^5\) is stable under \(D\). In that ordered basis the matrix of \(D\) is diagonal, with entries \(0,2,5\).
\end{exam}

\begin{propn}[Finite-dimensional spaces stable under differentiation]\label{pr:space}
If \(W\) is a finite-dimensional \(\C\)-vector subspace of \(K\), then

\begin{equation}\label{eq:propertyC}
        DW\subseteq W \quad\Longrightarrow\quad W\subseteq\C .
\end{equation}

\end{propn}
\begin{proof}

Assume \(DW\subseteq W\) and take \(w\in W\). Put \(d=\dim_{\C}W\). Then \(w,Dw,\ldots,D^d w\) are \(d+1\) vectors and hence linearly dependent. Thus some nonzero polynomial \(P\) satisfies \(P(D)w=0\). Here \(P(D)\) means substituting into \(P\) the linear operator \(D\). By Lemma~\ref{lem:laurent},

\[
 w=\sum_{k\ge k_0}a_k\xi^k
 \quad\Longrightarrow\quad
 0=P(D)w=\sum_{k\ge k_0}P(k)a_k\xi^k .
\]

Hence \(a_k\ne0\) implies \(P(k)=0\). A nonzero polynomial has only finitely many roots, so the set of exponents \(I=\{k:a_k\ne0\}\) is finite. Suppose some \(k\in I\) satisfies \(k\ne0\). We can isolate this term.

\[
 R=\left(\prod_{\substack{j\in I\\j\ne k}}\frac{D-j}{k-j}\right)w
  =a_k\xi^k .
\]

Each factor kills \(\xi^j\) and preserves \(\xi^k\). The empty product is the identity. This gives a nonconstant \(R\in W\subseteq K\) satisfying \(DR=kR\), contrary to Lemma~\ref{lem:lin}. Thus \(w\) is constant.
\end{proof}

\begin{exam}[Isolating a single degree]
For \(P(T)=T^2-2T\) we have \(P(D)w=D^2w-2Dw\). To keep just the quadratic term in \(w=2+3\xi^2+5\xi^5\), compute \(D(D-5)w/(2(2-5))=3\xi^2\). The product in the proof does this for any finite set of degrees.
\end{exam}

\Needspace{8\baselineskip}
\section{Independence under Liouvillian extensions}\label{sec:tower}

Lemma~\ref{lem:ind} leaves open the possibility of a polynomial relation once other functions become available as coefficients. To address it, we track the conclusion of Proposition~\ref{pr:space} at the same time as algebraic independence.

\subsection*{Which coefficients are allowed?}\addcontentsline{toc}{subsection}{Which coefficients are allowed?}

\begin{exam}[The coefficient field and linear independence]
The numbers \(1,\sqrt2\) are linearly independent over the rationals. Over the reals we have the relation \((-\sqrt2)\cdot1+1\cdot\sqrt2=0\). Enlarging the coefficient field can therefore create linear dependence. Similarly, even if \(U,V\) satisfy no polynomial relation with complex coefficients, we must ask what happens when coefficients can involve \(\xi\) or \(e^\xi\).
\end{exam}

\begin{notation}[Coefficient fields and dimension]
To use the same argument at each step, write \(u,v\) for the two elements under study and \(M\) for the current field of coefficients. In Section 6 we take \(u=U,\ v=V\). The subscript in \(\dim_M W\) specifies where the scalars in linear combinations come from. Row reduction requires just field arithmetic, so the usual calculations with bases and dimensions apply.
\end{notation}

\begin{defn}[Characteristic zero]\label{def:char}
A field \(M\) has \textbf{characteristic zero} if for each positive integer \(m\), adding \(1\) to itself to form a sum of \(m\) terms gives a nonzero element. Every field containing the complex numbers has characteristic zero.
\end{defn}

\Needspace{9\baselineskip}
\begin{defn}[Two conditions on the coefficient field]\label{def:AB}
Let \((\Omega,D)\) be a differential field of characteristic zero and \(M\) a differential subfield. Take \(u,v\in\Omega\) and put \(L=M(u,v)\). Assume that
\[
 D(L)\subseteq L
 \qquad\bigl(\text{that is, }\ \forall f\in L,\ D(f)\in L\bigr).
\]
Consider the following two conditions, where \(W\) in (B) ranges over all \(M\)-linear subspaces of \(L\).
\begin{align}
\tag{A}\label{eq:A}&\quad
 \forall F(X,Y)\in M[X,Y],\quad F(u,v)=0\ \Longrightarrow\ F(X,Y)=0.\\
\tag{B}\label{eq:B}&\quad
 W\subseteq L,\quad \dim_M W<\infty,\quad D(W)\subseteq W\quad\Longrightarrow\quad W\subseteq M.
\end{align}
The conclusion \(F(X,Y)=0\) in (A) means that \(F(X,Y)\) is the zero polynomial. Thus (A) says that \(u,v\) are algebraically independent over \(M\) (Definition~\ref{def:ind}). In (B), \(D\) also acts on the coefficients of linear combinations.
\end{defn}

\begin{remk}[How the two conditions work together]
Condition (A) says that no nonzero polynomial with coefficients in \(M\) vanishes on substitution of \(u,v\). If \(W\) has basis \(w_1,\ldots,w_d\), then (B) says that solutions of the linear differential system
\[
  Dw_i=\sum_{j=1}^d a_{ij}w_j,\qquad a_{ij}\in M .
\]

with \(w_i\in M(u,v)\) must all belong to \(M\). Indeed, \(D(cw_i)=(Dc)w_i+cDw_i\) shows that it suffices to check derivatives of basis elements. Later we shall assume a polynomial relation involving a newly adjoined element \(t\) and \(u,v\). Its coefficients will satisfy such a system. We shall then use (B) to establish (A) over the larger coefficient field.
\end{remk}

\subsection*{Dimension after adjoining an algebraic root}\addcontentsline{toc}{subsection}{Dimension after adjoining an algebraic root}

\begin{defn}[Minimal polynomial]\label{def:minimal}
Suppose \(t\) is algebraic over \(M\). Among nonzero polynomials vanishing at \(t\) in \(M[T]\), the one of least degree with leading coefficient \(1\) is the \textbf{minimal polynomial} of \(t\).
\end{defn}

\begin{lem}[The minimal polynomial and a basis for a simple extension]\label{lem:basis}
The polynomial \(P\) of Definition~\ref{def:minimal} exists, is unique and is irreducible in \(M[T]\). For \(d=\deg P\) the powers \(1,t,\ldots,t^{d-1}\) form a basis of \(M(t)\) over \(M\).
\end{lem}
\begin{proof}
Choose a polynomial of least degree and divide by its leading coefficient. Two such monic polynomials have a difference of smaller degree, which must be zero. A factorisation into polynomials of positive degree would give a factor vanishing at \(t\), contradicting minimality.

It remains to prove that \(1,t,\ldots,t^{d-1}\) form a basis of \(M(t)\) over \(M\). In other words, we must show that each \(w\in M(t)\) has a unique representation
\[
 w=c_0+c_1t+\cdots+c_{d-1}t^{d-1},\qquad c_0,\ldots,c_{d-1}\in M.
\]
Throughout the proof, \(T\) denotes a polynomial variable and \(t\) denotes the fixed element satisfying \(P(t)=0\).

\stephead{Step 1. Prove linear independence.}
Suppose \(b_0,\ldots,b_{d-1}\in M\) satisfy
\[
 b_0+b_1t+\cdots+b_{d-1}t^{d-1}=0.
\]
Then the polynomial \(F(T)=\sum_{j=0}^{d-1}b_jT^j\) satisfies \(F(t)=0\). If any \(b_j\) were nonzero, \(F(T)\) would be a nonzero polynomial of degree less than \(d\) vanishing at \(t\), contrary to the minimality of the degree of \(P(T)\). Thus \(b_0=\cdots=b_{d-1}=0\), proving linear independence over \(M\). Subtracting any two representations of the same element and applying this result shows that their coefficients agree.

\stephead{Step 2. Express the reciprocal of the denominator as a polynomial evaluated at \(t\).}
Take any \(w\in M(t)\). We now prove that it has the representation stated above. By Lemma~\ref{lem:adj}, we can write
\[
 w=\frac{N(t)}{Q(t)},\qquad N(T),Q(T)\in M[T],\qquad Q(t)\ne0.
\]
First we check that \(P(T)\) and \(Q(T)\) have no common factor of positive degree. Since \(P(T)\) is irreducible, every factor of \(P(T)\) of positive degree is a nonzero constant multiple of \(P(T)\). A common factor of positive degree would therefore imply that \(P(T)\) divides \(Q(T)\). For some \(S(T)\in M[T]\) we would then have
\[
 Q(T)=P(T)S(T)\quad\Longrightarrow\quad Q(t)=P(t)S(t)=0,
\]
contradicting \(Q(t)\ne0\).

The Euclidean algorithm in Lemma~\ref{lem:euclid} now gives polynomials \(A(T),B(T)\in M[T]\) such that
\[
 A(T)P(T)+B(T)Q(T)=1.
\]
Evaluating at \(T=t\) and using \(P(t)=0\), we obtain
\[
 1=A(t)P(t)+B(t)Q(t)=B(t)Q(t).
\]
Dividing by \(Q(t)\) gives \(1/Q(t)=B(t)\). Thus, setting \(H(T)=N(T)B(T)\), we obtain
\[
 w=\frac{N(t)}{Q(t)}=N(t)B(t)=H(t).
\]
We have expressed \(w\) as the value of a polynomial, but \(H(T)\) might still have degree at least \(d\).

\stephead{Step 3. Replace the polynomial by its remainder of degree less than \(d\).}
By the division algorithm in Lemma~\ref{lem:euclid}, dividing \(H(T)\) by \(P(T)\) gives a quotient \(C(T)\) and a remainder \(R(T)\) satisfying
\[
 H(T)=C(T)P(T)+R(T),\qquad R(T)=0\ \text{or}\ \deg R<d.
\]
Evaluating again at \(T=t\), we find
\[
 w=H(t)=C(t)P(t)+R(t)=R(t).
\]
Let \(c_j\in M\) denote the coefficient of \(T^j\) in \(R(T)\), taking \(c_j=0\) for each missing power. Then
\[
 w=R(t)=\sum_{j=0}^{d-1}c_jt^j.
\]
Thus \(1,t,\ldots,t^{d-1}\) span \(M(t)\) over \(M\). By Step 1 they are also linearly independent, so they form a basis of \(M(t)\) over \(M\).
\end{proof}

\Needspace{16\baselineskip}
\begin{lem}[Divisibility by the minimal polynomial]\label{lem:mindiv}
Let \(K\) be a subfield of a field \(E\), and suppose that \(t\in E\) is algebraic over \(K\). Let \(S(T)\) be the minimal polynomial of \(t\) over \(K\). For every \(F(T)\in K[T]\),
\[
 F(t)=0\quad\Longrightarrow\quad S(T)\mid F(T).
\]
Here \(S(T)\mid F(T)\) means that \(F(T)=S(T)Q(T)\) for some \(Q(T)\in K[T]\).
\end{lem}
\begin{proof}
Suppose \(F(t)=0\). By Lemma~\ref{lem:euclid}, dividing \(F(T)\) by \(S(T)\) gives a quotient \(Q(T)\) and a remainder \(R(T)\) satisfying
\[
 \begin{aligned}
 F(T)&=S(T)Q(T)+R(T),\qquad Q(T),R(T)\in K[T],\\
 R(T)&=0\quad\text{or}\quad \deg R(T)<\deg S(T).
 \end{aligned}
\]
It suffices to show that the remainder \(R(T)\) is the zero polynomial.

Evaluate at \(T=t\). We have \(F(t)=0\) by hypothesis and \(S(t)=0\) by the definition of the minimal polynomial. Hence
\[
 R(t)=F(t)-S(t)Q(t)=0-0\cdot Q(t)=0.
\]
This equality tells us that the value of \(R(T)\) at \(T=t\) is zero.

By Definition~\ref{def:minimal}, every nonzero polynomial in \(K[T]\) having \(t\) as a root has degree at least \(\deg S(T)\). Since \(R(t)=0\), a nonzero remainder would therefore satisfy \(\deg R(T)\geq\deg S(T)\). Yet the division algorithm gives \(\deg R(T)<\deg S(T)\) for every nonzero remainder. Thus \(R(T)=0\), and \(F(T)=S(T)Q(T)\).
\end{proof}

\begin{lem}[Differentiating an algebraic element]\label{lem:algdiff}
Let \((\Omega,D)\) be a differential field of characteristic zero with differential subfield \(M\). Suppose \(t\in\Omega\) is algebraic over \(M\) with minimal polynomial \(P(T)=\sum_j b_jT^j\). Writing \(P^D(T)=\sum_j(Db_j)T^j\), we have
\[
 P'(t)\ne0,\qquad Dt=-P^D(t)/P'(t)\in M(t).
\]
In particular, \(M(t)\) is a differential subfield.
\end{lem}
\begin{proof}
Here \(P'\) denotes differentiation in the indeterminate \(T\). Put \(d=\deg P\). In characteristic zero \(P'\) is a nonzero polynomial of degree \(d-1\). Minimality gives \(P'(t)\ne0\). Differentiating \(P(t)=0\) produces terms from both the coefficients and \(t\),
\[
 0=D(P(t))=\sum_j(Db_j)t^j+\sum_{j\ge1}j b_j t^{j-1}Dt
 =P^D(t)+P'(t)Dt .
\]
Solve for \(Dt\), then apply Lemma~\ref{lem:adj} and the quotient rule.
\end{proof}

\begin{exam}[Components in a quadratic extension]
If \(t^2=1+\xi^2,\ D=\xi\,d/d\xi\), then \(2tDt=2\xi^2\). More generally, if the minimal polynomial over \(M\) has degree \(2\) and \(w=w_1+t w_2,\ Dt=c_1+c_2t\), then
\[
 Dw=(Dw_1+c_1w_2)+t(Dw_2+c_2w_2).
\]
Thus the two components of \(w\) and of \(Dw\) determine \(Dw_1,Dw_2\).
\end{exam}

\Needspace{5\baselineskip}
\begin{lem}[One algebraic adjunction]\label{lem:alg}
Assume (A) and (B) of Definition~\ref{def:AB} over \(M\). If \(t\in\Omega\) is algebraic over \(M\), then both conditions hold over \(M'=M(t)\).
\end{lem}
\begin{proof}
By Lemma~\ref{lem:algdiff}, \(M'=M(t)\) is a differential subfield. Put
\[
 L=M(u,v),\qquad L'=M'(u,v)=L(t).
\]
The last equality holds because both fields are the smallest subfield containing \(M\) and the three elements \(u,v,t\). We have \(D(L)\subseteq L\) by hypothesis and \(Dt\in M'\). The product and quotient rules therefore give \(D(L')\subseteq L'\).

Let \(P(T)\) be the minimal polynomial of \(t\) over \(M\), put \(d=\deg P\), and set
\[
 e_i=t^{i-1}\qquad (1\le i\le d).
\]
By Lemma~\ref{lem:basis}, the elements \(e_1,\ldots,e_d\) form a basis of \(M'\) over \(M\). We first show that \textbf{the same elements form a basis of \(L'\) over \(L\)}. We will use this fact in both parts of the proof.

\stephead{Step 1. Prove that \(P(T)\) remains irreducible over \(L\).}
Consider any factorization
\[
 P(T)=Q(T)R(T)\qquad\text{in }L[T].
\]
We need to show that one factor has degree zero in \(T\). Since \(P(T)\) is monic, the leading coefficients of \(Q(T)\) and \(R(T)\) have product \(1\). Dividing each factor by its own leading coefficient leaves their product unchanged. We may therefore take both factors to be monic.

By the fraction representation proved after Definition~\ref{def:generated}, each coefficient of the two factors can be written as
\[
 \frac{A(u,v)}{B(u,v)},\qquad A(X,Y),B(X,Y)\in M[X,Y],\qquad B(u,v)\ne0 .
\]
Replace \(u,v\) by indeterminates \(X,Y\) in each of these fractions. Denote the resulting polynomials in \(T\) by \(\widetilde Q(X,Y,T)\) and \(\widetilde R(X,Y,T)\). Their coefficients are rational functions of \(X,Y\).

We want to prove that
\[
 P(T)=\widetilde Q(X,Y,T)\widetilde R(X,Y,T)
\]
holds with \(X,Y\) still indeterminate. Let \(H(X,Y)\) be the product of the denominators in the coefficients of both factors. Include each denominator as many times as it occurs. Every denominator is nonzero at \(X=u,\ Y=v\), so \(H(u,v)\ne0\).

Multiply the difference of the two sides by \(H(X,Y)\) and put
\[
 G(X,Y,T):=H(X,Y)\bigl\{P(T)-\widetilde Q(X,Y,T)\widetilde R(X,Y,T)\bigr\}.
\]
The factor \(H(X,Y)\) clears the denominator of every term in the expanded product. Thus \(G(X,Y,T)\in M[X,Y,T]\). Collect powers of \(T\) and denote the coefficient of \(T^k\) by \(G_k(X,Y)\). Then
\[
 G(X,Y,T)=\sum_{k=0}^{d}G_k(X,Y)T^k,\qquad G_k(X,Y)\in M[X,Y].
\]
The upper bound \(d\) suffices because the degrees of \(Q(T)\) and \(R(T)\) add up to \(d\) by \(P(T)=Q(T)R(T)\), and replacing \(u,v\) by \(X,Y\) in the coefficients cannot increase the degree in \(T\).

\textbf{Compare coefficients of powers of \(T\).}
Substituting \(X=u,\ Y=v\) restores the original fraction in each coefficient. Hence
\[
 \widetilde Q(u,v,T)=Q(T),\qquad \widetilde R(u,v,T)=R(T).
\]
The factorization assumed at the start of Step 1 now gives
\[
 \begin{aligned}
 \sum_{k=0}^{d}G_k(u,v)T^k
 &=G(u,v,T)\\
 &=H(u,v)\bigl\{P(T)-Q(T)R(T)\bigr\}\\
 &=0.
 \end{aligned}
\]
Here \textbf{\(T\) is still an indeterminate}. The left-hand side is the zero polynomial in \(L[T]\), so the coefficient of each power \(T^k\) is zero. Thus
\[
 G_k(u,v)=0\qquad (0\le k\le d).
\]

\textbf{Apply condition (A) to each coefficient.}
Each \(G_k(X,Y)\) is a polynomial in \(X,Y\) with coefficients in \(M\). Therefore condition (A) over \(M\) in Definition~\ref{def:AB} gives
\[
 G_k(u,v)=0\quad\Longrightarrow\quad G_k(X,Y)=0
 \qquad (0\le k\le d).
\]
It follows that \(G(X,Y,T)\) is the zero polynomial. Since \(H(u,v)\ne0\), the polynomial \(H(X,Y)\) is nonzero. Dividing both sides of \(G(X,Y,T)=0\) by \(H(X,Y)\) gives the desired identity
\[
 P(T)=\widetilde Q(X,Y,T)\widetilde R(X,Y,T).
\]

Next choose \(a,b\in M\) with \(H(a,b)\ne0\). To see why such a pair exists, collect powers of \(Y\) and write
\[
 H(X,Y)=\sum_{k=0}^{m}h_k(X)Y^k .
\]
At least one \(h_k(X)\) is a nonzero polynomial. The field \(M\) has characteristic zero, so it contains infinitely many distinct elements \(1,1+1,\ldots\). A nonzero polynomial in one variable has only finitely many roots, since each distinct root \(a\) contributes a factor \(X-a\) and the number of such factors cannot exceed its degree. First choose \(a\in M\) with \(h_k(a)\ne0\). Then \(H(a,Y)\) is a nonzero polynomial in \(Y\), so we can choose \(b\in M\) with \(H(a,b)\ne0\).

On substituting \(X=a,\ Y=b\), every denominator remains nonzero. We leave \(T\) as an indeterminate and obtain
\[
 P(T)=\widetilde Q(a,b,T)\widetilde R(a,b,T)\qquad\text{in }M[T].
\]
Both leading coefficients remain \(1\) after substitution. Hence
\[
 \deg_T\widetilde Q(a,b,T)=\deg Q(T),\qquad
 \deg_T\widetilde R(a,b,T)=\deg R(T).
\]
By Lemma~\ref{lem:basis}, \(P(T)\) is irreducible in \(M[T]\). Thus at least one of \(\widetilde Q(a,b,T)\) and \(\widetilde R(a,b,T)\) has degree zero in the factorization over \(M\). The degree equalities show that at least one of the original factors \(Q(T)\) and \(R(T)\) also has degree zero. Since the factorization in \(L[T]\) was arbitrary, \(P(T)\) is irreducible in \(L[T]\).

\noindent\textbf{Show that the two minimal polynomials coincide.}
Recall that \(P(T)\) is the minimal polynomial of \(t\) over \(M\). As \(M\subseteq L\), we have \(P(T)\in L[T]\). Since \(P(t)=0\), the element \(t\) is also algebraic over \(L\). Write \(S(T)\) for its minimal polynomial over \(L\).

Apply Lemma~\ref{lem:mindiv} with \(K=L\) and \(F(T)=P(T)\). We obtain \(S(T)\mid P(T)\), so there is a polynomial \(C(T)\in L[T]\) such that
\[
 P(T)=S(T)C(T).
\]
The nonzero polynomial \(S(T)\) has \(t\) as a root, so \(\deg S(T)\geq1\). We have just shown that \(P(T)\) is irreducible in \(L[T]\). It follows that \(\deg C(T)=0\). Write \(C(T)=c\in L\). Comparing leading coefficients in \(P(T)=cS(T)\) gives \(1=c\cdot1\). Thus \(c=1\) and
\[
 S(T)=P(T).
\]
The minimal polynomial of \(t\) therefore has degree \(d\) over both \(M\) and \(L\). Applying Lemma~\ref{lem:basis} over each field shows that both of the following expansions are unique.
\[
 \begin{aligned}
  a\in M'&\quad\Longrightarrow\quad a=\sum_{i=1}^d e_i a_i,\quad a_i\in M,\\
  w\in L'&\quad\Longrightarrow\quad w=\sum_{i=1}^d e_i w_i,\quad w_i\in L .
 \end{aligned}\tag{*}
\]

\stephead{Step 2. Prove (A) over \(M'\).}
Let \(F(X,Y)\in M'[X,Y]\) satisfy \(F(u,v)=0\). We must show that \(F(X,Y)\) is the zero polynomial. Expand every coefficient of \(F(X,Y)\) using the first line of \((*)\), then collect terms with the same \(e_i\). This gives
\[
 F(X,Y)=\sum_{i=1}^d e_i F_i(X,Y),\qquad F_i(X,Y)\in M[X,Y].
\]
Evaluating at \(X=u,\ Y=v\) gives
\[
 0=F(u,v)=\sum_{i=1}^d e_i F_i(u,v).
\]
Each \(F_i(u,v)\) lies in \(L\). Uniqueness in the second line of \((*)\) therefore gives \(F_i(u,v)=0\) for every \(i\). The coefficients of each \(F_i(X,Y)\) lie in \(M\), so (A) over \(M\) implies that each \(F_i(X,Y)\) is the zero polynomial. Thus \(F(X,Y)\) is also the zero polynomial.

\stephead{Step 3. Construct a space to which (B) over \(M\) can be applied.}
Let \(W\subseteq L'\) be a finite-dimensional \(M'\)-vector space with \(D(W)\subseteq W\). We must show that \(W\subseteq M'\). Our hypothesis (B) concerns subspaces of \(L=M(u,v)\). An element \(w\in W\) lies in \(L'\) and need not lie in \(L\). Its components \(w_i\) in the second line of \((*)\), however, all lie in \(L\).

Let \(S\) consist of all finite \(M\)-linear combinations of the components of elements of \(W\). In symbols,
\[
 S=\operatorname{span}_M\{w_i\mid w\in W,\ 1\le i\le d\}\subseteq L .
\]
We first show that \(S\) is finite-dimensional over \(M\). Choose a basis \(b_1,\ldots,b_r\) of \(W\) over \(M'\). For any \(w\in W\), write
\[
 w=\sum_{k=1}^r \alpha_k b_k,\qquad
 \alpha_k=\sum_{i=1}^d e_i a_{ik},\qquad a_{ik}\in M .
\]
Here we used the first line of \((*)\) for each \(\alpha_k\in M'\). It follows that
\[
 w=\sum_{k=1}^r\sum_{i=1}^d a_{ik}(e_i b_k),\qquad
 \underbrace{e_i}_{\in M'}\,\underbrace{b_k}_{\in W}\ \in W\subseteq L'.
\]
Here \(e_i=t^{i-1}\) is a scalar in \(M'=M(t)\), and \(b_k\) is a basis vector of \(W\). Since \(W\) is a vector space over \(M'\), the scalar multiple \(e_i b_k\) also belongs to \(W\).

Apply the second line of \((*)\) to the product \(e_i b_k\) and denote its \(\ell\)-th component by \((e_i b_k)_\ell\). Then
\[
 e_i b_k=\sum_{\ell=1}^{d}e_\ell(e_i b_k)_\ell,\qquad (e_i b_k)_\ell\in S\subseteq L.
\]
Each component belongs to \(S\) because \(S\) is the span of all components of elements of \(W\).

Substitute this expansion into the expression for \(w\) and collect the coefficient of \(e_j\). Since \(a_{ik}\in M\subseteq L\), uniqueness in the second line of \((*)\) gives
\[
 w_j=\sum_{k=1}^r\sum_{i=1}^d a_{ik}(e_i b_k)_j .
\]
Thus the at most \(rd^2\) elements \((e_i b_k)_j\) span \(S\) over \(M\).

\stephead{Step 4. Prove \(D(S)\subseteq S\) and apply (B).}
Fix \(w\in W\). To obtain \((Dw)_j\), we first differentiate \(w\) and then take its \(j\)-th component. To obtain \(D(w_j)\), we first take the component and then differentiate it. The basis elements \(e_i\) also have derivatives, which enter the calculation as follows.

Since \(e_i\in M'\) and \(D(M')\subseteq M'\), the first line of \((*)\) gives
\[
 D(e_i)=\sum_{j=1}^d e_j c_{ji},\qquad c_{ji}\in M .
\]
By the product rule,
\[
 \begin{aligned}
 Dw
 &=\sum_{i=1}^d D(e_i)w_i+\sum_{i=1}^d e_i D(w_i)\\
 &=\sum_{j=1}^d e_j\left(\sum_{i=1}^d c_{ji}w_i+D(w_j)\right).
 \end{aligned}
\]
The expression in parentheses belongs to \(L\) because \(D(L)\subseteq L\). Uniqueness in the second line of \((*)\) identifies it with \((Dw)_j\). Thus
\[
 D(w_j)=(Dw)_j-\sum_{i=1}^d c_{ji}w_i .
\]
The first term belongs to \(S\) because it is a component of \(Dw\in W\). The sum belongs to \(S\) because it is an \(M\)-linear combination of the \(w_i\in S\). Hence \(D(w_j)\in S\).

We have shown that the derivative of each component spanning \(S\) lies in \(S\). For \(a\in M\), we also have \(Da\in M\), so \(D(aw_j)=(Da)w_j+aD(w_j)\in S\). Taking finite sums gives \(D(S)\subseteq S\).

We now have \(S\subseteq L,\ \dim_M S<\infty\) and \(D(S)\subseteq S\). Applying (B) over \(M\) gives \(S\subseteq M\). Thus every component \(w_i\) of every \(w\in W\) lies in \(M\), and
\[
 w=\sum_{i=1}^d e_iw_i\in M' .
\]
Consequently \(W\subseteq M'\), proving (B) over \(M'\).
\end{proof}

\subsection*{Adjoining a primitive or its exponential}\addcontentsline{toc}{subsection}{Adjoining a primitive or its exponential}

Suppose now that \(t\) is transcendental. For every nonnegative integer \(k\) the powers \(1,t,\ldots,t^k\) are independent over \(M\). We need a new way to extract finitely many coefficients. For (A) we use the degree of a proposed relation. For (B) we use constant terms of series in \(s=1/t\).

\begin{defn}[Formal Laurent series and constant terms]\label{def:formal}
Over a field \(L\) a \textbf{formal Laurent series} is a sequence of coefficients indexed from some \(k_0\in\mathbb Z\), written \(\sum_{k\ge k_0}c_k s^k\). We call it \textbf{regular} at \(s=0\) if all coefficients of negative degree vanish. We call \(c_0\) its constant term. This use of regularity requires no convergence assumption (compare Definition~\ref{sec:extend}).
\end{defn}

\begin{lem}[Formal expansion of a rational function]\label{lem:formal}
If \(s\) is transcendental over \(L\), then each element of \(L(s)\) has a unique formal Laurent expansion. If the expansion vanishes, so does the rational function.
\end{lem}
\begin{proof}
Take any \(w\in L(s)\). By Lemma~\ref{lem:adj} we can write
\[
 w=\frac{A(s)}{Q(s)},\qquad A(X),Q(X)\in L[X],\qquad Q(s)\ne0.
\]
We distinguish the field element \(s\) from the formal variable \(X\). A \textbf{formal Laurent expansion} of this fraction is a formal Laurent series \(F(X)\) satisfying
\[
 Q(X)F(X)=A(X). \tag{I}\label{eq:lf-expansion}
\]
Equation~\eqref{eq:lf-expansion} means that the coefficients of \(X^k\) on both sides agree for every integer \(k\). As in Definition~\ref{def:series}, the coefficient on the left is obtained by summing products of terms whose exponents add up to \(k\). This is a finite sum because \(Q(X)\) is a polynomial. There is no need to evaluate an infinite sum at \(X=s\).

\Needspace{14\baselineskip}
\stephead{Step 1. Factor a power of \(X\) out of the denominator.}
Since \(Q(X)\) is nonzero, it has a term \(q_m X^m\) of lowest degree with nonzero coefficient. Thus
\[
 Q(X)=X^m B(X),\qquad B(0)=q_m\ne0.
\]
We first seek a formal power series \(C(X)\) with no negative powers such that
\[
 B(X)C(X)=A(X). \tag{II}\label{eq:lf-regular}
\]
Once we have \(C(X)\), setting \(F(X)=X^{-m}C(X)\) gives
\[
 Q(X)F(X)=X^m B(X)\,X^{-m}C(X)=B(X)C(X)=A(X).
\]
Multiplication by \(X^{-m}\) lowers each exponent by \(m\), so every exponent in \(F(X)\) is at least \(-m\). Hence \(F(X)\) is a formal Laurent series in the sense of Definition~\ref{def:formal}.

\stephead{Step 2. Determine the coefficients of \(C(X)\) in order.}
Write \(A_k,B_k,C_k\) for the coefficients of \(X^k\) in \(A(X),B(X),C(X)\), respectively. Take the coefficient of any missing power in \(A(X)\) or \(B(X)\) to be zero. The left-hand side of~\eqref{eq:lf-regular} is
\[
 (B_0+B_1X+B_2X^2+\cdots)(C_0+C_1X+C_2X^2+\cdots).
\]
Comparing the constant terms and then the coefficients of \(X\) and \(X^2\) gives
\[
 \begin{aligned}
 B_0C_0&=A_0,\\
 B_0C_1+B_1C_0&=A_1,\\
 B_0C_2+B_1C_1+B_2C_0&=A_2.
 \end{aligned}
\]
By Step 1, \(B_0=B(0)\ne0\). The first equation therefore gives \(C_0=A_0/B_0\). The second gives \(C_1=(A_1-B_1C_0)/B_0\), and the third then determines \(C_2\).

In general, the terms of degree \(k\) in the product come from multiplying \(B_jX^j\) by \(C_{k-j}X^{k-j}\) for \(j=0,\ldots,k\). Separating the term with \(j=0\), we obtain for \(k\ge1\)
\[
 B_0 C_k+\sum_{j=1}^{k}B_jC_{k-j}=A_k,\qquad
 C_k=\frac{A_k-\displaystyle\sum_{j=1}^{k} B_j C_{k-j}}{B_0}.
\]
Every index \(k-j\) on the right lies between \(0\) and \(k-1\). Thus \(C_0,\ldots,C_{k-1}\) determine \(C_k\) uniquely. The coefficients constructed in this way satisfy~\eqref{eq:lf-regular} in every degree. This gives the expansion
\[
 F(X)=X^{-m}C(X)=\sum_{k=0}^{\infty} C_k X^{k-m}.
\]

\Needspace{13\baselineskip}
\stephead{Step 3. Prove uniqueness independently of the chosen fraction.}
Take two representations of the same element \(w\). For each one, take any formal Laurent series \(F_i(X)\) satisfying~\eqref{eq:lf-expansion}. Thus
\[
 w=\frac{P_1(s)}{Q_1(s)}=\frac{P_2(s)}{Q_2(s)},\qquad
 Q_i(X)F_i(X)=P_i(X)\quad(i=1,2),
\]
where \(P_i(X),Q_i(X)\in L[X]\) and \(Q_i(s)\ne0\). Clearing denominators gives
\[
 P_1(s)Q_2(s)-P_2(s)Q_1(s)=0.
\]
Here we use the assumption that \textbf{\(s\) is transcendental over \(L\)}. By Definition~\ref{def:adj}, the only polynomial in \(L[X]\) having \(s\) as a root is the zero polynomial. Hence we have the polynomial identity
\[
 P_1(X)Q_2(X)-P_2(X)Q_1(X)=0.
\]
It follows that
\[
 \begin{aligned}
 Q_1(X)Q_2(X)\bigl(F_1(X)-F_2(X)\bigr)
 &=Q_2(X)P_1(X)-Q_1(X)P_2(X)\\
 &=0.
 \end{aligned}
\]

Lemma~\ref{lem:series} concerns formal power series with no negative powers. To apply it, we first remove the negative powers. By Definition~\ref{def:formal}, for each \(i=1,2\) there is an integer \(k_i\) such that all exponents in \(F_i(X)\) are at least \(k_i\). Set
\[
 N=\max\{0,-k_1,-k_2\},\qquad H(X)=X^N\bigl(F_1(X)-F_2(X)\bigr).
\]
Since \(k_1+N\ge0\) and \(k_2+N\ge0\), the series \(H(X)\) has no negative powers. Thus
\[
 Q_1(X)Q_2(X)H(X)
 =X^N Q_1(X)Q_2(X)\bigl(F_1(X)-F_2(X)\bigr)=0
\]
is an equality of formal power series. Both \(Q_1(X)\) and \(Q_2(X)\) are nonzero, so Lemma~\ref{lem:series} gives \(H(X)=0\). The coefficient of \(X^k\) in \(F_1(X)-F_2(X)\) equals the coefficient of \(X^{k+N}\) in \(H(X)\). Every such coefficient vanishes, which proves \(F_1(X)=F_2(X)\). The argument also applies when we choose the same fraction twice, so the expansion is unique even for a fixed representation.

Finally, if \(F(X)\) is the zero series, then~\eqref{eq:lf-expansion} gives \(A(X)=Q(X)F(X)=0\). Hence \(A(s)=0\) and \(w=A(s)/Q(s)=0\). In what follows we also use \(s\) for the formal variable \(X\).
\end{proof}

\begin{exam}[Negative powers and the constant term]
Expanding the reciprocal of the denominator factor \(1-s\) as a geometric series gives
\[
 \frac{u+vs}{s(1-s)}
   =us^{-1}+(u+v)+(u+v)s+\cdots .
\]
The constant term on the right is \(u+v\).
\end{exam}

\begin{exam}[Lowering the degree by differentiating a minimal polynomial]
Put \(L=M(u,v)\). Suppose \(Dt=a\in M\) and the minimal polynomial of \(t\) over \(L\) is quadratic. Then
\[
 t^2+b_1t+b_0=0
 \quad\Longrightarrow\quad
 (2a+Db_1)t+(a b_1+Db_0)=0 .
\]

Since the degree has dropped, both coefficients must vanish. Thus \(Db_1=-2a,\ Db_0=-ab_1\) and the span of \(1,b_1,b_0\) over \(M\) is stable under differentiation.
\end{exam}

\Needspace{5\baselineskip}
\begin{lem}[Adjoining a primitive or an exponential of a primitive]\label{lem:trans}
Assume (A) and (B) of Definition~\ref{def:AB} over \(M\). If \(t\in\Omega\) is transcendental over \(M\) and satisfies \(Dt=a\) or \(Dt=at\) for some \(a\in M\), then both conditions hold over \(M'=M(t)\).
\end{lem}
\begin{proof}
\textbf{Condition (A). Lowering the degree of a relation.}\enspace Write \(L=M(u,v)\). Suppose \(t\) is algebraic over \(L\), and let its minimal polynomial over \(L\) be
\[
 P(T)=\sum_{j=0}^{d} b_jT^j,\qquad b_j\in L,\qquad b_d=1.
\]
Recall the notation of Lemma~\ref{lem:algdiff}. To form \(P^D(T)\), we \textbf{apply \(D\) only to the coefficients \(b_j\)}, leaving the indeterminate \(T\) unchanged. To form \(P'(T)\), we hold the coefficients fixed and differentiate with respect to \(T\). Thus
\[
 P^D(T)=\sum_{j=0}^{d}(Db_j)T^j,\qquad
 P'(T)=\sum_{j=1}^{d}j b_j T^{j-1}.
\]
The assumption \(D(L)\subseteq L\) in Definition~\ref{def:AB} ensures that each \(Db_j\) belongs to \(L\).

When we apply \(D\) to \(P(t)\) after substituting \(T=t\), we differentiate both the coefficients \(b_j\) and the element \(t\). Since \(P(t)=0\), the product rule gives
\[
 \begin{aligned}
 0=D(P(t))
 &=\sum_{j=0}^{d}D(b_jt^j)\\
 &=\underbrace{\sum_{j=0}^{d}(Db_j)t^j}_{P^D(t)}
   +\underbrace{\left(\sum_{j=1}^{d}j b_j t^{j-1}\right)}_{P'(t)}\,Dt .
 \end{aligned}
\]
Since \(b_d=1\), the coefficient of \(T^d\) in \(P^D(T)\) is \(Db_d=D(1)=0\).

\noindent\textbf{Case \(Dt=a\).}
Substitution gives \(P^D(t)+aP'(t)=0\). Thus \(P^D(T)+aP'(T)\) has \(t\) as a root and has no terms of degree \(d\) or higher.

\noindent\textbf{Case \(Dt=at\).}
Similarly, \(P^D(t)+atP'(t)=0\). The leading term of \(P'(T)\) is \(dT^{d-1}\), so the coefficient of \(T^d\) in \(P^D(T)+aTP'(T)\) is \(da\). Subtracting \(daP(T)\) cancels the term of degree \(d\) and preserves the root \(t\) because \(P(t)=0\).

In each case the resulting polynomial in \(L[T]\) has \(t\) as a root and would have degree less than \(d\) if it were nonzero. By the definition of the minimal polynomial (Definition~\ref{def:minimal}), it must be the zero polynomial. Comparing coefficients of \(T^j\) gives
\[
 \begin{array}{ll}
 Dt=a:  &Db_j=-(j+1)a b_{j+1}\quad(0\le j<d),\\[2pt]
 Dt=at: &Db_j=(d-j)a b_j\quad(0\le j<d).
 \end{array}
\]

Thus we may apply (B) to the span of \(1,b_0,\ldots,b_{d-1}\) over \(M\). All \(b_j\) belong to \(M\). Hence \(P\) gives a relation over \(M\), contradicting the hypothesis. Thus \(t\) remains transcendental over \(L\).

\stephead{Condition (A) with coefficients in \(M(t)\).}
We now prove that \(F(u,v)\ne 0\) for every nonzero polynomial \(F(X,Y)\) over \(M(t)\). For a finite set \(I\) of pairs of nonnegative integers, write
\[
 F(X,Y)=\sum_{(i,j)\in I} a_{ij}X^iY^j,\qquad a_{ij}\in M(t).
\]

\noindent\textbf{Step 1. Clear the denominators of the coefficients.}
By Lemma~\ref{lem:adj}, we can write each coefficient \(a_{ij}\) as
\[
 a_{ij}=\frac{p_{ij}(t)}{q_{ij}(t)},\qquad
 p_{ij}(T),q_{ij}(T)\in M[T],\qquad q_{ij}(t)\ne 0.
\]
Let \(Q(t)\) be the product of all the denominators. Each factor is nonzero, so \(Q(t)\ne 0\).
The denominator \(q_{ij}(t)\) cancels in \(Q(t)a_{ij}\), giving
\[
 Q(t)a_{ij}=B_{ij}(t),\qquad B_{ij}(T)\in M[T].
\]
Since \(F(X,Y)\) is nonzero, there is a pair \((i_0,j_0)\in I\) with \(a_{i_0j_0}\ne 0\).
Then \(B_{i_0j_0}(t)=Q(t)a_{i_0j_0}\ne 0\), so \(B_{i_0j_0}(T)\) is a nonzero polynomial.

\smallskip\noindent\textbf{Step 2. Collect the terms by powers of \(t\).}
Using zero coefficients where necessary, write all the polynomials \(B_{ij}(T)\) with a common upper limit \(N\) as
\[
 B_{ij}(T)=\sum_{k=0}^{N}c_{ijk}T^k,\qquad c_{ijk}\in M.
\]
For each \(k\), use the coefficients \(c_{ijk}\) of \(T^k\) to define
\[
 G_k(X,Y)=\sum_{(i,j)\in I}c_{ijk}X^iY^j\in M[X,Y].
\]
Both sums below are finite, so we may interchange them. We obtain
\[
 \begin{aligned}
 Q(t)F(u,v)
 &=\sum_{(i,j)\in I}B_{ij}(t)u^iv^j
  =\sum_{(i,j)\in I}\sum_{k=0}^{N}c_{ijk}t^k u^iv^j\\
 &=\sum_{k=0}^{N}\left(\sum_{(i,j)\in I}c_{ijk}u^iv^j\right)t^k
  =\sum_{k=0}^{N}G_k(u,v)t^k.
 \end{aligned}
\]

\smallskip\noindent\textbf{Step 3. Apply condition (A) over \(M\).}
The polynomial \(B_{i_0j_0}(T)\) from Step 1 is nonzero, so \(c_{i_0j_0k_0}\ne 0\) for some \(k_0\).
This same \(c_{i_0j_0k_0}\) is the coefficient of \(X^{i_0}Y^{j_0}\) in \(G_{k_0}(X,Y)\).
Thus \(G_{k_0}(X,Y)\) is a nonzero polynomial in \(M[X,Y]\).
Since its coefficients lie in \(M\), we can use condition (A) over \(M\) (Definition~\ref{def:AB}) to conclude that \(G_{k_0}(u,v)\ne 0\).

\smallskip\noindent\textbf{Step 4. Use the transcendence of \(t\) over \(L\).}
Each \(G_k(u,v)\) belongs to \(L=M(u,v)\), so we can form the polynomial
\[
 H(T)=\sum_{k=0}^{N}G_k(u,v)T^k\in L[T].
\]
Here \(T\) is an indeterminate. By Step 3, the coefficient of \(T^{k_0}\) in \(H(T)\) is nonzero. Thus \(H(T)\) is a nonzero polynomial.
Since \(t\) is transcendental over \(L\), we have \(H(t)\ne 0\). The equality in Step 2 gives
\[
 Q(t)F(u,v)=H(t)\ne 0.
\]
Hence \(F(u,v)\ne 0\). This proves condition (A) over \(M'=M(t)\).

\stephead{Condition (B). What we must prove.}
Let \(M'=M(t)\), and let \(W\) be any \(M'\)-linear subspace of \(M'(u,v)\). We must prove
\[
 \dim_{M'}W<\infty,\qquad D(W)\subseteq W
 \quad\Longrightarrow\quad W\subseteq M'.
\]
Assume the two conditions on the left.

Our hypothesis (B) over \(M\) concerns subspaces of \(L=M(u,v)\) of finite dimension over \(M\). The elements of \(W\) need not lie in \(L\), and the field over which we know \(W\) to be finite-dimensional is \(M'\). We will use the constant terms of series expansions to construct an \(M\)-linear subspace \(S\) of \(L\). It is to \(S\) that we will apply (B) over \(M\).

\stephead{Step 1. Why use \(s=1/t\)?}
We have proved that \(t\) is transcendental over \(L\). In particular, \(t\ne0\), so we can set \(s=1/t\). Then \(s\) is also transcendental over \(L\). For any \(b_0,\ldots,b_m\in L\),
\[
 \sum_{j=0}^m b_js^j=0
 \quad\Longrightarrow\quad
 t^m\sum_{j=0}^m b_jt^{-j}=\sum_{j=0}^m b_jt^{m-j}=0.
\]
The transcendence of \(t\) forces every \(b_j\) to vanish.
Since \(t=1/s\), we have \(M'=M(s)\). Both \(M'(u,v)\) and \(L(s)\) are the smallest field containing \(M\) and \(u,v,s\), so \(M'(u,v)=L(s)\) (Definition~\ref{def:generated}).

If \(Dt=a\), differentiating the linear term \(c_1t\) gives \(D(c_1t)=(Dc_1)t+ac_1\). The term \(ac_1\) contributes to the constant term. For \(s\), Proposition~\ref{pr:quot} gives
\[
 Ds=-\frac{Dt}{t^2}=
 \begin{cases}
 -as^2 & (Dt=a),\\
 -as   & (Dt=at).
 \end{cases}
\]
In both cases \(Ds=s\,h(s)\), where \(h(Z)=-aZ\) or \(h(Z)=-a\), respectively.
For \(j\ge1\) and \(c_j\in L\), the product rule gives
\[
 D(c_js^j)=(Dc_j)s^j+jc_js^{j-1}Ds
          =\bigl(Dc_j+jc_jh(s)\bigr)s^j.
\]
Every term on the right has degree at least \(j\). Thus differentiating a term of positive degree in \(s\) contributes nothing to the constant term.

Let \(K=M\) or \(K=L\). In either case \(D(K)\subseteq K\) and \(h(Z)\in K[Z]\). The formula above gives \(D(K[s])\subseteq K[s]\). Every element of \(K(s)\) is a quotient of two elements of \(K[s]\) (Lemma~\ref{lem:adj}). The quotient rule therefore gives
\[
 D(M(s))\subseteq M(s),\qquad D(L(s))\subseteq L(s).
\]

\stephead{Step 2. Constant terms and differentiation of rational functions.}
By Lemma~\ref{lem:formal}, each \(z\in L(s)\) has a unique formal Laurent expansion. We use \(Z\) for the series variable to distinguish it from the field element \(s\). Write
\[
 \widehat z(Z)=\sum_{k\ge k_0}C_k(z)Z^k,\qquad C_k(z)\in L,
\]
and put \(C_k(z)=0\) for \(k<k_0\). The constant term is \(C_0(z)\). We call \(z\) regular if \(C_k(z)=0\) for every \(k<0\) (Definition~\ref{def:formal}). No convergence is assumed. The term \(C_0(z)\) is constant with respect to \(Z\), but \(D(C_0(z))\) can be nonzero.

\Needspace{8\baselineskip}
\noindent\textbf{Rules for extracting coefficients.}
For \(x,y\in L(s)\), \(\alpha,\beta\in L\) and \(k,m\in\mathbb Z\), we have
\[
 C_k(\alpha x+\beta y)=\alpha C_k(x)+\beta C_k(y),\qquad
 C_k(s^m x)=C_{k-m}(x).
\]
Indeed, write \(x=P(s)/Q(s)\) and \(y=R(s)/Q(s)\) with a common denominator. Then
\[
 Q(Z)\bigl(\alpha\widehat x(Z)+\beta\widehat y(Z)\bigr)
   =\alpha P(Z)+\beta R(Z).
\]
Uniqueness identifies the series in parentheses as the expansion of \(\alpha x+\beta y\).
The expansion of \(s^m x\) is \(Z^m\widehat x(Z)\). Indeed, \(Q(Z)\widehat x(Z)=P(Z)\) gives
\[
 \begin{aligned}
 Q(Z)\bigl(Z^m\widehat x(Z)\bigr)&=Z^m P(Z) &&(m\ge0),\\
 \bigl(Z^{-m}Q(Z)\bigr)\bigl(Z^m\widehat x(Z)\bigr)&=P(Z) &&(m<0).
 \end{aligned}
\]
Each line verifies equation~\eqref{eq:lf-expansion} of Lemma~\ref{lem:formal} for the corresponding representation of \(s^m x\).
Multiplication by \(Z^m\) shifts the coefficient of \(Z^{k-m}\) to degree \(k\).

\noindent\textbf{Representing a regular rational function.}
Suppose \(z=P(s)/Q(s)\) is regular. Write \(Q(Z)=Z^m B(Z)\) with \(B(0)\ne0\). Then \(P(Z)=Z^mB(Z)\widehat z(Z)\). Since the right side has no terms of degree less than \(m\), we can write \(P(Z)=Z^m A(Z)\). Thus
\[
 z=\frac{A(s)}{B(s)},\qquad B(0)\ne0,\qquad C_0(z)=\frac{A(0)}{B(0)}.
\]
The last equality follows by comparing constant terms in \(B(Z)\widehat z(Z)=A(Z)\).
Conversely, if \(B(0)\ne0\), Step 2 of Lemma~\ref{lem:formal} gives an expansion of \(A(s)/B(s)\) with no negative powers.

\noindent\textbf{Differentiating a regular rational function.}
By Step 1, \(D(A(s))\) and \(D(B(s))\) are polynomials in \(s\) with constant terms \(D(A(0))\) and \(D(B(0))\), respectively. The quotient rule gives
\[
 Dz=\frac{D(A(s))B(s)-A(s)D(B(s))}{B(s)^2}.
\]
Since the denominator has nonzero constant term \(B(0)^2\), the derivative \(Dz\) is regular. The formula for the constant term just proved gives
\[
 C_0(Dz)=\frac{D(A(0))B(0)-A(0)D(B(0))}{B(0)^2}
       =D\!\left(\frac{A(0)}{B(0)}\right)=D(C_0(z)).
\]

\stephead{Step 3. Construct the space \(S\) of constant terms.}
We will need to subtract constant terms. For this purpose set
\[
 \widetilde W=W+M(s)\cdot 1=\{w+b\mid w\in W,\ b\in M(s)\}.
\]
This \(M(s)\)-linear subspace contains \(1\). A basis of \(W\) together with \(1\) spans \(\widetilde W\), so
\[
 N:=\dim_{M(s)}\widetilde W\le\dim_{M(s)}W+1<\infty.
\]
Also \(D(w+b)=Dw+Db\), with \(Dw\in W\) by hypothesis and \(Db\in M(s)\) by Step 1. Thus \(D(\widetilde W)\subseteq\widetilde W\). Since \(W\subseteq\widetilde W\), it suffices to prove \(\widetilde W\subseteq M(s)\).

Let \(R\) be the set of regular elements of \(\widetilde W\), and let \(S\) be the set of their constant terms. In symbols,
\[
 R=\{z\in\widetilde W\mid \forall k<0,\ C_k(z)=0\},\qquad
 S=\{C_0(z)\mid z\in R\}\subseteq L.
\]
Take \(x,y\in R\) and \(\alpha,\beta\in M\). By Step 2, all coefficients of negative degree in \(\alpha x+\beta y\) vanish, and its constant term is \(\alpha C_0(x)+\beta C_0(y)\). Thus both \(R\) and \(S\) are \(M\)-linear subspaces.

\Needspace{15\baselineskip}
\stephead{Step 4. Prove that \(\dim_M S\le N\).}
Choose any \(N+1\) elements \(c_1,\ldots,c_{N+1}\) of \(S\). For each \(i\), the definition of \(S\) supplies an element \(y_i\in R\) with \(C_0(y_i)=c_i\).
Since \(\widetilde W\) has dimension \(N\) over \(M(s)\), the elements \(y_i\) are linearly dependent over \(M(s)\). Hence there are \(r_i\in M(s)\), at least one nonzero, such that
\[
 \sum_{i=1}^{N+1}r_i y_i=0.
\]
We will deduce a nontrivial linear relation among the \(c_i\) over \(M\).

Multiply the relation by the product of the denominators of the \(r_i\) to obtain \(\sum_i P_i(s)y_i=0\), where \(P_i(Z)\in M[Z]\) and at least one \(P_i(Z)\) is nonzero.
Let \(m\) be the least degree at which a nonzero coefficient occurs in any of the \(P_i(Z)\). Then
\[
 P_i(Z)=Z^m Q_i(Z),\qquad Q_i(Z)\in M[Z],\qquad
 \exists i_0,\ Q_{i_0}(0)\ne0.
\]
Indeed, no \(P_i(Z)\) has a term of degree less than \(m\), and at least one has a nonzero coefficient of \(Z^m\). Divide the relation by \(s^m\ne0\) and take constant terms to obtain
\[
 0=C_0\!\left(\sum_{i=1}^{N+1} Q_i(s)y_i\right)
  =\sum_{i=1}^{N+1} Q_i(0)c_i.
\]
Since \(y_i\) is regular, it has no term of negative degree that could combine with a positive power in \(Q_i(s)\) to give a constant term. Hence the constant term of the product is \(Q_i(0)C_0(y_i)\).
The coefficients \(Q_i(0)\) belong to \(M\), and \(Q_{i_0}(0)\ne0\). Thus the \(N+1\) elements we chose are linearly dependent over \(M\). This proves \(\dim_M S\le N\).

\stephead{Step 5. Apply condition (B) over \(M\) to \(S\).}
For any \(c\in S\), choose \(z\in R\) with \(C_0(z)=c\). By Step 3, \(Dz\in\widetilde W\), and by Step 2, \(Dz\) is regular. Thus \(Dz\in R\), and
\[
 Dc=D(C_0(z))=C_0(Dz)\in S.
\]
We have verified \(S\subseteq L\), \(\dim_M S<\infty\) and \(D(S)\subseteq S\). Condition (B) of Definition~\ref{def:AB} applied to \(S\) now gives \(S\subseteq M\).

\stephead{Step 6. Recover all the coefficients from constant terms.}
Take any \(w\in\widetilde W\) and write \(\widehat w(Z)=\sum_{k\ge k_0}c_k Z^k\), with \(c_k=0\) for \(k<k_0\). Since \(s^{-k_0}\in M(s)\), the element \(z_0=s^{-k_0}w\) belongs to \(\widetilde W\). Its expansion has no negative powers, so \(z_0\in R\).

For each integer \(r\ge0\) we construct by induction an element \(z_r\in R\) with expansion
\[
 \widehat z_r(Z)=c_{k_0+r}+c_{k_0+r+1}Z+c_{k_0+r+2}Z^2+\cdots.
\]
For \(r=0\) this holds by our choice of \(z_0\). Given \(z_r\), we have \(c_{k_0+r}=C_0(z_r)\in S\subseteq M\). Since \(1\in\widetilde W\) and \(1/s\in M(s)\), we obtain
\[
 z_{r+1}:=\frac{z_r-c_{k_0+r}\cdot 1}{s}\in\widetilde W.
\]
Subtracting the constant term and dividing by \(s\) lowers the degree of each remaining term by one. Thus
\[
 \widehat z_{r+1}(Z)=\frac{\widehat z_r(Z)-c_{k_0+r}}{Z}
     =c_{k_0+r+1}+c_{k_0+r+2}Z+\cdots.
\]
In particular, \(z_{r+1}\in R\). Induction shows that every coefficient \(c_k\) of \(w\) belongs to \(M\).

\Needspace{14\baselineskip}
\stephead{Step 7. Prove that \(w\in M(s)\).}
We still need to express \(w\) itself as a quotient of two polynomials in \(M[s]\). Here we use both the original inclusion \(w\in L(s)=M(s)(u,v)\) and condition (A) over \(M\).

By the fraction representation proved after Definition~\ref{def:generated}, \(w\) is a quotient of two polynomials in \(u,v\) with coefficients in \(M(s)\). Multiply the numerator and denominator by a common denominator of all their coefficients. This gives
\[
 w=\frac{\displaystyle\sum_{(i,j)\in I}A_{ij}(s)u^iv^j}
         {\displaystyle\sum_{(i,j)\in I}B_{ij}(s)u^iv^j},
 \qquad A_{ij}(Z),B_{ij}(Z)\in M[Z],
\]
with a nonzero denominator. Here \(I\) is finite, and we assign coefficient zero to any term absent from the numerator or denominator. Clearing the denominator and collecting the terms with the same \(u^iv^j\) gives
\[
 \sum_{(i,j)\in I}R_{ij}u^iv^j=0,\qquad
 R_{ij}:=B_{ij}(s)w-A_{ij}(s)\in L(s).
\]
At this point we do not know that \(R_{ij}\in M\). We therefore extract the coefficient of \(Z^k\) for each integer \(k\).

Write \(B_{ij}(Z)=\sum_{\ell=0}^d b_{ij\ell} Z^\ell\) and let \(a_{ijk}\) be the coefficient of \(Z^k\) in \(A_{ij}(Z)\). Missing coefficients are zero. By the rules in Step 2,
\[
 C_k(R_{ij})=\sum_{\ell=0}^d b_{ij\ell}\,c_{k-\ell}-a_{ijk}\in M.
\]
Indeed, \(b_{ij\ell}\) and \(a_{ijk}\) belong to \(M\), and by Step 6 each \(c_{k-\ell}\) also belongs to \(M\).
Since \(u^iv^j\in L\), the \(L\)-linearity of \(C_k\) lets us take \(u^iv^j\) outside \(C_k\) in each term. Hence
\[
 0=C_k\!\left(\sum_{(i,j)\in I}R_{ij}u^iv^j\right)
   =\sum_{(i,j)\in I} C_k(R_{ij})u^iv^j.
\]
Thus \(F_k(X,Y)=\sum_{(i,j)\in I} C_k(R_{ij})X^iY^j\) belongs to \(M[X,Y]\) and satisfies \(F_k(u,v)=0\). By condition (A) over \(M\), \(F_k(X,Y)\) is the zero polynomial. The coefficient \(C_k(R_{ij})\) of each monomial \(X^iY^j\) must therefore vanish.

This holds for every integer \(k\). The expansion of each \(R_{ij}\) is consequently zero, so Lemma~\ref{lem:formal} gives \(R_{ij}=0\). Since the original denominator was nonzero, there is at least one pair \((i,j)\) with \(B_{ij}(s)\ne0\). For this pair,
\[
 B_{ij}(s)w=A_{ij}(s),\qquad w=\frac{A_{ij}(s)}{B_{ij}(s)}\in M(s).
\]
We conclude that \(W\subseteq\widetilde W\subseteq M(s)=M'\). This proves (B) over \(M'\).
\end{proof}

\Needspace{5\baselineskip}
\begin{theo}[An obstruction for finite Liouvillian towers]\label{th:tower}
Suppose (A) and (B) of Definition~\ref{def:AB} hold over \(M\). For every finite Liouvillian tower \(M=M_0\subseteq M_1\subseteq\cdots\subseteq M_r\) in \(\Omega\), the elements \(u,v\) remain algebraically independent over \(M_r\). In particular neither element belongs to \(M_r\).
\end{theo}
\begin{proof}
Induct on the length of the tower. The initial case is the hypothesis. At each step apply Lemma~\ref{lem:alg} if the new element is algebraic and Lemma~\ref{lem:trans} otherwise, using Definition~\ref{def:liouv}. Both conditions therefore persist to the top. If, for example, \(u\in M_r\), the nonzero polynomial \(T-u\in M_r[T]\) vanishes at \(u\), contrary to (A).
\end{proof}

\Needspace{15\baselineskip}
\begin{lem}[Changing the derivation and the base of a tower]\label{lem:scale}
Let \((\Omega,\delta)\) be a differential field containing \((\C(\xi),d/d\xi)\) as a differential subfield. In \(\Omega\) take a Liouvillian tower over \(\C(\xi)\),
\[
 \C(\xi)=K_0\subseteq K_1\subseteq\cdots\subseteq K_r
\]
and set \(D=\xi\delta\). Then
\[
 \C\subseteq\C(\xi)=K_0\subseteq K_1\subseteq\cdots\subseteq K_r
\]
is a Liouvillian tower for the derivation \(D\) over \(\C\).
\end{lem}
\begin{proof}
Additivity and \(D(xy)=\xi((\delta x)y+x\delta y)=(Dx)y+xDy\) show that \(D\) is a derivation. Since \(\xi\in K_0\), each \(K_j\) is also closed under \(D\). Algebraic adjunctions are independent of the derivation. In the other two cases, for \(a\) in the preceding field,
\[
 \delta t=a\ \Longrightarrow\ Dt=\xi a,\qquad
 \frac{\delta t}{t}=a\ \Longrightarrow\ \frac{Dt}{t}=\xi a
\]
and \(\xi a\) is still in that field. Further, \(D\) kills complex constants and \(D\xi/\xi=1\in\C\), so \(\C\subseteq\C(\xi)\) satisfies the third condition of Definition~\ref{def:liouv}.
\end{proof}

\Needspace{21\baselineskip}
\subsection*{Which condition fails at each exceptional index?}\addcontentsline{toc}{subsection}{Which condition fails at each exceptional index?}

\stephead{Setting for all three examples.}
For each index \(n\), let \(U,V\) be the phase variables of Definition~\ref{def:phase} for the regular central solution \(\theta_n\). In the notation of Definition~\ref{def:AB}, take
\[
 \begin{gathered}
 \Omega=\mathcal M_0,\qquad D=\xi\,\frac{d}{d\xi},\qquad M=\C,\\
 u=[U]_0,\qquad v=[V]_0,\qquad L=M(u,v)=\C(u,v).
 \end{gathered}
\]
Here \(\mathcal M_0\) is the field of meromorphic germs at the origin (Corollary~\ref{cor:germder}). Identify each complex number with the germ of the corresponding constant function. We also use \(\xi,\theta_n\) for their germs at the origin. The symbols \(X,Y\) are polynomial indeterminates, and \(u,v\) are the field elements we substitute for them.

We have \(Dc=0\) for every \(c\in M\). By Proposition~\ref{pr:phase},
\[
 Du=u(3-u-nv)\in L,\qquad Dv=v(u+v-1)\in L.
\]
Every element of \(L\) is obtained from \(M\) and \(u,v\) by field operations. The sum, product and quotient rules therefore give \(D(L)\subseteq L\). All three examples satisfy the preliminary assumptions of Definition~\ref{def:AB}. By Lemma~\ref{lem:scale} we may start the tower at \(M_0=\C\). To apply Theorem~\ref{th:tower} we must check both (A) and (B) over \(M=M_0\).

\Needspace{39\baselineskip}
\stephead{Negating the two conditions of Definition~\ref{def:AB}.}
Condition (A) fails precisely when there is a polynomial \(F(X,Y)\) satisfying
\[
 F(X,Y)\in M[X,Y],\qquad F(u,v)=0,\qquad F(X,Y)\ne0.
\]
Condition (B) fails precisely when there is an \(M\)-linear subspace \(W\) satisfying
\[
 W\subseteq L,\qquad \dim_M W<\infty,\qquad D(W)\subseteq W,\qquad W\nsubseteq M.
\]
In each example we exhibit one such polynomial \(F(X,Y)\) or subspace \(W\).

\Needspace{8\baselineskip}
\begin{exam}[\(n=0\) and condition (A)]\label{ex:base-zero}
By Proposition~\ref{pr:three}, \(\theta_0=1-\xi^2/6\), so \(\theta_0'=-\xi/3\). Proposition~\ref{pr:phase} gives
\[
 u=-\frac{\xi\theta_0^0}{\theta_0'}=-\frac{\xi}{-\xi/3}=3.
\]
Take \(F(X,Y)=X-3\in M[X,Y]\). The coefficient of \(X\) is \(1\), so \(F(X,Y)\ne0\). Yet \(F(u,v)=u-3=0\). Thus condition (A) fails.
\end{exam}

\Needspace{8\baselineskip}
\begin{exam}[\(n=5\) and condition (A)]\label{ex:base-five}
The proof of Proposition~\ref{pr:axesline} gives \(u=9/(3+\xi^2)\) and \(v=\xi^2/(3+\xi^2)\). Take \(F(X,Y)=X+3Y-3\in M[X,Y]\). Its coefficient of \(X\) is \(1\), so \(F(X,Y)\ne0\), whereas
\[
 F(u,v)=u+3v-3=\frac{9+3\xi^2}{3+\xi^2}-3=0.
\]
Thus \(u,v\) are algebraically dependent over \(M\), and condition (A) fails.
\end{exam}

\Needspace{16\baselineskip}
\begin{exam}[\(n=1\) and condition (B)]\label{ex:base-one}
Definition~\ref{def:phase} and Proposition~\ref{pr:phase} give
\[
 uv=\left(-\frac{\xi\theta_1}{\theta_1'}\right)
    \left(-\frac{\xi\theta_1'}{\theta_1}\right)=\xi^2.
\]
The constant term \(-\xi^2\) of \(XY-\xi^2\) is outside \(M=\C\). Thus \(XY-\xi^2\) does not belong to \(M[X,Y]\), and this identity alone gives no counterexample to condition (A).

For the \(M\)-linear subspace \(W\) in condition (B), take
\[
 W=\operatorname{span}_M\{uv\}=\{c\,uv\mid c\in M\}\subseteq L.
\]
Since \(uv=\xi^2\ne0\), we have \(\dim_M W=1\). Also \(D(uv)=\xi\,d(\xi^2)/d\xi=2uv\). For every \(w=c\,uv\in W\) we therefore have
\[
 Dw=(Dc)\,uv+c\,D(uv)=2c\,uv\in W.
\]
This proves \(D(W)\subseteq W\). The element \(uv\in W\) is a nonconstant germ, so \(uv\notin M\). Thus \(W\) satisfies every hypothesis of (B), but the conclusion \(W\subseteq M\) fails.
\end{exam}

\Needspace{18\baselineskip}
\Needspace{37\baselineskip}
\section{Classification of the regular central solutions}\label{sec:class}

\Needspace{5\baselineskip}
\begin{theo}[Indices admitting an elementary regular central solution]\label{th:main}
For real \(n\ge0\) let \(\theta_n\) be the unique regular central solution of \eqref{eq:le}. The following are equivalent.

\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(\theta_n\) has an elementary representation in the sense of Definition~\ref{def:representation}.
\item \(\theta_n\) is Liouvillian over \(\C(\xi)\) in the sense of Definition~\ref{def:localL}.
\item \(n\in\{0,1,5\}\).
\end{enumerate}
\end{theo}
\begin{proof}
Proposition~\ref{pr:center} gives existence and uniqueness of the regular central solution. Lemma~\ref{lem:elem} proves (i)\(\Rightarrow\)(ii).

\stephead{(iii)\(\Rightarrow\)(i). The three exceptional indices.}
Examples~\ref{ex:base-zero} and~\ref{ex:base-five} show that (A) fails over \(M=\C\) for \(n=0\) and \(n=5\), respectively. Example~\ref{ex:base-one} shows that (B) fails for \(n=1\). In each case a hypothesis of Theorem~\ref{th:tower} fails at the base of the tower. This alone does not establish the existence of an elementary solution. Proposition~\ref{pr:three} establishes (i) by verifying the three formulas below.
\[
 \theta_0=1-\frac{\xi^2}{6},\qquad
 \theta_1=\frac{\sin\xi}{\xi},\qquad
 \theta_5=\left(1+\frac{\xi^2}{3}\right)^{-1/2}.
\]

\stephead{(ii)\(\Rightarrow\)(iii). Checking both conditions at the base.}
Assume (ii) and suppose \(n\notin\{0,1,5\}\). Write \(\theta=\theta_n\).
By Definition~\ref{def:localL}, at some point \(a\) the germ \([\theta]_a\) belongs to the top field \(K_r\) of a Liouvillian tower over \(\C(\xi)\). Write \(\Omega\) for the ambient differential field. By Lemma~\ref{lem:scale}, changing the derivation to \(D=\xi\,d/d\xi\) gives the tower
\[
 M_0=\C\ \subseteq\ K_0=\C(\xi)\ \subseteq\cdots\subseteq\ K_r.
\]
In Definition~\ref{def:AB} take \(M=M_0\), \(u=[U]_a\), \(v=[V]_a\) and \(L=M(u,v)\).
Corollary~\ref{cor:identify} transfers the results at the origin to the germs at \(a\). Equation~\eqref{eq:lv} gives \(D(L)\subseteq L\). For these indices, Lemma~\ref{lem:ind} gives (A) and Proposition~\ref{pr:space} gives (B). Theorem~\ref{th:tower} therefore yields
\[
 u\notin K_r,\qquad v\notin K_r.
\]

\stephead{Contradiction in the top field.}
Identify each function with its germ at \(a\). The field \(K_r\) contains \(\xi,\theta\) and is closed under \(D\) and the field operations. It therefore contains \(\theta'=D\theta/\xi\) and \(\theta''=D(\theta')/\xi\). The original equation and Proposition~\ref{pr:phase} give
\[
 \theta^n=-\theta''-\frac{2}{\xi}\theta'\in K_r,\qquad
 u=-\frac{\xi\theta^n}{\theta'}\in K_r,\qquad
 v=-\frac{\xi\theta'}{\theta}\in K_r.
\]
The expansion in Proposition~\ref{pr:center} shows that neither denominator \(\theta,\theta'\) vanishes identically. The first identity places \(\theta^n\) in \(K_r\) even for irrational \(n\). The inclusion of \(u,v\) in \(K_r\) contradicts Theorem~\ref{th:tower}. Hence \(n\in\{0,1,5\}\).
\end{proof}

\clearpage
\begin{corol}[Index three]\label{cor:n3}
For \(n=3\) the regular central solution is analytic at the centre but is not Liouvillian over \(\C(\xi)\).
\end{corol}

\begin{proof}
By Proposition~\ref{pr:center} the solution exists and has a convergent power series at the centre. Since \(3\notin\{0,1,5\}\), Theorem~\ref{th:main} excludes a Liouvillian representation.
\end{proof}

\begin{exam}[The contradiction for \(n=3\)]
For index \(3\) the central series is \(\theta_3=1-\xi^2/6+\xi^4/40+\cdots\). Suppose there is an irreducible invariant curve distinct from the two axes. Then \eqref{eq:resonance} gives \(3q=p\). If \(p=0\) we get a polynomial first integral, contradicting the argument using \(F-1\) in Lemma~\ref{lem:positive}. If \(p>0\) the saddle at \((3,0)\) forces \(p=1\), yet \(q=1/3\) cannot be the multiplicity of a polynomial root. This leaves only the axes, and \eqref{eq:mono} imposes both \(b=a\) and \(b=3a\).
\end{exam}

\begin{exam}[A power-law solution singular at the centre]\label{ex:sing}
Let \(n>3,\ \alpha=2/(n-1)\) and substitute \(\theta=c\xi^{-\alpha}\) into \eqref{eq:le}. Matching exponents gives \(\alpha n=\alpha+2\) and matching coefficients gives \(c^{n-1}=\alpha(1-\alpha)>0\). Choosing the positive real root \(c\) gives an elementary solution that diverges at \(\xi=0\). Its phase variables are constant, \(U=1-\alpha,\ V=\alpha\), so its orbit differs from the regular central orbit. Both the index and the central conditions matter.
\end{exam}

\begin{remk}[Finite expressions and special functions]\label{rem:scope}
We can approximate the regular solution by numerical integration or evaluate it by its power series inside the disk of convergence. Theorem~\ref{th:main} answers a question about finite expressions for the regular central solution of Definition~\ref{def:center}. It covers the two classes in Definitions~\ref{def:representation} and~\ref{def:localL}. Appendix~\ref{app:classical}, Theorem~\ref{app:theorem}, treats the wider class of classical functions in the sense of Umemura, including elliptic and hypergeometric functions.
\end{remk}

\clearpage
\phantomsection

\clearpage
\appendix
\renewcommand{\sectionmark}[1]{\markright{Appendix~\thesection}}
\makeatletter
\renewcommand{\@seccntformat}[1]{Appendix~\thesection\quad}
\makeatother
\section{Umemura's classical functions}\label{app:classical}

Could Bessel or elliptic functions give an expression for the regular central solution at \(n=3\)? We define a class containing both and show that the classification in Theorem~\ref{th:main} still holds in this class. The proof sketch uses external results in Criterion~\ref{app:test}. The proof in the main text is independent of this appendix.

\begin{appdef}[Classical functions]\label{app:def}
Let \(z\) be a complex variable and put \(K_0=\C(z)\). At each step choose a function \(w(z)\) in one of the following ways. Let \(K_{j+1}\) be the smallest differential field containing \(K_j\) and \(w(z)\), with derivation \(d/dz\).
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Choose a root of an algebraic equation over \(K_j\).
\item For \(m\ge1\) and \(a_0,\ldots,a_{m-1}\in K_j\), choose a solution of the linear ordinary differential equation
\[
 w^{(m)}(z)+\sum_{\ell=0}^{m-1}a_\ell(z)w^{(\ell)}(z)=0,
 \qquad w^{(0)}(z)=w(z).
\]
\item Choose an abelian function \(B\) of \(g\) variables and \(f_1,\ldots,f_g\in K_j\). Set \(w(z)=B(f_1(z),\ldots,f_g(z))\).
\end{enumerate}
Restrict the domain and choose branches as needed so that all functions are meromorphic on a common domain. An element of a field obtained in finitely many steps is a \textbf{classical function}. We follow Umemura and Watanabe \cite[\S1]{UW}, listing the first operation explicitly. As in Definition~\ref{def:representation}, a representation of the regular central solution means equality of germs at an ordinary point.
\end{appdef}

\stephead{Remark (algebraic roots).}
The second operation includes the first. Indeed, if \(w\ne0\) is algebraic over \(K_j\), Lemmas~\ref{lem:basis} and~\ref{lem:algdiff} show that \(K_j(w)\) is a differential field of finite dimension \(d\) over \(K_j\).
The \(d+1\) elements \(w,w',\ldots,w^{(d)}\) are therefore linearly dependent over \(K_j\). Dividing a nontrivial relation by the coefficient of its highest derivative gives an equation of the second kind above.

\stephead{Examples (special functions and composition).}
For fixed parameters, Bessel functions and the Gauss hypergeometric function satisfy second-order linear differential equations and thus fall under the second operation. Abelian functions generalise elliptic functions to several variables. The Weierstrass \(\wp\) function with fixed periods is a one-variable example of the third operation.
For instance, the Bessel function \(J_0(z)\) satisfies \(zJ_0''(z)+J_0'(z)+zJ_0(z)=0\). We can adjoin \(J_0(z)\) by the second operation and then \(\wp(J_0(z))\) by the third.

\begin{appthm}[Indices admitting a classical representation]\label{app:theorem}
For real \(n\ge0\), let \(\theta_n\) be the regular central solution of Definition~\ref{def:center}. Then
\[
 \theta_n\text{ is classical in the sense of Umemura}
 \quad\Longleftrightarrow\quad n\in\{0,1,5\}.
\]
Thus we may add the condition that \(\theta_n\) is classical to the three conditions of Theorem~\ref{th:main}. All four conditions are equivalent.
\end{appthm}

\stephead{Scope.}
In particular, \(\theta_3\) has a convergent series at the centre, yet no finite sequence of the operations above represents it. The theorem leaves open representations involving functions outside Definition~\ref{app:def}.

\clearpage
\begin{appcrit}[A necessary condition for autonomous systems]\label{app:test}
Let \(P,Q\in\C(u,v)\) and \(D=d/dt\). Suppose that a solution \(U,V\) of
\[
 DU=P(U,V),\qquad DV=Q(U,V)
\]
has coordinates algebraically independent over \(\C\), both classical functions of \(t\). Then for \(X=P(u,v)\partial_u+Q(u,v)\partial_v\) there exist \(R\in\C(u,v)\setminus\C\) and \(\lambda\in\C\) such that
\[
 (XR)(u,v)=\lambda R(u,v)\qquad\text{or}\qquad (XR)(u,v)=\lambda.
\]
\end{appcrit}

\stephead{Source of the criterion.}
We combine two results. By Eagles and Jimenez \cite[Corollary 3.8]{EJ}, the absence of such an \(R\) implies that the generic type of the system is orthogonal to the constants. By Nagloo and Pillay \cite[Proposition A.3]{NP}, classical functions are analysable in the constants. The variable \(t\) itself can be included in this analysis since \(Dt=1\). A nonalgebraic generic point orthogonal to the constants therefore cannot have all its coordinates classical. See also the proof of Corollary~4.8 in \cite{EJ}. We use this consequence of model theory without proof.

\begin{proof}[\textbf{Proof sketch for Theorem~\ref{app:theorem}}]
For \(n=0,1,5\), the explicit solutions in Proposition~\ref{pr:three} are classical. The solutions for \(n=0,5\) are algebraic, and for \(n=1\) the numerator \(\sin\xi\) satisfies \(w''+w=0\).

Conversely, let \(n\notin\{0,1,5\}\) and suppose that \(\theta=\theta_n\) is classical. Equation~\eqref{eq:le} and Proposition~\ref{pr:phase} give
\[
 \theta(\xi)^n=-\theta''(\xi)-\frac{2}{\xi}\theta'(\xi),\quad
 U(\xi)=-\frac{\xi\theta(\xi)^n}{\theta'(\xi)},\quad
 V(\xi)=-\frac{\xi\theta'(\xi)}{\theta(\xi)}.
\]
Even for irrational \(n\), differentiation and field operations suffice to obtain \(U,V\) from \(\theta\).

Away from the origin put \(\xi=e^t\). The function \(e^t\) is classical and \(d/d\xi=e^{-t}d/dt\). At every step of Definition~\ref{app:def}, substitution preserves algebraic relations and compositions with abelian functions, and transforms a linear equation into another linear equation. Hence \(U(e^t),V(e^t)\) are classical functions of \(t\). Denote them by \(U,V\). By \eqref{eq:lv},
\[
 DU=U(3-U-nV),\qquad DV=V(U+V-1).
\]

For this particular solution selected by the central conditions, Lemma~\ref{lem:ind} and Corollary~\ref{cor:identify} give algebraic independence of \(U,V\) over \(\C\). In other words, the pair satisfies no nontrivial polynomial relation over \(\C\). This is precisely the genericity required in Criterion~\ref{app:test}.

Take \(R\) as in Criterion~\ref{app:test} and put \(r=R(U,V)\). By Corollary~\ref{cor:identify}, \(r\) is nonconstant and
\[
 Dr=(XR)(U,V)=\lambda r\qquad\text{or}\qquad Dr=(XR)(U,V)=\lambda.
\]
 Lemma~\ref{lem:lin} excludes the former and also \(Dr=0\). In the latter case with \(\lambda\ne0\), we obtain \(D(r/\lambda)=1\), again contradicting that lemma.
\end{proof}


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\footnotesize\setlength{\itemsep}{0.11em}
\bibitem{Lane} J.~H. Lane, On the theoretical temperature of the Sun, under the hypothesis of a gaseous mass maintaining its volume by its internal heat, and depending on the laws of gases as known to terrestrial experiment, \emph{Am. J. Sci. Arts}, 2nd ser., \textbf{50} (1870), 57--74. \doi{10.2475/ajs.s2-50.148.57}.
\bibitem{Emden} R. Emden, \emph{Gaskugeln: Anwendungen der mechanischen Wärmetheorie auf kosmologische und meteorologische Probleme}, B.~G. Teubner, 1907.
\bibitem{Fowler} R.~H. Fowler, The solutions of Emden's and similar differential equations, \emph{Mon. Not. R. Astron. Soc.} \textbf{91} (1930), 63--92. \doi{10.1093/mnras/91.1.63}.
\bibitem{Hunter} C. Hunter, Series solutions for polytropes and the isothermal sphere, \emph{Mon. Not. R. Astron. Soc.} \textbf{328} (2001), 839--847. \doi{10.1046/j.1365-8711.2001.04914.x}.
\bibitem{Mach} P. Mach, All solutions of the \(n=5\) Lane--Emden equation, \emph{J. Math. Phys.} \textbf{53} (2012), 062503. \doi{10.1063/1.4725414}.
\bibitem{R} I.~W. Roxburgh and L.~M. Stockman, Power series solutions of the polytrope equations, \emph{Mon. Not. R. Astron. Soc.} \textbf{303} (1999), 466--470. \doi{10.1046/j.1365-8711.1999.02219.x}.
\bibitem{Y} K.~L.~S. Yip, T.~K. Chan and P.~T. Leung, Perturbative solution to the Lane--Emden equation: an eigenvalue approach, \emph{Mon. Not. R. Astron. Soc.} \textbf{465} (2017), 4265--4280. \doi{10.1093/mnras/stw3041}.
\bibitem{Chav} P.-H. Chavanis, Gravitational instability of polytropic spheres and generalized thermodynamics, \emph{Astron. Astrophys.} \textbf{386} (2002), 732--742. \doi{10.1051/0004-6361:20020306}. \href{https://arxiv.org/abs/astro-ph/0108378v2}{arXiv:astro-ph/0108378v2}.
\bibitem{BK} S. Bludman and D.~C. Kennedy, Invariant relationships deriving from classical scaling transformations, \emph{J. Math. Phys.} \textbf{52} (2011), 042902. \doi{10.1063/1.3576199}.
\bibitem{M} J. Moulin Ollagnier, Liouvillian integration of the Lotka--Volterra system, \emph{Qual. Theory Dyn. Syst.} \textbf{2} (2001), 307--358. \doi{10.1007/BF02969345}.
\bibitem{Mc} J. Moulin Ollagnier, Corrections and complements to “Liouvillian integration of the Lotka--Volterra system”, \emph{Qual. Theory Dyn. Syst.} \textbf{5} (2004), 275--284. \doi{10.1007/BF02972682}.
\bibitem{S} V.~R. Srinivasan, Liouvillian solutions of first order nonlinear differential equations, \emph{J. Pure Appl. Algebra} \textbf{221} (2017), 411--421. \doi{10.1016/j.jpaa.2016.07.001}.
\bibitem{Sc} V.~R. Srinivasan, Corrigendum to “Liouvillian solutions of first order nonlinear differential equations”, \emph{J. Pure Appl. Algebra} \textbf{222} (2018), 1372--1374. \doi{10.1016/j.jpaa.2017.07.003}.
\bibitem{UW} H. Umemura and H. Watanabe, Solutions of the second and fourth Painlevé equations, I, \emph{Nagoya Math. J.} \textbf{148} (1997), 151--198. \doi{10.1017/S0027763000006486}.
\bibitem{NP} J. Nagloo and A. Pillay, On algebraic relations between solutions of a generic Painlevé equation, \emph{J. Reine Angew. Math.} \textbf{726} (2017), 1--27. \doi{10.1515/crelle-2014-0082}. \href{https://arxiv.org/abs/1112.2916}{arXiv:1112.2916}.
\bibitem{EJ} \raggedright C. Eagles and L. Jimenez, Internality of autonomous algebraic differential equations, \href{https://arxiv.org/abs/2409.01863v3}{arXiv:2409.01863v3} (2026).
\end{thebibliography}
\end{document}